\documentclass[11pt,a4paper]{article}
\usepackage[left=24mm,right=24mm,top=24mm,bottom=24mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor,hyperref}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{17334B}
\definecolor{accent}{HTML}{006861}
\author{Jianwei Li}
\makeatletter
\newcommand{\paperAuthor}{\@author}
\makeatother
\hypersetup{pdfauthor={\paperAuthor},colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Faster Inversion of Integer and Polynomial Matrices},
 pdfsubject={Output-dependent integer inversion, fractional inversion, Hermite and Smith forms, and polynomial matrices}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.2ex plus -.4ex minus -.2ex}{.9ex}{\sffamily\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-1.8ex plus -.2ex minus -.2ex}{.7ex}{\sffamily\large\bfseries\color{accent}}}
\makeatother
\newtheoremstyle{plainpaper}{6pt}{5pt}{\itshape}{}{\bfseries\color{ink}}{.}{.6em}{}
\theoremstyle{plainpaper}
\newtheorem{theorem}{Theorem}
\newtheorem*{fractionalmain}{Fractional inversion and normal forms}
\newtheorem{heightmain}{Theorem}

\newtheorem{appprop}{Proposition}[section]
\newcommand{\eps}{\varepsilon}
\newcommand{\BA}{B_A}
\newcommand{\diag}{\operatorname{diag}}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{smithcorollary}{Corollary}[theorem]
\newcommand{\lead}[1]{\par\noindent\textbf{\color{ink}#1}\enspace}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}
\newcommand{\mx}[1]{\lVert #1\rVert_{\max}}
\newcommand{\op}[1]{\lVert #1\rVert_2}
\newcommand{\so}{\widetilde O}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\lev}{\mathcal K}
\newcommand{\round}[1]{\left\lfloor #1\right\rceil}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ctr}{ctr}
\DeclareMathOperator{\col}{col}
\DeclareMathOperator{\row}{row}
\newcommand{\im}{\operatorname{im}}

\newcommand{\alghead}[1]{\par\medskip\hrule\smallskip\noindent\textbf{\color{ink}#1}\par\nobreak}
\newcommand{\algend}{\par\smallskip\hrule\medskip}
\begin{document}
\begin{center}
{\sffamily\bfseries\fontsize{22}{26}\selectfont\color{ink}
Faster Inversion of Integer\\and Polynomial Matrices\par}
\medskip
{\large\color{ink}\paperAuthor\par}
\end{center}

\begingroup\setlength{\leftmargini}{8pt}
\begin{quotation}\small

\noindent\textbf{Abstract.}\enspace
For a nonsingular matrix $A\in\Z^{n\times n}$, put $h=\lceil\log(1+\mx A)\rceil+\lceil\log(2n)\rceil$. We compute $A^{-1}$ in lowest terms, its least common denominator $s$ and the signed determinant deterministically in $\so(n^3h)$ bit operations. An independent Las Vegas algorithm attains the same expected bound using classical matrix multiplication. Both bounds are independent of the condition number and match the unconditional worst-case lower bound for writing the inverse explicitly, up to polylogarithmic factors. This lower bound holds even for unimodular matrices with entries in $\{-1,0,1\}$.

Shorter common numerators permit faster inversion. Put $C=sA^{-1}$ and $\BA=h+\lceil\log(1+\mx C)\rceil$. By expanding an exact Schur complement identity of Zhou and Wang into rectangular products, we compute the same outputs deterministically in $\so_\eps(n^{5/2+\eps}h+n^{2+\eps}\BA)$ bit operations for every fixed $\eps>0$, without knowing $\BA$ in advance. For every fixed $\beta\in[1/2,1]$, this algorithm attains the optimal worst-case exponent $2+\beta$ on the class $\BA=O(n^\beta h)$, up to arbitrarily small exponent slack. For $0\le\beta<1/2$ we obtain the exponent $2+1/[4(1-\beta)]$ up to the same slack.

Independently, we compute $A^{-1}\bmod 1$ directly in $\so(n^3h)$ bit operations by removing large cyclic subgroups. This yields the Hermite and Smith normal forms without integer factorization or unimodular multipliers. For full inversion at the uniform bound, we recover the integer parts by selecting columns at increasing precision.

For a nonsingular matrix over $\Z[x]$ of degree $d$, coefficient bound $H$ and generic determinant bound $D\le nd$, one integer inversion yields the adjugate and determinant in $\so(n^3(1+D)\log(n(d+1)H))$ bit operations. For $n\ge3$ this matches the worst-case output size up to polylogarithmic factors. Over a field the cost is $\so(n^\omega+n^2D)$ operations.

Applications include adjugates, Moore--Penrose inverses and all-pairs path counts in directed acyclic graphs. We solve $AX=B$ and $XA=B$ in $\so(n^3h+n^{2.134}\log(1+\mx B))$ bit operations. Lowering the second exponent to $2$ is equivalent to multiplying $n\times n$ and $n\times n^2$ binary matrices over $\Z$ in $\so(n^3)$ bit operations.

\end{quotation}
\endgroup

\section{Introduction}\label{sec:intro}
How much more does it cost to invert an integer matrix than to write down its inverse? Over a field, inversion and multiplication have the same arithmetic exponent \cite{JPS}. Over $\Z$, an input with entries bounded by $H$ can have an inverse of $\Theta(n^3\log(nH))$ bits (Theorem~\ref{thm:lower}). Our deterministic and Las Vegas algorithms match this unconditional worst-case lower bound up to polylogarithmic factors, even for unimodular inputs with entries in $\{-1,0,1\}$. Can shorter numerators speed up inversion? How much of the inverse is needed to compute the Hermite and Smith forms?

\subsection{Main results}
Let $n\ge2$ and $\mx A=\max_{i,j}|a_{ij}|$. All logarithms are binary. We use $\so$ to suppress polylogarithmic factors in $n$, the input bit lengths and, for polynomial matrices, $d+2$. Write
\begin{equation}\label{eq:height}
 \ell(A)=\lceil\log(1+\mx A)\rceil,\qquad
 h=h(A)=\ell(A)+\lceil\log(2n)\rceil .
\end{equation}

\begin{theorem}[Uniform integer inversion]\label{thm:main}
Let $A\in\Z^{n\times n}$ be nonsingular. Let $s$ be the least positive integer for which $C=sA^{-1}$ is integral. A deterministic algorithm computes $(C,s,\det A)$ in
\begin{equation}\label{eq:main}
 \boxed{\so(n^3\log(n\mx A))\ \text{bit operations}.}
\end{equation}
A Las Vegas algorithm using classical matrix multiplication attains the same bound in expectation for every input. Either algorithm can return all entries of $A^{-1}$ in lowest terms within this bound.
\end{theorem}

\newpage
\subsection{Inversion at the height of the common numerators}\label{sec:heightintro}
Use the least denominator $s$ from Theorem~\ref{thm:main} and put
\begin{equation}\label{eq:BA}
 \BA=h+\ell(C),\qquad C=sA^{-1}.
\end{equation}
The product $AC=sI$ gives $s\le n\mx A\mx C$. Also $C=(s/\det A)\adj A$ with $s\mid|\det A|$, so Hadamard's inequality bounds each numerator. Hence $h\le\BA=O(nh)$. This parameter measures the largest numerator in a common-denominator representation. It can be large even when most entries vanish.

\begin{heightmain}[Output-dependent integer inversion]\label{thm:height}
For $A$ as in Theorem~\ref{thm:main} and every fixed $\eps>0$, a deterministic algorithm computes $(C,s,\det A)$ and the entries of $A^{-1}$ in lowest terms in
\begin{equation}\label{eq:heightfast}
 \boxed{\so_\eps\!\left(n^{5/2+\eps}h+n^{2+\eps}\BA\right)
 \ \text{bit operations}.}
\end{equation}
More generally, let $\rho(t)=\omega_{\Q}(1,t,1)=\omega_{\Q}(1,1,t)$ be the rectangular multiplication exponent. For each fixed rational $\alpha\in[0,1]$ the cost is bounded by
\begin{equation}\label{eq:heightgeneral}
 \so_\eps\!\left(n^{\rho(\alpha)+\eps}(\BA+n^{1-\alpha}h)\right).
\end{equation}
Neither bound requires an estimate of $\BA$ as input.
\end{heightmain}

\lead{Optimality at a given height.}
The two terms in~\eqref{eq:heightfast} balance at $\BA=\sqrt n\,h$. For every fixed $\beta\in[1/2,1]$, the bound on the class $\BA=O(n^\beta h)$ is therefore $\so_\eps(n^{2+\beta+\eps}h)$. Section~\ref{sec:compareheight} constructs unimodular matrices in each such class with entries in $\{-1,0,1\}$ whose inverses have $\Theta(n^2)$ entries of $\Theta(n^\beta h)$ bits each. Writing these entries requires $\Omega(n^{2+\beta}h)$ bit operations. Thus Theorem~\ref{thm:height} attains the optimal worst-case exponent $2+\beta$ up to arbitrarily small slack throughout this range. For $\beta<1/2$, varying the width in~\eqref{eq:heightgeneral} improves the upper bound, but the output-size argument leaves a gap.

\lead{Where the saving comes from.}
Zhou and Wang \cite[Section~3.1, Eq.~(10)]{ZW} compress a Schur complement to compute Smith generators. Their identity also retains the integer parts of the inverse. We compose the two integer maps at each step and keep the resulting rectangular factors separate. The wider products have shorter entries. We exploit this relation twice, first in forming the factors and then in expanding them modulo a sequence of prime powers. A size test detects the first certified answer.

\lead{Comparison at a given height.}
Suppose $\BA=O(n^\beta h)$ for fixed $0\le\beta\le1$. Our method and adaptive lifting respectively cost $\so_\eps(n^{f(\beta)+\eps}h)$ and $\so_\eps(n^{g(\beta)+\eps}h)$, where
\begin{equation}\label{eq:fg}
 f(\beta)=
 \begin{cases}
  2+1/[4(1-\beta)] & 0\le\beta\le1/2,\\
  2+\beta & 1/2\le\beta\le1,
 \end{cases}
 \qquad
 g(\beta)=2+\beta+\frac{1}{4(1+\beta)} .
\end{equation}
Section~\ref{sec:compareheight} derives $f$ from~\eqref{eq:heightgeneral}. We derive $g$ in Appendix~\ref{app:adaptive} by adapting earlier lifting techniques \cite{BL19,KR} to the actual height. We give a separate argument for the signed determinant. At $\beta=1/2$ the exponent falls from $8/3$ to $5/2$. In fact $f(\beta)<\min\{3,g(\beta)\}$ for every $0<\beta<1$ (Table~\ref{tab:height}). At both endpoints $f=\min\{3,g\}$. Interleaving the two deterministic algorithms preserves the softly cubic worst-case bound with no exponent slack.

\newpage

\subsection{The role of the condition number}
Classical modular inversion with rational reconstruction costs $\so(n^{\omega+1}\log(n\mx A))$ bit operations \cite{S}, where $\omega$ is an admissible square matrix multiplication exponent. With quasi-linear integer arithmetic, Storjohann's Las Vegas algorithm \cite[Corollary~5.17]{S} has expected bit cost (Section~\ref{sec:cert})
\[
 \so\!\left(n^3\big(\log(n\mx A)+\log\kappa(A)\big)\right),
 \qquad \kappa(A)=n\mx A\mx{A^{-1}} .
\]
This matches \eqref{eq:main} when $\kappa(A)$ is polynomial in $n$. To see how large the gap can be, let $U$ be the adjacency matrix of the complete ordered directed acyclic graph (DAG), with $U_{ij}=1$ precisely when $i<j$. Then
\begin{equation}\label{eq:dagintro}
 (I-U)^{-1}=I+U+\cdots+U^{n-1},\qquad
 \big((I-U)^{-1}\big)_{ij}=2^{j-i-1}\quad(i<j).
\end{equation}
Each subset of intermediate vertices specifies one path. Here $\kappa(I-U)=n2^{n-2}$, so the bound grows to $\so(n^4)$ for an output of $\Theta(n^3)$ bits. Storjohann \cite[Section~7]{S} asked whether one could remove the dependence on $\kappa$. Theorem~\ref{thm:main} does so both deterministically and in expectation.

For deterministic inversion, applying Klein and Reuter's solver \cite[Lemma~5]{KR} to $AX=I_n$ with $k=1$ gives the exponent $\omega(1,1,2)+\varepsilon$ for every fixed $\varepsilon>0$ (Appendix~\ref{app:prior}). Alman et al.\ \cite[Table~1]{ADW} obtained $\omega(1,1,2)\le3.250035$. Uzna\'nski \cite[Corollary~1.2]{U} and Amanov, van den Berg and Zuiddam \cite[Corollary~4.17]{AVZ} give $\omega(1,1,2)=\omega(1,2,1)\le25/8=3.125$.

\subsection{Precision and rank}
Write $[Y]$ for entrywise reduction modulo one. The fractional inverse $[A^{-1}]$ determines $s$ and $C\bmod s$, yet $[(I-U)^{-1}]=0$ in \eqref{eq:dagintro}. To recover the missing integer parts, we exploit a simple rounding rule. If $f=[x]$ and $z$ approximates $x$, then
\begin{equation}\label{eq:roundintro}
 |z-x|<\tfrac12 \quad\Longrightarrow\quad x=f+\round{z-f}.
\end{equation}
The tolerance is absolute. A large entry can therefore require $\Theta(nh)$ bits of precision, with $h$ as in~\eqref{eq:height}.

Integrality limits how many directions can require high precision at once. Order the singular values as $\sigma_1\ge\cdots\ge\sigma_n$. Since $\sigma_1\le n\mx A\le2^h$, for $0\le k<n$ we have
\[
 1\le|\det A|=\prod_{i=1}^n\sigma_i
 \le 2^{h(n-k-1)}\sigma_{n-k}^{\,k+1},
 \qquad
 \sigma_{n-k}^{-1}\le 2^{nh/(k+1)} .
\]
Thus at most $k$ singular values lie below $2^{-nh/(k+1)}$. Both algorithms of Theorem~\ref{thm:main} work in stages. A stage that leaves $k$ directions to resolve uses $\so(n^2(k+1))$ modular or rounded operations. Its bit cost is
\[
 \so\!\left(n^2(k+1)\frac{nh}{k+1}\right)=\so(n^3h).
\]
Exact recovery fits the same bound. Halving the number of remaining directions gives $O(\log n)$ stages.

\lead{Las Vegas inversion by nested borders.}
We append a random border of width $\Theta(n)$, invert the enlarged matrix at low modular precision and repeatedly halve the width. Deleting $r$ rows and columns requires a correction of rank at most $r$, hence $O(n^2r)$ modular operations at $O(nh/r)$ bits. At each width we combine the modular inverse with the exact fractional parts from Lemma~\ref{lem:bls}. A single size test certifies the inverse or triggers a restart (Lemma~\ref{lem:crt}). This construction is independent of both deterministic algorithms.

\newpage
\subsection{Fractional inversion and normal forms}
\begin{fractionalmain}[Section~\ref{sec:frac}]
For $A$ as in Theorem~\ref{thm:main}, a deterministic algorithm computes $A^{-1}\bmod 1$, its least common denominator, $\det A$ and the row Hermite and Smith normal forms of $A$ in $\so(n^3h)$ bit operations without forming the full inverse.
\end{fractionalmain}
The fractional inverse is a useful output in its own right. Its columns generate the group $G=\{[A^{-1}v]:v\in\Z^n\}\subseteq(\Q/\Z)^n$. Its order is $|\det A|$, and its position in the ambient group records the row lattice of $A$.

\lead{Computing the fractional inverse.}
Given a lifting prime, we test columns in batches. Each failed test identifies a cyclic subgroup of order greater than $2^{\lceil\sqrt n\rceil h}$. Since $|G|\le2^{nh}$, there are at most $\sqrt n$ such removals. We reconstruct the remaining columns at $O(\sqrt n\,h)$-bit precision and restore the saved contributions. Section~\ref{sec:prime} finds the prime without knowing $\det A$. A modular test determines the sign.

\lead{Hermite normal form.}
An integer row $x$ belongs to the row lattice of $A$ exactly when $xA^{-1}$ is integral, or equivalently when $x$ annihilates $G$ modulo one. Lemma~\ref{lem:order} encodes generators of $G$ in a reduced Smith massager. From these generators Corollary~\ref{cor:hermite} computes the diagonal of the row Hermite normal form (HNF) and then its reduced entries above the diagonal.

\lead{Smith normal form.}
The abstract group $G\cong\Z^n/A\Z^n$ suffices for the Smith normal form (SNF). Reversing the list of orders extracted in Lemma~\ref{lem:order} gives the nontrivial invariant factors (Corollary~\ref{cor:smith}). Both forms cost $\so(n^3h)$ bit operations without factoring or computing unimodular multipliers.

\lead{From fractional to full inversion.}
Section~\ref{sec:realborder} selects columns by a volume test inspired by strong rank-revealing QR \cite{GE}. Each stage leaves at most half the columns still to be selected. With $k$ such columns, we use $O(nh/(k+1))$ bits of precision. Applying Theorem~\ref{cor:frac} to a bordered matrix lets us restore exact values via~\eqref{eq:roundintro}.

\subsection{Polynomial matrices}
Let $A\in\Z[x]^{n\times n}$ be nonsingular over $\Q(x)$, with degree $d$ and maximum absolute coefficient $H$. Give each nonzero entry weight equal to its degree and each zero entry weight zero. The \emph{generic determinant bound} $D$ is the maximum total weight of a permutation. Thus $d\le D\le nd$. If all nonconstant entries lie in one row, then $D=d$ even if every column has degree $d$.

Theorem~\ref{thm:poly} computes all coefficients of $(\adj A,\det A)$ in
\[
  \boxed{\so\!\left(n^3(1+D)\log(n(d+1)H)\right)\ \text{bit operations}.}
\]
We expand rows to control the sum of column degrees, evaluate at a large radix and split long columns. This prevents a single high-degree column from setting the precision for the entire matrix. One integer inversion then suffices. For $n\ge3$ the bound matches the worst-case output size up to polylogarithmic factors, even for determinant one (Theorem~\ref{thm:polyout}). Over a field, refining the analysis of Zhou, Labahn and Storjohann \cite[Theorem~12]{ZLS} gives $\so(n^\omega+n^2D)$ operations.

\subsection{Applications and an equivalent open problem}
Theorem~\ref{thm:main} yields deterministic algorithms for adjugates and Moore--Penrose inverses even when the input is singular. A direct algorithm for unit triangular inversion counts paths between every pair of vertices in a simple DAG. Each task costs $\so(n^3)$ bit operations for inputs with $O(\log n)$ bits per entry.

For $A,B\in\Z^{n\times n}$ with $A$ nonsingular put $L_A=\log(n\mx A)$ and $L_B=\log(1+\mx B)$. Corollary~\ref{cor:solve} solves $AX=B$ and $XA=B$ in $\so(n^3L_A+n^{2.134}L_B)$ bit operations. For $AX=B$, take a centered solution $Y$ modulo a prime power $M>\mx B$ coprime to $\det A$. Then $R=(B-AY)/M$ satisfies $\mx R\le 1+n\mx A/2$. We compute $X=Y+MA^{-1}R$ by block inversion with this short right-hand side. Transposition gives the other case.

\newpage
\lead{An equivalent open problem.}
For entry bounds $H_A,H_B\ge1$ the worst-case output has $\Theta(n^3\log(nH_A)+n^2\log(1+H_B))$ bits. Our cost matches it up to polylogarithmic factors when $L_B=O(n^{0.866}L_A)$. Section~\ref{sec:systems} shows that attaining $\so(n^3L_A+n^2L_B)$ for all $B$ is equivalent to multiplying binary matrices of sizes $n\times n$ and $n\times n^2$ over $\Z$ in $\so(n^3)$ bit operations. Both reductions preserve deterministic and Las Vegas expected bounds.

\subsection{Comparison with previous bounds}\label{sec:comparison}
In Table~\ref{tab:prior}, $H=\max\{1,\mx A\}$ for a single matrix and $H=\max\{\mx A,\mx B\}$ for systems.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{2.8pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
& \multicolumn{2}{c}{Selected comparison bounds} & This paper\\
\cmidrule(lr){2-3}\cmidrule(l){4-4}
Explicit output & Deterministic & Las Vegas & Deterministic\\
\midrule
$A^{-1}$ (uniform) & $n^{3.125+\varepsilon}\log(nH)$ & $n^3\log(nH\kappa(A))$ & $n^3\log(nH)$\\
$A^{-1}$, $\BA=O(n^\beta h)$ & $n^{\min\{3,g(\beta)\}+\eps}h$\textsuperscript{$\ast$} & --- & $n^{f(\beta)+\eps}h$\\
Hermite normal form & $n^{3.125+\eps}h$\textsuperscript{$\dagger$}, $n^{\rho(1)+\eps}h$ \cite{ZW} & $n^\omega\log(nH)$ & $n^3\log(nH)$\\
Smith normal form & $n^{3.125+\eps}h$\textsuperscript{$\dagger$}, $n^{\rho(1)+\eps}h$ \cite{ZW} & $n^\omega\log(nH)$ & $n^3\log(nH)$\\
$X$ in $AX=B$ or $XA=B$ & $n^{3.125+\varepsilon}\log(nH)$ & $n^3\log(nH\kappa(A))$ & $n^3L_A+n^{2.134}L_B$\\
Unit triangular $T^{-1}$ & $n^{3.125+\varepsilon}\log(nH)$ & $n^3\log(nH\kappa(T))$ & $n^3\log(nH)$\\
$\adj(A)$ & $n^{3.125+\varepsilon}\log(nH)$ & $n^3\log(nH\kappa_{\rm adj})$ & $n^3\log(nH)$\\
$A^+$ & $n^{3.125+\varepsilon}\log(nH)$ & $n^3\log(nH\kappa_+)$ & $n^3\log(nH)$\\
All DAG path counts & $n^{3.125+\varepsilon}$ & $n^3\log(nP)$ & $n^3$\\
\bottomrule
\end{tabular*}

\caption{Bit costs up to polylogarithms for fixed $\eps>0$. Las Vegas costs are expected. The maximum path count $P$ includes empty paths. Daggers mark the routes of Appendix~\ref{app:prior}. The star combines Theorem~\ref{thm:main} with Appendix~\ref{app:adaptive} (Table~\ref{tab:height}).}\label{tab:prior}
\end{table}

\lead{Hermite and Smith normal forms.}
The deterministic HNF and SNF algorithms of \cite[Theorem~5]{SL96} and \cite[Theorem~14]{Smith96} cost $\so(n^{\omega+1}h)$. Appendix~\ref{app:prior} combines Klein and Reuter's solver \cite[Lemma~5]{KR} with recovery from the fractional inverse to obtain $\so_\eps(n^{25/8+\eps}h)$ for either form \cite{AVZ,U}. Direct fractional inversion reduces this exponent from $25/8=3.125$ to $3$.

The Las Vegas bounds follow from \cite[Theorem~1]{LS26} for HNF and \cite[Theorem~19]{BLS} for SNF. Zhou and Wang \cite[Theorems~1.1 and~1.2]{ZW} now give deterministic $\so_\eps(n^{\rho(1)+\eps}h)$ bounds for both forms. Section~\ref{sec:frac} is independent of their work. Section~\ref{sec:height} uses their compression for full inversion.

\lead{Systems and paths.}
For general $B$, apply the earlier inversion algorithms to $C=\left(\begin{smallmatrix}A&-B\\0&I\end{smallmatrix}\right)$. The upper-right block of $C^{-1}$ is $A^{-1}B$. Since $\mx{A^{-1}B}\le nH\mx{A^{-1}}$ and $nH\mx{A^{-1}}\ge1$, we have $\kappa(C)\le2nH^2\kappa(A)$. Transposition preserves both the entry bounds and $\kappa(A)$. For path counting, $T=I-U$ satisfies $\kappa(T)=nP$.

\lead{Adjugates and pseudoinverses.}\label{sec:priorrank}
At full rank set $\kappa_{\rm adj}=\kappa_+=\kappa(A)$. Otherwise take the maximum condition numbers in \eqref{eq:rank} and \eqref{eq:pinv}, respectively, over all pivot minors of maximum order. Use one when no inverse is needed. For the Las Vegas comparison, certify the rank using \cite[Theorem~15]{Rank}, then sample primes as in Lemma~\ref{lem:rank} until the modular rank equals the certified rank. The Smith form and a modular sign test give the determinant \cite{BLS}.

For the deterministic comparison, Lemma~\ref{lem:rank} uses $O(\log n)$ inversions of order at most $2n$ with entry bound $H$, plus $\so(n^3\log(nH))$ bit operations. The earlier solver and Reuter's determinant algorithm \cite{R} give the bounds in Table~\ref{tab:prior}.

\lead{Organization.}
Sections~\ref{sec:algorithm}--\ref{sec:realborder} prove Theorem~\ref{thm:main}, with the independent normal-form results in Section~\ref{sec:frac}. Section~\ref{sec:height} proves Theorem~\ref{thm:height}. Sections~\ref{sec:applications} and~\ref{sec:poly} treat applications and polynomial matrices.

\clearpage

\section{A Las Vegas algorithm by nested borders}\label{sec:algorithm}

\subsection{The size of an explicit inverse}\label{sec:output}
In \eqref{eq:dagintro}, each successive superdiagonal gains one bit per entry. To gain $\Theta(\log n)$ bits per step with bounded input entries, we factor a large multiple of a shift into two matrices with small entries.

\begin{theorem}\label{thm:lower}
Fix integers $n\ge2$ and $H\ge1$. Among nonsingular $A\in\Z^{n\times n}$ with $\mx A\le H$, the maximum bit length of the explicit inverse is $\Theta(n^3\log(nH))$. The lower bound holds even for unimodular inputs when the entries share a single denominator.
\end{theorem}
\begin{proof}
Cramer's rule and Hadamard's inequality give the upper bound, since the determinant and each cofactor have $O(n\log(nH))$ bits. For $n=2,3$, the inverse of $I_n-He_1e_2\tr$ has an entry equal to $H$, which gives the lower bound in these dimensions.

\emph{Construction.}
For $n\ge4$, let $m$ be the largest power of two at most $n/2$, so $n/4<m\le n/2$. Let $J$ be the $m\times m$ shift with ones on the first superdiagonal. The recursion below gives a sign matrix $Q$ with $Q\tr Q=mI_m$.
\[
 Q_1=(1),\qquad Q_{2u}=\begin{pmatrix}Q_u&Q_u\\Q_u&-Q_u\end{pmatrix},\qquad Q=Q_m.
\]
Set
\begin{equation}\label{eq:hard}
 A_*=\begin{pmatrix}I_m&HQ\\HJQ\tr&I_m\end{pmatrix}
      \oplus I_{n-2m},
\end{equation}
omitting the last summand if $2m=n$. Left multiplication by $J$ shifts the rows of $Q\tr$ and inserts a zero row, so $\mx{A_*}=H$. The product $(HJQ\tr)(HQ)=mH^2J$ makes the Schur complement of the first identity block equal to $S=I_m-mH^2J$. Since $S$ is unit triangular, $\det A_*=1$.

\emph{Counting bits.}
The second diagonal block of $A_*^{-1}$ is the finite geometric sum
\[
 S^{-1}=\sum_{u=0}^{m-1}(mH^2)^u J^u,\qquad
 (S^{-1})_{ij}=(mH^2)^{j-i}\quad(i\le j).
\]
There are $\Theta(m^2)$ entries with $j-i\ge m/2$. Each requires at least $(m/2)(\log m+2\log H)=\Omega(n\log(nH))$ bits. A shared denominator cannot reduce the bit length of these integer numerators.
\end{proof}

For this family, $\adj(A_*)=A_*^+=A_*^{-1}$. Thus the same lower bound holds for the adjugate and the Moore--Penrose inverse.

\subsection{Arithmetic and fractional parts}\label{sec:previous}
We use quasi-linear integer multiplication, division, extended gcd and rational reconstruction \cite{BL19,BLS}. Write $\op{\cdot}$ for the Euclidean norm or its induced matrix norm, and $\ctr_m$ for entrywise centering in $[-m/2,m/2)$. For $m>1$, we reduce fractions modulo $m$ only when their reduced denominators are units. For $m=1$ we center modulo one.

For a nonsingular integer matrix $P$ of order $m$, the least common denominator of $P^{-1}$ is the largest Smith invariant $s$ of $P$. Indeed, unimodular transformations preserve this denominator, and every Smith invariant divides the last. In particular, $s\mid|\det P|$. Writing $F=(sP^{-1})\bmod s$ in least nonnegative residues gives the fractional parts $F/s$ of $P^{-1}$.

\begin{lemma}[Fractional parts by Smith multipliers]\label{lem:bls}
For a nonsingular matrix $P\in\Z^{m\times m}$, a Las Vegas algorithm computes the least
denominator $s$ of $P^{-1}$, the residue $F=(sP^{-1})\bmod s$ and $|\det P|$
in $\so(m^3 h(P))$ expected bit operations using classical matrix multiplication.
\end{lemma}

\newpage
\begin{proof}
\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
\setlength{\belowdisplayshortskip}{4pt}
The scalar case is immediate. Let $m\ge2$ and $h=h(P)$. Birmpilis, Labahn and
Storjohann \cite[Theorem~49]{BLS} compute the Smith form $S=\operatorname{diag}(d_1,\ldots,d_m)$
and unimodular $U,V$ with $PV=US$. Their outer product adjoint formula
\cite[Lemma~56 and Theorem~57]{BLS} uses
\[
 v_i=V_{:,i}\bmod d_i,\qquad w_i=(U^{-1})_{i,:}\bmod d_i\qquad(1\le i\le m).
\]
With multiplication cost $\mathsf M$ and extended gcd cost $\mathsf B$,
one multiplier attempt and one evaluation of the formula with a valid radix cost
\[
 O\!\left(m^\omega\mathsf B(h)\log^2(2m)+m^\omega\mathsf M(h)\log(2m)\right)
\]
bit operations. Quasi-linear integer arithmetic permits $\omega=3$ \cite[Section~1]{BLS}.

\emph{Smith multipliers.}
The algorithm of \cite[Theorem~49]{BLS} computes Smith massagers
for $2P$ and a partially linearized matrix (Theorem~48). Classical multiplication
suffices in Lemmas~52 and~53, which use $O(m)$ digit columns of $O(h)$-bit entries.

For each call, run up to eight independent trials, stopping at the first success.
The proof of \cite[Theorem~19]{BLS} gives success probability at least $1/4$ per trial.
Conditional on its input, each call thus fails with probability at most $(3/4)^8<1/8$.
The perturbation fails with probability below $1/2$ \cite[Theorem~39]{BLS}.\footnote{In
\cite[Lemma~43, (30)]{BLS}, the last inequality is reversed. Retain the first
bound $4/[p(p-2)]$ and sum over all odd integers $j\ge11$. The sum telescopes to
$2\sum_{r\ge5}(1/(2r-1)-1/(2r+1))=2/9<0.23$, preserving the
probability estimate in Theorem~49.}
A union bound gives success probability at least $1-2/8-1/2=1/4$ per multiplier
attempt. With fresh random bits, at most four attempts suffice in expectation.

\emph{Integrality test.}
To test $aP^{-1}B$ for integrality \cite[Theorem~18]{BLS}, where
$a\in\Z_{>0}$ and $B\in\Z^{m\times b}$, return zero if $B=0$. Otherwise take $X$
as in \cite[Lemma~13]{BLS}, set $T=2am\mx B$ and choose the least positive
$k=2^j-1$ and $\ell$ with
\[
 X^k>2a m^{m/2+1}\mx P^{m-1}\mx B,\qquad X^\ell>2m\mx P\,T .
\]
By \cite[Lemma~15]{BLS}, $P^{-1}=E+X^kP^{-1}R$ with $\mx E\le0.6X^k$.
Thus $R=(I-PE)/X^k$ satisfies $\mx R\le m\mx P$.
For $Y=aP^{-1}RB=(aP^{-1}B-aEB)/X^k$, cofactors give
$\mx Y<1/2+0.6am\mx B<T$. Its denominators are coprime to $X$,
so $Y$ is integral exactly when $aP^{-1}B$ is.

Apply \cite[Theorem~17]{BLS} to $(aRB)\bmod X^\ell$ at precision $\ell$,
which may exceed $k$. Center the result to get $C=\ctr_{X^\ell}(Y)$.
If $Y$ is integral, $C=Y$ since $T<X^\ell/2$. Conversely, if $\mx C<T$,
then $X^\ell$ divides $PC-aRB$ and $\mx{PC-aRB}<3m\mx P\,T/2<X^\ell$,
so $C=Y$. If $\mx C\ge T$, report nonintegrality. Otherwise return $X^kC\bmod a$.
The size hypotheses of Theorem~18 give $k=O(m)$ and $b\ell=O(m)$,
as required by Lemma~15 and Theorem~17.

\emph{Reduced rows.}
By \cite[Corollaries~26 and~51 and Theorem~27]{BLS}, the partial column
linearization $D$ of $U$ is unimodular of order $N<2m$ and height $O(h)$,
with $U^{-1}$ the leading block of $D^{-1}$. Keep the multipliers and retry only
the initialization of $X\ge\max\{10^4,3.61N^2\mx D\}$ for $D$, which takes
at most two trials in expectation \cite[Lemma~13]{BLS}.
For the least $k=2^\ell-1\ge N$,
the expression $E$ in \cite[Lemma~15]{BLS} satisfies
$\mx E\le0.6X^k$ and $D^{-1}-E\in X^k\Z^{N\times N}$.
Since $\mx{D^{-1}}\le(N\mx D)^{N-1}\le X^{N-1}$, this forces $E=D^{-1}$
over $\Z$. Thus we may evaluate row $i$ modulo $d_i$ even if $\gcd(X,d_i)>1$.
At each of $O(\log m)$ levels, multiplying row $i$ by a short matrix and
reducing powers of $X$ cost $\so(m^2(h+\log(2d_i)))$. Since
$\sum_i\log(2d_i)=m+\log|\det P|=O(mh)$ by Hadamard's bound, all rows cost $\so(m^3h)$.

\emph{Accumulating the outer products.}
From $P^{-1}=VS^{-1}U^{-1}$ we have $F\equiv\sum_i(s/d_i)v_iw_i\bmod s$.
Following \cite[Algorithm~4.10]{S}, set $d_0=1$, $T_0=0$ and compute
\[
 T_i=\big((d_i/d_{i-1})T_{i-1}+v_iw_i\big)\bmod d_i\qquad(1\le i\le m).
\]
Scaling by $d_i/d_{i-1}$ carries multiples of $d_{i-1}$ to multiples of $d_i$.
Thus $T_i\equiv\sum_{j\le i}(d_i/d_j)v_jw_j\pmod{d_i}$ and $T_m=F$,
including $F=0$ for $s=1$. The total cost, including $|\det P|=\prod_i d_i$,
is $\so(m^2\sum_i\log(2d_i))=\so(m^3h)$ bit operations.
\end{proof}

\newpage
\subsection{Choosing the widths and moduli}
Pan and Zhao \cite{PZ} used random augmentation to improve numerical conditioning. We append a single random border to $A$, invert the enlarged matrix and then remove the border in stages. As we halve the width, the required precision rises and the bound on the rank of the correction falls.

Let $K$ be the largest power of two strictly below $n$, so $n/2\le K<n$. Set
\[
 \lev=\{0\}\cup\{2^i:0\le i\le\log K\},\qquad
 t=|\lev|,\qquad M=\max\{\mx A,32K\},\qquad L=2nM .
\]
Let $P_k$ consist of $A$ and the first $k$ rows and columns of the border. For $k\in\lev$, set
\begin{equation}\label{eq:threshold}
 m_k=n+k,\qquad a_k=\left\lceil\frac{n}{k+1}\right\rceil,\qquad
 H_k=L^{a_k+5}.
\end{equation}
The tentative bound $H_k$ on $\mx{P_k^{-1}}$ determines the working precision. The fractional parts give the numerator modulo its least denominator. A residue modulo a power of a common prime then determines the integer parts, subject to a size test. The required precision rises from $O(h(A))$ bits at width $K$ to $O(nh(A))$ bits at width zero. Lemma~\ref{lem:crt} proves that the test certifies exactness.

There are two kinds of retries. If the Smith multiplier routine reports failure, Lemma~\ref{lem:bls} repeats the computation on the same $P_k$. Only a failed prime or size test requires a new border.

\medskip\hrule\medskip
\noindent\textbf{Algorithm 1. Exact inversion by nested random borders}\\
\textbf{Input.} A nonsingular $A\in\Z^{n\times n}$ with $n\ge2$.\\
\textbf{Output.} The least-denominator pair $(C,s)$ for $A^{-1}$ and the signed determinant of $A$.
\begin{enumerate}\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\item \textbf{Sample one border.} Complete $A$ to $P_K$ of order $n+K$ by drawing the remaining entries independently and uniformly from $\{0,\ldots,32K-1\}$. Take $P_k$ to be the leading principal submatrix of order $m_k$, so $P_0=A$.
\item \textbf{Choose a common prime.} Draw $p$ independently and uniformly from the first $16nt\lceil\log L\rceil$ odd primes. If any $P_k$ is singular modulo $p$, restart at step~1. Retain $\det A\bmod p$ for step~4.
\item \textbf{Remove the border.} Visit the widths $k\in\lev$ in descending order. At each width, start with $q_k=p$ and repeatedly square $q_k$ until $q_k>2(LH_k+1)$.
\begin{enumerate}\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\item \emph{Compute the modular inverse.} For $k=K$, compute $R_K=P_K^{-1}\bmod q_K$ by elimination. Otherwise let $j$ be the preceding width. Reduce the previously certified exact inverse $C_j/s_j$ modulo $q_k$, partition after row and column $m_k$, and compute
\begin{equation}\label{eq:schur}
 (s_j^{-1}C_j)\bmod q_k=
 \begin{pmatrix} X&U\\ V&D\end{pmatrix},\qquad
 R_k=(X-UD^{-1}V)\bmod q_k .
\end{equation}
\item \emph{Reconstruct the numerator.} Apply Lemma~\ref{lem:bls} to $P_k$ to obtain $s_k,F_k$ and $|\det P_k|$. At $k=0$, retain $|\det A|$ for step~4. Compute the unique centered solution $C_k$ modulo $s_kq_k$ of
\begin{equation}\label{eq:crt}
 C_k\equiv F_k\pmod{s_k},\qquad C_k\equiv s_kR_k\pmod{q_k}.
\end{equation}
\item \emph{Certify the result.} If $\mx{C_k}>s_kH_k$, restart at step~1. Otherwise retain $(C_k,s_k)$ as the exact representation of $P_k^{-1}$.
\end{enumerate}
\item \textbf{Recover the sign.} Of the two candidates $\pm|\det A|$, choose the one that agrees with $\det A\bmod p$ from step~2. Return $(C_0,s_0,\det A)$.
\end{enumerate}
\hrule\medskip
\lead{Example.}
For $n=25$ the widths are $16,8,4,2,1,0$. In the transition from $8$ to $4$, the block $D$ has order $4$ and the correction $UD^{-1}V$ has rank at most $4$. Reducing the certified pair $C_8/s_8$ modulo $q_4$ supplies the extra digits needed at width $4$. The residue modulo $q_8$ alone may be insufficient.

\newpage
\subsection{Correctness of Algorithm 1}\label{sec:cert}
After step~2, each $P_k$ is invertible over $\Q$ and modulo every power of $p$. Its least denominator $s_k$ divides $|\det P_k|$ and is therefore a unit modulo $q_k$. We prove by induction that every accepted pair satisfies $C_k/s_k=P_k^{-1}$ over $\Q$.

\begin{lemma}[Deleting a border]\label{lem:schur}
If $C_j/s_j=P_j^{-1}$, then $D$ in \eqref{eq:schur} is invertible modulo $q_k$ and $P_kR_k\equiv I\pmod{q_k}$.
\end{lemma}
\begin{proof}
Work in $\Z/q_k\Z$ and write
\[
 P_j=\begin{pmatrix}P_k&B\\ E&G\end{pmatrix},\qquad
 P_j^{-1}=\begin{pmatrix}X&U\\ V&D\end{pmatrix}.
\]
The Schur complement $S=G-EP_k^{-1}B$ has unit determinant because $\det P_j=\det P_k\det S$. Block elimination gives $D=S^{-1}$. The first block row of $P_jP_j^{-1}=I$ yields
\[
 P_kX+BV=I,\qquad P_kU+BD=0 .
\]
Right-multiply the second identity by $D^{-1}V$ and subtract it from the first to obtain $P_k(X-UD^{-1}V)=I$. For both $P_K$ and $D$, invertibility modulo $p$ guarantees a unit pivot after row swaps at each elimination step.
\end{proof}

Checking $P_kC_k=s_kI$ directly would require a full product at high precision. The size test avoids that product by forcing every residual entry to be smaller in magnitude than a known divisor.

\begin{lemma}[Reconstruction]\label{lem:crt}
If $P_kR_k\equiv I\pmod{q_k}$, acceptance at width $k$ implies $P_kC_k=s_kI$ over $\Z$. If $\mx{P_k^{-1}}\le H_k$, the test always accepts.
\end{lemma}
\begin{proof}
Omit the subscript $k$. Since $\gcd(s,q)=1$, Chinese remaindering gives
\[
 C=\ctr_{sq}\!\left(F+s\big((R-s^{-1}F)\bmod q\big)\right).
\]
The true numerator $C^\ast=sP^{-1}$ satisfies both congruences in \eqref{eq:crt}, including the vacuous first congruence when $s=1$. Thus $sq$ divides every entry of $C-C^\ast$ and of $PC-sI=P(C-C^\ast)$. If the test accepts, then
\[
 \mx{PC-sI}\le m_kM\mx C+s\le s(LH_k+1)<sq .
\]
Hence $PC=sI$. Conversely, if $\mx{P^{-1}}\le H_k$, then $\mx{C^\ast}\le sH_k<sq/2$. Centering recovers $C^\ast$ itself, so the test accepts.
\end{proof}

Elimination gives the initial modular inverse, and Lemma~\ref{lem:crt} certifies the pair at width $K$. Lemmas~\ref{lem:schur} and~\ref{lem:crt} propagate this invariant down to $P_0=A$. Finally, $p$ is odd and $p\nmid\det A$, so the two possible signs give distinct residues.

\lead{Recovering the condition-dependent bound.}
Without a border, the same certificate yields the condition-dependent bound in Section~\ref{sec:comparison}. Storjohann \cite[Corollary~5.17]{S} states the bound with a $1+o(1)$ exponent. As in \cite[(5.14)--(5.15)]{S}, we separate exact reconstruction from work at the current precision.

Compute $s,F$ once by Lemma~\ref{lem:bls} and choose an odd prime $p\nmid\det A$ as in \cite[Lemma~13]{BLS}. Start with $H=2^{h(A)}$. Use Newton iteration to lift the inverse modulo the least power $q$ of $p$ exceeding $2(LH+1)$ and apply Lemma~\ref{lem:crt} with $P=A$. Square $H$ after each rejection. Once $H\ge\mx{A^{-1}}$, acceptance is certain. The final precision is $O(h(A)+\log\kappa(A))$ bits, and Hadamard's bound limits the number of trials to $O(\log(2n))$. Summing the geometrically increasing lifting costs and adding the exact checks gives the stated expected bound.

\newpage
\subsection{Simultaneous bounds on the inverse entries}
Call a border \emph{good} if every $P_k$ with $k\in\lev$ is nonsingular and satisfies $\mx{P_k^{-1}}\le H_k$. For a fixed width $k$, the added columns let us cancel the components along the last $k$ left singular vectors of $A$. The added rows then determine the remaining $k$ degrees of freedom. One projection estimate controls both steps.

\begin{lemma}[Discrete projection]\label{lem:projection}
Let $V\in\R^{d\times k}$ have orthonormal columns. Let $G$ be a $d\times k$ matrix with independent entries uniform on $\{0,\ldots,32K-1\}$. With probability at least $1-k/(32K)$, $V\tr G$ is nonsingular and
\[
 \op{(V\tr G)^{-1}}\le 3\sqrt{dk}.
\]
\end{lemma}
\begin{proof}
Fix $i$ and condition on all columns of $G$ except $G_{:,i}$. Choose a unit vector $v_i$ orthogonal to the images of the fixed columns under $V\tr$. Since $\op{Vv_i}=1$, some coordinate of $Vv_i$ has magnitude at least $1/\sqrt d$. Condition on all but that coordinate of $G_{:,i}$. The resulting values of $v_i\tr V\tr G_{:,i}$ are spaced by at least $1/\sqrt d$, so at most one has magnitude below $1/(3\sqrt d)$. A union bound shows that all $k$ dot products meet this lower bound except with probability at most $k/(32K)$. When these bounds hold, take any unit vector $x$ and choose $i$ with $|x_i|\ge1/\sqrt k$. Then
\[
 \op{V\tr Gx}\ge |v_i\tr V\tr Gx|
 = |x_i|\,|v_i\tr V\tr G_{:,i}|\ge \frac{1}{3\sqrt{dk}} .
\]
This bounds the smallest singular value from below.
\end{proof}

\begin{lemma}[Good borders]\label{lem:good}
The border in Algorithm~1 is good with probability at least $7/8$.
\end{lemma}
\begin{proof}
Fix $k>0$ in $\lev$. Write $P_k$ as $[A\ B]$ followed by $k$ rows $W$. For an arbitrary right-hand side $(f,g)$ of norm at most one, we construct a solution to $P_kz=(f,g)$ of norm at most $H_k$. Every submatrix of $P_k$ has spectral norm at most the Frobenius norm of $P_k$, which is at most $(n+k)M\le L$. Order the singular values of $A$ from largest to smallest. Since the last $k+1$ are at most $\sigma_{n-k}(A)$, integrality gives
\[
 1\le|\det A|\le L^{n-k-1}\sigma_{n-k}(A)^{k+1},
 \qquad \sigma_{n-k}(A)^{-1}\le L^{a_k}.
\]

\emph{Solve the first $n$ equations.} Let $V$ contain the last $k$ left singular vectors of $A$. Lemma~\ref{lem:projection} gives $\op{(V\tr B)^{-1}}\le 3\sqrt{nk}\le L$ except with probability at most $k/(32K)$. Set
\[
 y=(V\tr B)^{-1}V\tr f,\qquad x=A^{-1}(f-By),\qquad z_0=(x,y).
\]
Since $V\tr(f-By)=0$, only the first $n-k$ singular values enter the bound on $x$. Hence $\op y\le L$, $\op x\le L^{a_k}(1+L^2)$ and $\op{z_0}\le3L^{a_k+2}$.

\emph{Satisfy the last $k$ equations.} Let $T$ have orthonormal columns spanning the $k$-dimensional kernel of $[A\ B]$. Conditional on $B$, the basis $T$ is fixed and the entries of $W$ remain independent and uniform. Applying Lemma~\ref{lem:projection} to $T\tr W\tr$ gives $\op{(WT)^{-1}}\le3\sqrt{(n+k)k}\le L$ with the same failure bound. Now
\[
 z=z_0+T(WT)^{-1}(g-Wz_0)
\]
preserves the first $n$ equations and satisfies $Wz=g$. Its norm is at most $3L^{a_k+2}+L(1+3L^{a_k+3})\le H_k$. This proves invertibility and $\mx{P_k^{-1}}\le\op{P_k^{-1}}\le H_k$.

\emph{Combine the widths.} At $k=0$ the determinant bound gives $\op{A^{-1}}\le L^{n-1}$. The positive widths sum to $2K-1$. A union bound over both projections at each width gives failure probability at most $2(2K-1)/(32K)<1/8$, regardless of dependence across widths. The singular vectors and orthonormal bases enter only the analysis.
\end{proof}

\newpage
\subsection{Expected bit complexity}
\begin{proof}[Proof of the Las Vegas bound in Theorem~\ref{thm:main}]
Put $h=h(A)$. Then $\log L=O(h)$ and $t=O(\log n)$. We count all work in a trial, including work discarded after a failed test.

\lead{Probability of success.} Conditional on a good border, the product of the $t$ determinants is nonzero and has magnitude at most $L^{2nt}$. At most $2nt\lceil\log L\rceil$ distinct primes divide it. The prime in step~2 therefore passes every test with probability at least $7/8$. On a good border this guarantees acceptance at all widths by Lemma~\ref{lem:crt}. Combining the two probabilities using Lemma~\ref{lem:good} gives success probability at least $(7/8)^2=49/64$.

\lead{Sampling and testing.} The $u$th prime is $O(u\log(2u))$. Sieving the required primes costs $\so(nh)$ bit operations and gives $\log p=O(\log(nh))=O(h)$. Sampling the border, reducing the matrices modulo $p$ and testing all $t$ matrices by elimination cost $\so(n^3h)$ bit operations in total.

\lead{Modular inversion.} Let $w_k=\lceil\log(2q_k)\rceil$. If a squaring is needed, the last one at most doubles the preceding bit length, so \eqref{eq:threshold} gives
\begin{equation}\label{eq:width}
 w_k=O(\log p+\log L+\log H_k)=O\!\left(\frac{nh}{k+1}\right).
\end{equation}
Repeated squaring constructs $H_k$ and $q_k$ in $\so(w_k)$ bit operations. Each ring operation or inversion of a unit costs $\so(w_k)$ bit operations. Since $w_K=O(h)$, the initial elimination costs $\so(n^3h)$. For $k<K$, the block $D$ has order $r=j-k=\max\{1,k\}$. Inverting $D$, forming $UD^{-1}$ and multiplying by $V$ take $O(r^3)$, $O(nr^2)$ and $O(n^2r)$ modular operations, respectively. The bit cost at every such width, including $k=0$, is therefore
\[
 \so\!\left((r^3+nr^2+n^2r)w_k\right)
 =\so\!\left(n^2(k+1)\frac{nh}{k+1}\right)=\so(n^3h).
\]

\lead{Exact arithmetic.} Since $h(P_k)=O(h)$, Lemma~\ref{lem:bls} costs $\so(n^3h)$ expected bit operations and Hadamard's inequality gives $\log(2s_k)=O(nh)$. Even in a rejected trial, centering modulo $s_kq_k$ limits each numerator entry to $O(nh)$ bits. Reducing the preceding exact inverse, reconstructing by \eqref{eq:crt} and testing the sizes each take $\so(nh)$ bit operations per entry. This includes reading the full numerator even when the new modulus is short.

\lead{Cost per width.}
The table separates modular operations at the current precision from operations on the full numerators. Here $r=\max\{1,k\}$ for $k<K$.
\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Operation & Number of scalar operations & Bits per operand\\
\midrule
Initial elimination at $K$ & $O(n^3)$ & $O(h)$\\
Inversion of $D$ & $O(r^3)$ & $O(nh/(k+1))$\\
Products $UD^{-1}$ and $(UD^{-1})V$ & $O(nr^2+n^2r)$ & $O(nh/(k+1))$\\
Reduction of the preceding inverse & $O(n^2)$ & $O(nh)$\\
Reconstruction and size test & $O(n^2)$ & $O(nh)$\\
\bottomrule
\end{tabular}
\end{center}
The call to Lemma~\ref{lem:bls} at width zero also yields $|\det A|$, leaving only the sign test. No step requires a full $n\times n$ matrix product at the final precision.

\lead{Total cost.} There are $O(\log n)$ widths, so conditional on reaching any trial its expected cost is $\so(n^3h)$. Fresh randomness bounds the probability of reaching trial $i$ by $(15/64)^{i-1}$. Summing the geometric series proves \eqref{eq:main}. Lemma~\ref{lem:bls} supplies the least denominator at width zero, and reducing the output fractions individually costs $\so(n^3h)$.
\end{proof}

\clearpage
\setlength{\parskip}{1.5pt}
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\section{Deterministic fractional inversion and normal forms}\label{sec:frac}
We compute $A^{-1}$ modulo one directly. These residues determine the Hermite and Smith normal forms (Corollaries~\ref{cor:hermite} and~\ref{cor:smith}). Section~\ref{sec:realborder} uses the same algorithm for full inversion.

\begin{theorem}[Deterministic fractional inversion and signed determinant]\label{cor:frac}
For every nonsingular $A\in\Z^{n\times n}$, the fractional parts of $A^{-1}$, their least common denominator and the signed determinant of $A$ can be computed deterministically in $\so(n^3h(A))$ bit operations.
\end{theorem}

For $Y\in\Q^{n\times n}$, let $[Y]\colon\Z^n\to(\Q/\Z)^n$ map $v$ to $[Yv]$.
The order of a vector modulo one is its least common denominator.
For nonsingular $U\in\Z^{n\times n}$, the kernel of $[U^{-1}]$ is $U\Z^n$, so
\begin{equation}\label{eq:image}
 |\im[U^{-1}]|=[\Z^n:U\Z^n]=|\det U|.
\end{equation}
Even a cyclic image can have large denominators in every column. Equation~\eqref{eq:image} bounds the number of large cyclic subgroups we must remove. Given a lifting prime $p\nmid\det U$, we compute $[U^{-1}]$. Lemma~\ref{lem:order} then gives the signed determinant and generators for both normal forms. Section~\ref{sec:prime} finds $p$ without knowing $\det U$.

\lead{Arithmetic costs.}
Fix a rational bilinear scheme for square matrix multiplication with attainable
exponent $2<\tau<5/2$ \cite{CW}. Clearing its fixed denominators adds $O(1)$ bits
per recursion level. Thus multiplying two matrices of order $n$ with $w$-bit entries
costs $\so(n^\tau(w+\log n))$ bit operations. An \emph{admissible} prime is odd
and divides none of these denominators. Over its prime field, rank and a nonsingular
minor of maximum order cost $\so(n^\tau)$ field operations \cite{JPS}.

\lead{Bounded rational reconstruction.}
For $0\le x<P$ and $N,D\ge1$ with $2ND<P$, we seek a reduced fraction $a/b$
with $|a|\le N$, $1\le b\le D$, $\gcd(b,P)=1$ and $a\equiv bx\pmod P$.
Cross multiplication gives uniqueness. The power-of-two reconstruction in
\cite{BL19} extends to any modulus $P$ as follows.

For $x=0$ return $0/1$. Otherwise start the extended Euclidean algorithm
with $(r_0,t_0)=(P,0)$ and $(r_1,t_1)=(x,1)$. Use nonnegative remainders,
including the terminal zero.
Stop at the first consecutive rows $(r_{i-1},t_{i-1}),(r_i,t_i)$ with $r_i\le N<r_{i-1}$.
They form a basis of $\{(a,b)\in\Z^2:a\equiv bx\pmod P\}$ since each step is
unimodular. Write a solution as $(a,b)=u(r_{i-1},t_{i-1})+v(r_i,t_i)$.
Then $|a|\le N$ forces $v\ne0$ and $uv\le0$. Since $t_{i-1}t_i\le0$,
we have $|t_i|\le b\le D$. Taking determinants gives
$|u|P=|at_i-br_i|\le2ND<P$, so $u=0$ and reducedness forces $|v|=1$.
Normalize the sign of $(r_i,t_i)$ so that the denominator is positive.
Check the bounds, coprimality conditions and congruence before any cancellation.
If any check fails, no solution exists.

With threshold $N+1$, the fast Euclidean algorithm of Wang and Pan
\cite[Theorem~4.2 and Remark~4.3(ii)]{WP} finds the crossing
$r_{i-1}\ge N+1>r_i$ and the corresponding transition matrix in
$\so(\log P)$ bit operations. In their notation, left multiplication by
$Q_{i-1}^{-1}$ takes the initial rows to the stopping pair. This multiplication
and the final checks fit the same bound.

\subsection{A bounded representative of the inverse}\label{sec:oddfrac}
Fix $H=\mx U$, $h=h(U)$ and a prime $p\nmid\det U$ with $\log p=O(h)$.
Double-plus-one lifting \cite[Lemma~15]{BLS} represents $U^{-1}$ modulo one
by a scalar times a bounded matrix $Y$ and lets us query $Y$ without forming it.

\begin{lemma}[Lifted representation]\label{lem:lift}
Let $X$ be the least power of $p$ at least $2^{4h}$ and $k$ the least integer of the form $2^j-1$ with $k\ge4n$. In $\so(n^3h)$ bit operations one can construct an integer matrix $R$ and an implicit representation of $Y=U^{-1}R$ such that
\[
 \mx R\le nH,\qquad \mx Y\le2,\qquad
 [U^{-1}]=X^k[Y],\qquad |\im[Y]|=|\det U|.
\]
For an integer vector $v$ with $\mx v\le 2^{3nh}$, each of $Yv$, $v\tr Y$ and $U^{-1}v$ can then be computed exactly in $\so(n^\tau h)$ bit operations.
\end{lemma}
\begin{proof}
For $\ell=1,3,7,\ldots,k$ maintain
\begin{equation}\label{eq:lift}
 UD_\ell=I-X^\ell R_\ell,\qquad
 \mx{D_\ell}\le X^\ell,\qquad \mx{R_\ell}\le nH.
\end{equation}
Compute $D_1=\ctr_X(U^{-1})$ by elimination modulo $p$ and Newton lifting. Each Newton step replaces $V$ by $V(2I-UV)$, squaring $I-UV$ and doubling the precision up to the target modulus $X$. Set $R_1=(I-UD_1)/X$. This initialization costs $\so(n^3h)$ bit operations.

For each subsequent level use
\begin{align}
 C_\ell&=\ctr_X(D_1R_\ell^2),&
 R_{2\ell+1}&=(R_\ell^2-UC_\ell)/X,\label{eq:liftrec}\\
 D_{2\ell+1}&=D_\ell(I+X^\ell R_\ell)+X^{2\ell}C_\ell .\nonumber
\end{align}
Since $UD_1\equiv I\pmod X$, the choice of $C_\ell$ makes $R_{2\ell+1}$ integral. Multiplying the last identity by $U$ gives the next instance of \eqref{eq:lift}. The two size bounds follow from
\[
 \mx{R_{2\ell+1}}\le n(nH)^2/X+nH/2\le nH,\qquad
 \frac{\mx{D_{2\ell+1}}}{X^{2\ell+1}}
 \le X^{-\ell-1}+n^2H/X+1/2\le1 .
\]
These inequalities use only the lower bound on $X$. We store $D_1$, the matrices $R_\ell$ and the corrections $C_\ell$, leaving all larger $D_\ell$ implicit. The $O(\log n)$ stored matrices have $O(h)$-bit entries and cost $\so(n^\tau h)$ bit operations to construct after initialization.

Taking $R=R_k$ gives $Y=(U^{-1}-D_k)/X^k$. Hadamard's inequality bounds both $|\det U|$ and $\mx{U^{-1}}$ by $2^{nh}$. Together with \eqref{eq:lift}, this gives $\mx Y\le2$ and $[U^{-1}]=X^k[Y]$. All denominators of $Y=U^{-1}R$ divide $|\det U|$, which is coprime to $X$. Hence multiplication by $X^k$ is an automorphism of $\im[Y]$, whose order now follows from \eqref{eq:image}.

\lead{Evaluating a query.}
Since $D_k\equiv U^{-1}\pmod{X^k}$, evaluating $D_kRv$ or $v\tr D_kR$ gives a residue of $Yv$ or $v\tr Y$. Use the \emph{full modulus $X^k$ throughout}, even in recursive calls at levels $\ell<k$. Each level of \eqref{eq:liftrec} involves just one recursive application of $D_\ell$. For a column, apply $I+X^\ell R_\ell$ before the recursive call. For a row, apply it afterwards. Evaluate the additive correction on the original argument of the call.

This takes $O(\log n)$ products of a short matrix with a long vector. Splitting the $O(nh)$-bit vector entries into $O(n)$ columns or rows of $h$-bit digits reduces each product to a square matrix multiplication. Recombine the digits with a balanced tree of shifts and additions, processing $O(n^2h)$ bits at each level.

Each exact answer has denominator at most $2^{nh}$ and numerator of magnitude at most $2n\,2^{4nh}$ per coordinate. Omitting $R$ gives $U^{-1}v$, with numerator bound $n\,2^{5nh}$. In both cases $2ND\le2n\,2^{6nh}<X^k$, since $X^k\ge2^{16nh}$. Rational reconstruction thus gives the exact vector within the total query cost $\so(n^\tau h)$.
\end{proof}

\subsection{Removing a cyclic subgroup of large order}
Put $T=\lceil\sqrt n\rceil h$. We maintain a rational matrix $Z$, initially $Y$, in the form
\begin{equation}\label{eq:residual}
 Z=Y-\sum_{i=1}^r E_i,\qquad E_i=\ctr_1(a_i b_i\tr/e_i).
\end{equation}
The equality holds over $\Q$. Each correction is an outer product modulo one, although centering can increase its rank over $\Q$. The choice of $T$ balances the number of exact queries against the precision needed to reconstruct the residual columns. Each removal reduces the logarithm of the image order by more than $T$. Section~\ref{sec:batch} shows how to reconstruct columns of order at most $2^T$ at $O(T)$-bit precision.

\begin{lemma}[Cyclic removal]\label{lem:remove}
Given the index $j$ of a column of $[Z]$ of order greater than $2^T$, one can use $O(\log n)$ row and column queries to $[Z]$ to find integers $d,e$ and vectors $a,b$ modulo $e$ with
\[
 d>2^T,\qquad d\mid e,\qquad e\le d^2,
 \qquad |\im[Z-\ctr_1(ab\tr/e)]|=|\im[Z]|/d .
\]
The new order of each individual column divides its old order. All query vectors have entries of magnitude at most $2^{3nh}$.
\end{lemma}
\begin{proof}
Start with $v=e_j$. At each iteration let $c=[Zv]$ have order $d>2^T$. We first find a representative $m\in\Z^n$ and an integer row $u\tr$ satisfying
\begin{equation}\label{eq:primitive}
 c=[m/d],\qquad u\tr m=1+d .
\end{equation}
The exact equality in \eqref{eq:primitive} will force the kernel of the removal map to have order $d$.

\lead{A primitive representative.}
Write $c=[M/d]$ with $0\le M_j<d$. Minimality of $d$ gives $\gcd(M_1,\ldots,M_n,d)=1$. Keep the first $n-1$ coordinates, replacing $M_1$ by $d$ if it is zero. Let $g$ be the gcd of these coordinates and put
\[
 g'=\frac{g}{\gcd(g,d^{\lceil\log(2g)\rceil})}.
\]
Compute the power modulo $g$. Then $g'$ is the largest divisor of $g$ coprime to $d$. Choose $0\le m_n<dg'$ congruent to $M_n$ modulo $d$ and to $1$ modulo $g'$. Every prime dividing $g$ either divides $d$, in which case it cannot divide $M_n$, or divides $g'$, in which case $m_n$ is congruent to one modulo that prime. Thus $m$ is primitive and $\mx m\le d^2$.

Extended gcd gives a solution of \eqref{eq:primitive}. Reduce $u_2,\ldots,u_n$ modulo $m_1$ and solve for $u_1$. Then $\mx u\le1+d+nd^2\le2^{3nh}$. A balanced gcd tree computes the coefficients in $\so(n\log d)$ bit operations. Before the final reduction, a coefficient is a product along a path of length $O(\log n)$ of integers with $O(\log d)$ bits.

\lead{Controlling the denominator of the correction.}
Let $\rho=[u\tr Z]$ have order $e$. Since $\rho v=[1/d]$, we have $d\mid e$. If $e>d^2$, write $\rho=[b\tr/e]$ and use extended gcd to find $w$ with $b\tr w\equiv1\bmod e$ and entries in $[0,e)$. Then $[u\tr Zw]=[1/e]$, so the order of $[Zw]$ is a multiple of $e$. Replace $v$ by $w$ and repeat. Each replacement more than doubles the logarithm of the order. Initially all denominators divide $|\det U|$, and the integer maps below preserve this divisibility. Thus the logarithm starts above $T$ and never exceeds $nh$, giving $O(\log n)$ iterations.

\lead{Exact change in image order.}
When $e\le d^2$, set $a=m\bmod e$, write $\rho=[b\tr/e]$, and subtract $E=\ctr_1(ab\tr/e)$. Modulo one the update is
\[
 [Z-E]=(I-mu\tr)[Z],\qquad \det(I-mu\tr)=1-u\tr m=-d .
\]
By Smith normal form, the kernel of $I-mu\tr$ on $(\Q/\Z)^n$ has order $d$. It contains $c$ since $(I-mu\tr)m/d=-m$. As $c$ has order $d$, the kernel equals the cyclic subgroup generated by $c$ and lies in $\im[Z]$. The image order therefore falls by the factor $d$. Since the update is an integer map modulo one, the new order of each column divides its old order.
\end{proof}

After any sequence of removals, \eqref{eq:image} and Lemma~\ref{lem:remove} give
\begin{equation}\label{eq:mass}
 \sum_i\log d_i\le nh,\qquad r\le\sqrt n,\qquad
 \sum_i\log e_i\le2nh,\qquad \mx Z\le 2+r/2\le n+2 .
\end{equation}
The last estimate uses centering in \eqref{eq:residual}. Each $e_i$ is coprime to $p$.

\lead{Implementing the queries.}
For a column query, compute $Yv$ by Lemma~\ref{lem:lift}. For each $i$, evaluate $b_i\tr v\bmod e_i$, multiply by $a_i$ modulo $e_i$ and subtract the resulting vector divided by $e_i$ modulo one. This gives $[Zv]$ because centering changes $E_i$ by an integer matrix. Row queries follow by transposition. Each stored term costs $\so(n^2h)$ bit operations for a vector with $O(nh)$-bit entries. By \eqref{eq:mass}, the denominators at each coordinate have total length $O(nh)$. Balanced summation and a least common multiple tree for the vector order cost $\so(n^2h)$ per query. We make $O(\sqrt n\log n)$ queries with at most $\sqrt n$ terms each. Including the gcd trees of Lemma~\ref{lem:remove}, the combined cost is
\[
 \so\big(n^{\tau+1/2}h+n^3h\big)=\so(n^3h).
\]

\subsection{Detecting columns of large order}\label{sec:batch}
To locate a column of large order without querying every column at full precision, reconstruct candidates at $O(T)$-bit precision and test them against $U$. Each failed test identifies a column to which Lemma~\ref{lem:remove} applies.

\begin{lemma}[A supplied lifting prime]\label{lem:oddfrac}
Given $U$ and $p$ as in Lemma~\ref{lem:lift}, one can compute $[U^{-1}]$ and its least common denominator deterministically in $\so(n^3h)$ bit operations.
\end{lemma}
\begin{proof}
Take the least power $P$ of $p$ greater than $2(n+2)2^{2T}$, so $\log P=O(T)$. Starting with the inverse modulo $p$, Newton lifting followed by multiplication by $R$ computes $Y\bmod P$ in $\so(n^\tau T)$ bit operations. Store $Z\bmod P$ and each exact product $UE_i$ by column, so each retry accesses only the columns needed for the current batch.

\alghead{Algorithm 2. Fractional parts with a supplied prime}
\begin{enumerate}\setlength{\itemsep}{2pt}
\item Construct $R$, the implicit representation of $Y$ and its residue modulo $P$. Set $Z=Y$ implicitly. Put $m=\lceil\sqrt n\rceil$ and divide the columns into consecutive batches of size $m$, allowing a shorter last batch. For $0\le a<\lceil n/m\rceil$, batch $a$ consists of columns $am+1$ through $\min\{(a+1)m,n\}$.
\item In the current batch, reconstruct each entry modulo $P$ with numerator bound $(n+2)2^T$ and denominator bound $2^T$. Reject a column if reconstruction fails or the least common multiple of its denominators exceeds $2^T$. For each remaining candidate $z_j$, test the exact equality
\begin{equation}\label{eq:cert}
 U z_j=R_{*,j}-\sum_i(UE_i)_{*,j}.
\end{equation}
\item If any column fails, take the least failed index $j$ and apply Lemma~\ref{lem:remove} once, starting from $j$. Record the correction $E$, update $Z\bmod P$, store $UE$ and retry the same batch. Advance only when every column passes.
\item When every batch has passed, reconstruct the current $Z$ once more. Return the fractional parts
\[
 [U^{-1}]= X^k[Z]+\sum_{i=1}^r X^k[E_i]
\]
and the least common multiple of their reduced denominators.
\end{enumerate}
\algend

\lead{Why the test works.}
A column of order at most $2^T$ meets both reconstruction bounds by \eqref{eq:mass}. Our choice of $P$ guarantees uniqueness, and the least common denominator passes the cutoff. Conversely, \eqref{eq:cert} identifies $z_j$ uniquely since $U$ is nonsingular and $UY=R$. Thus failure certifies order greater than $2^T$, while success certifies an exact column of order at most $2^T$. Later removals may change a previously accepted column, but its new order divides its old order. This is why we can advance without revisiting earlier batches and still reconstruct every column at the end.

\lead{Updating the certificate.}
For $E=\ctr_1(ab\tr/e)$ compute the fractional parts $F_E$ of $UE$ using
\[
 [UE]=[(Ua)b\tr/e],\qquad \mx{UE}\le nH/2 .
\]
The outer product costs $\so(n^2(h+\log e))$ bit operations. To recover the integer parts, compute $U(E\bmod X)\bmod X$ with one product on $O(h)$-bit entries. Subtract $F_E$ modulo $X$ and center. Since $\mx{UE-F_E}\le nH/2+1<X/2$, this recovers $UE-F_E$ exactly. For both $X$ and $P$, center $ab\tr/e$ modulo one \emph{before} reducing modulo the integer modulus. Otherwise an integer error may enter \eqref{eq:cert}. Updating $Z\bmod P$ and storing $UE$ cost
\[
 \so\big(n^\tau h+n^2(T+\log e)\big)
\]
per removal. Summing with \eqref{eq:mass} gives $\so(n^3h)$ bit operations.

\lead{Cost of the batches.}
Each successful attempt finishes a batch, and each failure removes a cyclic subgroup. Thus there are at most $\lceil n/m\rceil+r\le2m$ attempts. Counting repetitions, they cover at most $2nm^2=O(n^2)$ entry positions.

Stop each least common multiple computation as soon as it exceeds $2^T$. Clear a common denominator in each surviving column. Each attempt gives at most $m$ integer columns of $O(T)$-bit entries. Splitting them into $h$-bit digits yields $O(m^2)=O(n)$ columns. Thus computing the left sides of \eqref{eq:cert} costs $\so(n^\tau h)$ per attempt and $\so(n^{\tau+1/2}h)$ overall.

Each entry of $UE_i$ has denominator dividing $e_i$ and numerator length $O(h+\log e_i)$. The total length per position on the right is $O((r+1)h+\sum_i\log e_i)=O(nh)$. Balanced summation, reconstruction and exact comparison therefore cost $\so(n^3h)$ in all.

\lead{Expansion.}
Reduce $X^k$ once per residual column denominator and once per correction denominator. Form each outer product modulo its own $e_i$. By \eqref{eq:mass}, the summands at each position have total length $O(nh)$. Balanced summation and reduction modulo one cost $\so(n^3h)$ for the full matrix. A final least common multiple tree fits this bound because each intermediate denominator divides $|\det U|$.
\end{proof}

\subsection{The signed determinant and the Hermite and Smith normal forms}\label{sec:order}

The matrices $\operatorname{diag}(2,1)$ and $\operatorname{diag}(1,2)$ are distinct row Hermite forms with the same Smith form. Their groups $G=\im[U^{-1}]$ are generated by $[e_1/2]$ and $[e_2/2]$, respectively. We therefore keep the generators of $G$ in their original coordinates.

For $S=\operatorname{diag}(d_1,\ldots,d_n)$, write $X\equiv Y\pmod S$ if $d_j$ divides every entry of column $j$ of $X-Y$. Suppose $S$ is the Smith form of $U$, with $d_j\mid d_{j+1}$. Following \cite[Definition~9]{BLSH}, a \emph{reduced Smith massager} for $U$ is a matrix $M\in\Z^{n\times n}$ with $0\le M_{ij}<d_j$ such that
\[
 UM\equiv0\pmod S,\qquad WM\equiv I_n\pmod S
 \quad\text{for some }W\in\Z^{n\times n}.
\]

\begin{lemma}[Determinant and reduced Smith massager]\label{lem:order}
Let $U\in\Z^{n\times n}$ be nonsingular. Given the fractional parts of $U^{-1}$ in lowest terms or with their least common denominator, one can compute $|\det U|$, the Smith form $S$ and a reduced Smith massager $M$ deterministically in $\so(n^3h(U))$ bit operations. Given also an odd prime $p\nmid\det U$ with $\log p=O(h(U))$, one can recover the sign within the same bound.
\end{lemma}
\begin{proof}
The map $v\mapsto[U^{-1}v]$ has kernel $U\Z^n$. Hence $G$ has order $\Delta=|\det U|$, and $U$ annihilates $G$ modulo one. We split off one cyclic summand at a time, retaining its generator and order.

Write $[U^{-1}]=[F/s]$ with $s$ the least common denominator and $0\le F_{ij}<s$. At each step the columns of $F/s$ generate the current subgroup $K$ modulo one, initially $G$. Divide $s$ and all entries of $F$ by their common gcd. This leaves every class unchanged. Stop if $s=1$ or no columns remain.

\emph{Finding a primitive column.}
At pivot $i$ put $s_i=s$. Start with the first column $c$ of $F$. For each other column $f$, recompute
\[
 g=\gcd(s,c_1,\ldots,c_n),\qquad J=\gcd(s,g^{\lceil\log s\rceil}),
 \qquad c\gets c+(s/J)f\bmod s .
\]
Each addition is reversible, so the columns still generate $K$. Fix a prime $\ell\mid s$. If $c$ vanishes modulo $\ell$, then $J$ contains the full $\ell$-part of $s$ and $s/J$ is a unit modulo $\ell$. Otherwise $\ell$ divides $s/J$, so the update preserves the nonzero reduction of $c$. The initial gcd reduction ensures that some column is nonzero modulo $\ell$. Thus the final column $c^{(i)}=c$ is primitive modulo $s$. We can therefore find a B\'ezout row $w_i$ with $w_i c^{(i)}\equiv1\pmod s$.

\emph{Splitting in the original coordinates.}
Save $c^{(i)}$ and $s_i$, remove this column and replace each remaining $f$ by $f-c^{(i)}(w_i f)\bmod s$. To see what this achieves, set $P=I-c^{(i)}w_i$ and $\gamma=[c^{(i)}/s]$. For $x\in K$, the difference $x-Px$ belongs to $\langle\gamma\rangle$ because $sK=0$. Moreover, $w_iPx=(1-w_ic^{(i)})w_ix=0$ modulo one, and $P$ fixes $K\cap\ker w_i$. Since $w_i\gamma=[1/s]$, the element $\gamma$ has order $s$ and its cyclic subgroup meets the kernel trivially. Thus
\[
 K=\langle\gamma\rangle\oplus(K\cap\ker w_i),\qquad PK=K\cap\ker w_i .
\]
The remaining columns generate $PK$ because $P\gamma=0$. Each step removes a column and changes the common denominator only by exact division. Consequently there are $r\le n$ pivots, $s_{i+1}\mid s_i$ and $\prod_i s_i=\Delta$. By uniqueness of the invariant factors of $G\cong\Z^n/U\Z^n$, the Smith form and the corresponding matrix of reduced generators are
\[
 S=\operatorname{diag}(I_{n-r},s_r,\ldots,s_1),\qquad
 M=[\,0_{n\times(n-r)}\ \ c^{(r)}\ \cdots\ c^{(1)}\,].
\]

\emph{Verifying both congruences.}
Every saved class belongs to $G$, so $Uc^{(i)}/s_i$ is integral. This gives $UM\equiv0\pmod S$. For $j>i$, the class $[c^{(j)}/s_j]$ belongs to the kernel of $w_i$, even after the common gcds have been divided out. Thus
\[
 w_i c^{(i)}\equiv1\pmod {s_i},\qquad
 w_i c^{(j)}\equiv0\pmod {s_j}\quad(j>i).
\]
Let $C$ contain the saved columns in extraction order and let $W_0$ have rows $w_i$. Let $L$ be the integer unit lower triangular matrix with the same strict lower part as $W_0C$. Column $j$ of $W_0C-L$ is divisible by $s_j$. Multiplication on the left by the integral matrix $L^{-1}$ preserves this divisibility. Thus $L^{-1}W_0C$ is congruent to $I_r$ columnwise. Reverse the rows of $L^{-1}W_0$ to match the reversal of the columns of $C$, and prepend $n-r$ zero rows. The resulting $W$ satisfies $WM\equiv I_n\pmod S$ because the first $n-r$ moduli are one. If $r=0$, take $S=I_n$ and $M=W=0$.

\emph{Bit cost.}
By Cramer's rule all reduced denominators divide $\Delta$, as does every intermediate lcm. Conversion to $F/s$ therefore costs $\so(n^2(1+\log\Delta))$ bit operations. At pivot $i$, binary powering modulo $s_i$ computes $J$ using $O(1+\log\log s_i)$ modular products. Each of the at most $n-1$ column additions, including its gcd test, costs $\so(n\log s_i)$ bit operations.

To construct $w_i$, start with $a=s_i$ and the zero row $w$. For $j=1,\ldots,n$, compute $a'=\gcd(a,c^{(i)}_j)=\alpha a+\beta c^{(i)}_j$ and set $w\gets\alpha w+\beta e_j^{\mathsf T}\bmod s_i$ and $a\gets a'$. This maintains $wc^{(i)}\equiv a\pmod{s_i}$ and ends with $a=1$. With bounded B\'ezout coefficients the row costs $\so(n^2\log s_i)$ bit operations. Reduce each $w_if$ modulo $s_i$ before updating $f$. The projection and the next gcd reduction, including exact divisions, then fit the same bound. Neither $W$ nor $L$ is needed explicitly. Since the pivot orders multiply to $\Delta$, the total cost is
\[
 \so\!\left(n^2\left(1+\sum_{i=1}^r\log s_i\right)\right)
 =\so(n^2(1+\log\Delta))\subseteq\so(n^3h(U))
\]
by Hadamard's bound. Finally, elimination modulo $p$ distinguishes $\Delta$ from $-\Delta$ because $p$ is odd and $p\nmid\Delta$.
\end{proof}

\begin{smithcorollary}[Smith normal form]\label{cor:smith}
For every nonsingular $A\in\Z^{n\times n}$, one can compute all Smith invariant factors of $A$ deterministically in $\so(n^3h(A))$ bit operations, without computing the unimodular multipliers.
\end{smithcorollary}
\begin{proof}
Use Theorem~\ref{cor:frac} to compute the fractional parts of $A^{-1}$ and read the diagonal of $S$ in Lemma~\ref{lem:order}.
\end{proof}

\begin{smithcorollary}[Hermite normal form]\label{cor:hermite}
For every nonsingular $A\in\Z^{n\times n}$, the row Hermite normal form $H$ of $A$ can be computed deterministically in $\so(n^3h(A))$ bit operations, without factoring integers or computing the unimodular multiplier.
\end{smithcorollary}
\begin{proof}
We use the connection between Smith massagers and Hermite denominators established by Birmpilis, Labahn and Storjohann \cite[Sections~3, 8, 9 and 12]{BLSH}. The first pass computes the diagonal of $H$ from successive coordinate images. The second computes the entries above each pivot by enforcing the corresponding annihilation conditions.

Apply Theorem~\ref{cor:frac} and Lemma~\ref{lem:order} to $A$. Write $\Delta=|\det A|$, $S=\operatorname{diag}(d_1,\ldots,d_n)$ and $q=d_n$. If $q=1$, return $I_n$. Otherwise put
\[
 V=\bigoplus_{j=1}^n\Z/d_j\Z,\qquad
 \phi(v)=[MS^{-1}v],\qquad G=\im[A^{-1}].
\]
For any reduced Smith massager $M$, the map $\phi$ is an isomorphism from $V$ onto $G$. Indeed, $AMS^{-1}$ is integral, so $\phi(V)\subseteq G$. Also $WM=I+BS$ for some integral $B$, whence $W\phi(v)=[S^{-1}v]$. This proves injectivity, and $|V|=|G|=\Delta$ gives surjectivity.

An integer row $x$ annihilates $G$ modulo one exactly when $xA^{-1}$ is integral, or equivalently when $x$ lies in the row lattice of $A$.

\emph{First pass. Recovering the diagonal.}
Let $G_i$ consist of elements of $G$ supported on coordinates $1,\ldots,i$, so $G_n=G$ and $G_0=0$. For $i=n,\ldots,1$ maintain a list $u_1,\ldots,u_m\in V$ whose images generate $G_i$. Initially take the standard generators of $V$. Write
\[
 \phi(u_\ell)_i=[a_\ell/q],\quad 0\le a_\ell<q,\qquad
 t_i=\gcd(q,a_1,\ldots,a_m),\qquad b_i=q/t_i .
\]
The $i$th coordinate image is generated by $[1/b_i]$. Choose a B\'ezout combination $v_i$ of the $u_\ell$ so that $p_i=\phi(v_i)$ satisfies $(p_i)_i=[1/b_i]$. If $b_i=1$, take $v_i=0$. Replace the list by
\[
 u_\ell-(a_\ell/t_i)v_i\quad(1\le\ell\le m),
 \qquad\text{and append }b_i v_i .
\]
The new images lie in $G_{i-1}$. For any $\sum_\ell k_\ell\phi(u_\ell)\in G_{i-1}$, the vanishing $i$th coordinate gives $b_i\mid\sum_\ell k_\ell(a_\ell/t_i)$. Subtracting the same combination of the first $m$ new images leaves a multiple of $b_i p_i$. Thus the new images generate $G_{i-1}$.

For example, take $A=\left(\begin{smallmatrix}2&-1\\0&2\end{smallmatrix}\right)$, $S=\operatorname{diag}(1,4)$ and the reduced massager $M=[\,0\ \ (1,2)^{\mathsf T}\,]$. Choosing $v_2=e_2$ gives $p_2=[(1/4,1/2)^{\mathsf T}]$ and $b_2=2$. Both differences vanish, but $2p_2=[(1/2,0)^{\mathsf T}]$ generates the nontrivial kernel $G_1$.

The list grows by one per step and contains at most $2n$ vectors. The coordinate map gives
\[
 G_i=G_{i-1}+\langle p_i\rangle,\qquad b_i p_i\in G_{i-1},
 \qquad [G_i:G_{i-1}]=b_i,\qquad \prod_i b_i=\Delta .
\]

\emph{Second pass. Recovering the entries above the diagonal.}
Start row $i$ of $H$ at $x=b_i e_i^{\mathsf T}$. It annihilates $G_i$ since the $i$th coordinate image has order $b_i$. For $j=i+1,\ldots,n$, suppose $x$ annihilates $G_{j-1}$. Write $xp_j=[a/q]$ with $0\le a<q$. Since $b_jp_j\in G_{j-1}$, we have $q\mid b_ja$. Thus $t_j=q/b_j$ divides $a$ exactly. Set
\[
 c=(-a/t_j)\bmod b_j,\quad 0\le c<b_j,\qquad x\gets x+c e_j^{\mathsf T}.
\]
The update preserves annihilation of $G_{j-1}$ by support and kills $p_j$ because $[a/q+c/b_j]=0$. Hence the new row annihilates $G_j$. Its $j$th entry changes from zero to $c$ and remains fixed thereafter. At termination $HA^{-1}$ is integral and $|\det(HA^{-1})|=\prod_i b_i/\Delta=1$. Thus $H$ has the same row lattice as $A$. It is upper triangular with positive diagonal and $0\le H_{ij}<H_{jj}$ for $i<j$, as required.

\emph{Cost of the two passes.}
Put $D=\sum_j(1+\log d_j)=n+\log\Delta$. A coefficient vector in $V$ or a row reduced columnwise modulo $S$ takes $O(D)$ bits. Two operations on this representation suffice, each costing $\so(D)$ bit operations.

First, to multiply a vector by a scalar of $O(1+\log q)$ bits, reduce the scalar modulo $d_n$, then reduce that residue modulo $d_{n-1}$, and continue down to $d_1$. This is valid by divisibility. After the first reduction, each dividend has $O(1+\log d_{j+1})$ bits at modulus $d_j$. The sum of the operand lengths, including the subsequent componentwise products and reductions, is $O(D)$. The same bound holds for a linear combination of two vectors.

Second, given a reduced row $z$ and a coefficient vector $v$, compute $0\le a<q$ with $[zS^{-1}v]=[a/q]$. Set $r_0=0$, $d_0=1$ and compute
\[
 r_j=\big((d_j/d_{j-1})r_{j-1}+z_j(v)_j\big)\bmod d_j,\qquad 1\le j\le n.
\]
Induction gives $[r_j/d_j]=[\sum_{k\le j}z_k(v)_k/d_k]$, so $a=r_n$. The ratio $d_j/d_{j-1}$ is integral, the scaled old residue is below $d_j$ and the product $z_j(v)_j$ is below $d_j^2$. Thus all operands at step $j$ have $O(1+\log d_j)$ bits.

In the first pass use $z=M_{i,:}$ for each coordinate query. To compute $v_i$, start with $(t,v)=(q,0)$. For each $\ell$ compute $t'=\gcd(t,a_\ell)=\alpha t+\beta a_\ell$ by extended gcd, then replace $(t,v)$ by $(t',\alpha v+\beta u_\ell)$ in $\Z\times V$. This preserves $\phi(v)_i=[t/q]$ and uses coefficients of $O(1+\log q)$ bits. Save the final vector before changing the list, using the zero choice above if $t_i=q$. There are $O(n)$ queries, gcds and vector updates per coordinate.

In the second pass maintain $z=xM\bmod S$, initially $b_i M_{i,:}\bmod S$. Since $xM-z$ is an integer row times $S$, the query $[zS^{-1}v_j]$ gives exactly $xp_j$. After computing $c$, set $z\gets z+c M_{j,:}\bmod S$. This avoids forming the dense product $HM$. Each row costs $\so(nD)$ bit operations, including the exact divisions and writing the entries. The two passes together cost $\so(n^2D)$ bit operations. Since $D=O(nh(A))$, including Theorem~\ref{cor:frac} and Lemma~\ref{lem:order} gives the claimed $\so(n^3h(A))$ bound.
\end{proof}

\subsection{Finding a lifting prime without the determinant}\label{sec:prime}
Testing $A$ for full rank at each of $\Theta(nh)$ primes would exceed our budget. Instead, we first find a prime at which the rank deficiency is at most $\sqrt n$. A border of that width produces a matrix with a known lifting prime. One block of its inverse then reduces every remaining rank test to order at most $\sqrt n$.

\begin{lemma}\label{lem:prime}
Let $A\in\Z^{n\times n}$ be nonsingular and put $h=h(A)$. A deterministic algorithm finds an admissible prime $q\nmid\det A$ with $\log q=O(h)$ in $\so(n^3h)$ bit operations.
\end{lemma}
\begin{proof}
Among the first $t=\lceil\sqrt n\rceil h+1$ admissible primes, choose $p$ maximizing the rank of $A$ modulo $p$. Write this rank as $n-r$ and let $I,J$ index a minor of order $n-r$ that is nonzero modulo $p$. Each tested prime $\ell$ divides at least $r$ Smith factors of $A$. Thus $\prod_\ell\ell^r$ divides $\det A$, giving $tr\le\log|\det A|\le nh$ and hence $r\le\sqrt n$. If $r=0$, return $p$.

For an index set $S$, let $E_S$ consist of the corresponding columns of the identity. Define
\[
 B=\begin{pmatrix} A&E_{I^c}\\ E_{J^c}\tr&0\end{pmatrix},
 \qquad W=(B^{-1})_{n+1:n+r,n+1:n+r}.
\]
Expansion along the added rows and columns gives $\det B=\pm\det A_{I,J}$, so $p\nmid\det B$. With this prime, Lemma~\ref{lem:oddfrac} gives the least common denominator $s_B$ of $B^{-1}$. Use $r$ vector queries from Lemma~\ref{lem:lift} to obtain the last $r$ columns of $B^{-1}$, and hence $W$, \emph{exactly}. The complementary minor identity gives
\[
 \det W=\det A/\det B .
\]
Equivalently, $W$ is the inverse of the Schur complement of $A$ in $B$.

We can exclude the prime divisors of $\det B$ using $s_B$ alone. By Cramer's rule $s_B\mid\det B$. Conversely, if $\ell\nmid s_B$, then $B(s_BB^{-1})=s_B I$ shows that $B$ is invertible modulo $\ell$. For each such prime $\ell$, the determinant identity above implies that $W$ is nonsingular modulo $\ell$ exactly when $\ell\nmid\det A$.

Among the first $2(n+r)h(B)+1$ admissible primes, return any $q\nmid s_B$ for which $W\bmod q$ is nonsingular. At least one prime in this list divides neither determinant, since $0<|\det A\det B|\le2^{2(n+r)h(B)}$.

\lead{Cost.}
A sieve up to $O(u\log(2u))$ supplies $u$ admissible primes, with the implied constant accounting for the fixed exclusions. Each prime in either list has $O(\log(nh))=O(h)$ bits. A product tree and a downward pass of remainders reduce a $w$-bit integer at all $u$ primes in $\so(w+u)$ bit operations, avoiding a separate scan of the integer for each prime.

The first list requires $\so(n^2(h+t)+tn^\tau)$ bit operations for reductions and rank tests, at most $\so(n^3h)$ since $\tau<5/2$. The matrix $B$ has order at most $2n$ and $h(B)=O(h)$. Computing the fractional parts of $B^{-1}$ costs $\so(n^3h)$, and the $r$ vector queries cost $\so(rn^\tau h)$ in total. Each numerator and denominator in $W$ has $O(nh)$ bits. Reducing them and $s_B$ at the second list of primes costs $\so((1+r^2)nh)$. Classical elimination on the reduced matrices costs $\so(r^3nh)$ in total. Since $r\le\sqrt n$, all these costs fit the claimed bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:frac}]
Use Lemma~\ref{lem:prime} to find a lifting prime for $A$, then apply Lemmas~\ref{lem:oddfrac} and~\ref{lem:order} to $A$. The prime search itself invokes Lemma~\ref{lem:oddfrac} only on $B$, for which $p$ is already available. Hence there is no recursive prime search.
\end{proof}

\clearpage
\section{Recovering the integer parts}\label{sec:realborder}

Theorem~\ref{cor:frac} gives each entry of $A^{-1}$ modulo one. For a unimodular matrix these residues all vanish, so the integer parts carry the entire inverse. By \eqref{eq:roundintro}, recovering them requires an absolute error below $1/2$. Achieving this accuracy can be expensive in directions corresponding to small singular values of $A$.

We select columns in stages. Each stage at least halves the number of unselected columns and restores exact values before the next stage begins. Thus, as the required precision rises, the bound on the number of pivots falls. The following theorem isolates the cost of recovering the integer parts.

\begin{theorem}[Recovery from fractional parts]\label{thm:realborder}
Let $A\in\Z^{n\times n}$ be nonsingular, $n\ge2$, and let $s$ be the least positive integer for which $sA^{-1}$ is integral. A deterministic algorithm computes $(sA^{-1},s)$ using $O(\log n)$ calls to a routine that returns $[P^{-1}]$ and $\so(n^3h(A))$ additional bit operations. Each input $P$ is an integer matrix of order at most $3n$ and height $O(h(A))$. The routine may return the fractions in lowest terms or with their least common denominator.
\end{theorem}

\subsection{Encoding partial inverses by borders}

Write $h=h(A)$, $G=A\tr A$, and
\[
 C=\begin{pmatrix}G&-A\tr\\0&I_n\end{pmatrix},\qquad
 C^{-1}=\begin{pmatrix}G^{-1}&A^{-1}\\0&I_n\end{pmatrix}.
\]
The two blocks serve different purposes. The positive definite Gram matrix $G$ lets us compare the volumes spanned by subsets of columns of $A$. The upper-right block of $C^{-1}$ gives $A^{-1}$ directly, saving a final multiplication of the potentially large entries of $G^{-1}$ by $A\tr$.

For a square matrix $Z$, the \emph{principal pivot transform} $T_K(Z)$ exchanges $x_K$ with $y_K$ in the relation $y=Zx$. Write $J=K^c$. If $D=Z_{KK}$ is nonsingular, the map $(y_K,x_J)\mapsto(x_K,y_J)$ has matrix
\begin{equation}\label{eq:realpivot}
 T_K(Z)=
 \begin{pmatrix}
 D^{-1}&-D^{-1}Z_{KJ}\\
 Z_{JK}D^{-1}&Z_{JJ}-Z_{JK}D^{-1}Z_{KJ}
 \end{pmatrix}.
\end{equation}
Indices keep their original labels in this block display. Exchanging the same coordinates twice gives $T_K(T_K(Z))=Z$. Adding or removing one index amounts to a scalar pivot and a rank-one update. If both transforms exist, the scalar pivot is nonzero, since both choices of input coordinates parametrize the graph of $Z$ bijectively.

To obtain the fractional parts of a partial transform, we encode it in a bordered inverse. For a set $I\subseteq\{1,\ldots,n\}$ of selected columns, put
\[
 J=\{1,\ldots,n\}\setminus I,\qquad K=I\cup\{n+1,\ldots,2n\},\qquad
 P_I=\begin{pmatrix}C&E_J\\ E_J\tr&0\end{pmatrix},
\]
where $E_J$ consists of the columns of $I_{2n}$ indexed by $J$. Since $G_{II}$ is positive definite, $C_{KK}$ is nonsingular. The equations $Cx+E_Jz=y$ and $E_J\tr x=w$ determine $x_J=w$, then $x_K$, then $z$, proving that $P_I$ is nonsingular. Setting $y_J=0$ gives
\[
 (x_K,-z)=T_K(C)(y_K,w).
\]
We can therefore read $[T_K(C)]$ from $[P_I^{-1}]$ by changing the signs of the rows corresponding to $z$ modulo one. The order of $P_I$ is $2n+|J|$, and $\mx G\le n(\mx A)^2$ gives $h(P_I)=O(h)$.

\subsection{The selection and recovery algorithm}

The transform $T_K(C)$ starts at $C$ when $I=\varnothing$ and ends at $C^{-1}$ when $I=\{1,\ldots,n\}$. Each stage starts with the exact transform for a set $I_0$ and ends with the exact transform for a set of size $m$. Define
\[
 u=n-|I_0|,\qquad k=\lfloor u/2\rfloor,\qquad m=n-k,\qquad
 \Lambda=2^{\lceil nh/(k+1)\rceil}.
\]
The stage reduces the number of unselected columns from $u$ to $k$. The scale $\Lambda$ determines the diagonal perturbation $\lambda$ and the rounding mesh $\mu$. Set
\[
 \lambda=\Lambda^{-64},\qquad \mu=\Lambda^{-512},\qquad
 Q=G+\lambda\,\mathrm{diag}(\mathbf 1_{I_0^c}),\qquad
 C_\lambda=\begin{pmatrix}Q&-A\tr\\0&I_n\end{pmatrix}.
\]
The support of the perturbation stays fixed at $I_0^c$, even if an exchange later removes a column of $I_0$. This controls the intermediate transforms, including the one immediately after a deletion. The volume test ensures that we can remove the perturbation at the end of the stage. By \eqref{eq:realpivot}, initializing the perturbed transform requires only adding $\lambda$ to the unselected diagonal entries of the exact transform.

For the current set $I$, the principal submatrix of $T_K(C_\lambda)$ on the first $n$ indices, in order $I,J$, is
\[
 \begin{pmatrix}D^{-1}&-X\\X\tr&R\end{pmatrix},
 \qquad D=Q_{II},\quad X=D^{-1}Q_{IJ},\quad R=Q_{JJ}-Q_{JI}X.
\]
As in strong rank-revealing QR factorization \cite{GE}, we select columns by comparing squared volumes. For the analysis alone, take a square matrix $B$ with $B\tr B=Q$ and define $v(I)^2=\det Q_{II}$, with $v(\varnothing)=1$. Adding $j\in J$ and exchanging $i\in I$ for $j$ give the respective gains
\begin{equation}\label{eq:realgain}
 \frac{v(I\cup\{j\})^2}{v(I)^2}=R_{jj},\qquad
 \frac{v((I\setminus\{i\})\cup\{j\})^2}{v(I)^2}
 =X_{ij}^2+(D^{-1})_{ii}R_{jj}.
\end{equation}
The first identity follows from the Schur complement. For the second, write $B_I=B_{:,I}$ and split column $j$ into its projection $B_I X_{:,j}$ and a residual orthogonal to $B_I$. Their contributions to the squared volume add. In the projection, only the coefficient $X_{ij}$ contributes, since every other column of $B_I$ remains in the set. For the residual, deleting column $i$ multiplies the squared volume by $(D^{-1})_{ii}$, and the residual has squared length $R_{jj}$.

\par\medskip\noindent
\begin{minipage}{\linewidth}
\hrule\smallskip
\noindent\phantomsection\label{alg:recovery}\textbf{Algorithm 3. Deterministic recovery of an inverse}\\
\textbf{Input.} A nonsingular integer matrix $A$ and a procedure for inverse fractional parts.\\
\textbf{Output.} The pair $(sA^{-1},s)$ with $s$ minimal.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Set $I=\varnothing$, $J=\{1,\ldots,n\}$ and $M=C$. While $|I|<n$, execute the following stage.
\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item Set $I_0=I$ and compute $m,\lambda,\mu$ as above. Add $\lambda$ to $M_{jj}$ for $j\in I_0^c$. Round $M$ entrywise to the nearest multiple of $\mu$.
\item While $|I|<m$, make a \emph{greedy addition} by choosing the least $j\in J$ maximizing $M_{jj}$ and adding it to $I$. After each greedy addition, repeat the following exchange test. Find the lexicographically first pair $(i,j)\in I\times J$ satisfying
\[
 M_{ij}^2+M_{ii}M_{jj}>3.
\]
If no such pair exists, end the exchange loop. Otherwise delete $i$ and add the prescribed $j$ without a new maximization. Each addition or deletion consists of a scalar pivot on the specified index, rounding $M$ to the mesh $\mu$ and updating $I,J$.
\item Extract the fractional parts $F$ of $T_K(C)$ from $P_I^{-1}$ modulo one. Replace $M$ by $F+\round{M-F}$, rounding to the nearest integer entrywise.
\end{enumerate}
\item Extract the upper-right block $V$ of $M$, compute the least common multiple $s$ of its reduced denominators, and return $(sV,s)$.
\end{enumerate}
\hrule
\end{minipage}
\par\medskip

We perform every pivot and comparison exactly on the rounded operands, using a fixed rule for rounding ties. In the exchange test $M_{ij}$ approximates $-X_{ij}$ in \eqref{eq:realgain}. The test does not require $M$ to be symmetric.

\subsection{What the volume test guarantees}

Let $\sigma_1\ge\cdots\ge\sigma_n$ be the singular values of $A$ and put $S_r=\prod_{a=1}^r\sigma_a^2$, with $S_0=1$. We have $\op A\le2^h$ and $\Lambda\ge2^h\ge4n$. At the target rank $m$, the last $n-m+1=k+1$ singular values are all at most $\sigma_m$. Integrality therefore gives
\begin{equation}\label{eq:realsigma}
 1\le|\det A|\le 2^{h(m-1)}\sigma_m^{k+1},
 \qquad \sigma_m\ge\Lambda^{-1}.
\end{equation}

\begin{lemma}[Terminal set]\label{lem:realterminal}
Suppose $|I|=m$ and every true exchange ratio in \eqref{eq:realgain} is at most $4$. Then
\begin{equation}\label{eq:realinvariant}
 \sigma_{\min}(A_{:,I})\ge\Lambda^{-4},\qquad
 \det G_{II}\ge S_m\big/\big(2(8n)^{2k}\big).
\end{equation}
\end{lemma}

\begin{proof}
Put $\theta=\sigma_{\min}(B_I)$ and $E=B_J-B_I X$. Since $E\tr E=R$, both terms in the exchange ratio are nonnegative. Hence $|X_{ij}|\le2$. Also $\max_i(D^{-1})_{ii}\ge1/(m\theta^2)$ by the trace bound. Applying the exchange bound at an index attaining this maximum gives $\|E_{:,j}\|_2\le2\sqrt m\,\theta$ for every $j\in J$.

Choose orthogonal coordinates in which $B_I$ has upper block $\Sigma V\tr$ and lower block zero, where $V$ is orthogonal and $\Sigma$ lists the singular values of $B_I$ on its diagonal. Ordering the columns as $I,J$ gives
\[
 B=\begin{pmatrix}\Sigma&0\\0&\theta I_k\end{pmatrix}Y,\qquad
 Y=\begin{pmatrix}V\tr&V\tr X\\0&E_0/\theta\end{pmatrix},
\]
where $E_0$ is the lower block of $E$ in these coordinates. The first $m$ columns of $Y$ are orthonormal and each remaining column has norm at most $4\sqrt m$, so $\op Y\le8n$. Moreover, $YY\tr$ is an orthogonal projection plus a positive semidefinite matrix of rank at most $k$. Hence at most $k$ singular values of $Y$ exceed one. The singular value inequality for products and submultiplicativity on the $m$th exterior power now give
\[
 \sigma_m(B)\le8n\theta,\qquad
 \prod_{a=1}^m\sigma_a(B)\le v(I)(8n)^k.
\]
Indeed, the $m$ largest diagonal entries of the first factor are those of $\Sigma$, counting ties. Since $Q\succeq G$, each singular value of $B$ is at least the corresponding singular value of $A$. By \eqref{eq:realsigma} we obtain $\theta\ge\Lambda^{-1}/(8n)\ge\Lambda^{-3}$ and $v(I)^2\ge S_m/(8n)^{2k}$.

To transfer these bounds to $A_{:,I}$, use $G_{II}\succeq Q_{II}-\lambda I_m\succeq(1-\lambda/\theta^2)Q_{II}$. The least eigenvalue of $G_{II}$ is at least $\theta^2-\lambda\ge\Lambda^{-8}$, and its determinant is at least $(1-\lambda/\theta^2)^m v(I)^2\ge v(I)^2/2$ since $m\lambda/\theta^2\le n\Lambda^{-58}$. When $k=0$, the residual block is empty, $Y$ is orthogonal and the same estimates hold.
\end{proof}

The two conclusions of Lemma~\ref{lem:realterminal} control the next stage. The singular value bound sets the required precision, while the determinant bound limits the number of exchanges by bounding the starting volume from below. Each accepted exchange will at least double the squared volume.

\begin{lemma}[Pivot count]\label{lem:realcount}
Let $r_0=|I_0|=n-u$ and suppose $\det G_{I_0 I_0}\ge S_{r_0}/(2(8n)^{2u})$ at the start of the stage. Consider any prefix of the stage in which each greedy addition achieves at least half the largest true $R_{jj}$ and each completed exchange has true ratio at least two. The number $a$ of completed exchanges satisfies
\[
 a\le 2+2u\log(8n)+u\log(2n).
\]
\end{lemma}
\begin{proof}
At rank $r\le m$, interlacing and \eqref{eq:realsigma} give
\[
 v(I)^2\le\prod_{b=1}^r(\sigma_b^2+\lambda)
 \le S_r(1+\lambda\Lambda^2)^r\le2S_r.
\]
For $r<m$, projecting $B$ onto the span of $B_I$ gives a rank-$r$ approximation with squared Frobenius error $\operatorname{tr}R$. This squared error is at least $\sigma_{r+1}(B)^2\ge\sigma_{r+1}^2$, so $\max_{j\in J}R_{jj}\ge\sigma_{r+1}^2/n$. The perturbation vanishes on $I_0$, giving $v(I_0)^2=\det G_{I_0I_0}$. Multiplying the gains from $r-r_0$ greedy additions and $a$ exchanges yields
\[
 2S_r\ge v(I)^2\ge\frac{2^a S_r}{2(8n)^{2u}(2n)^{r-r_0}} .
\]
Taking logarithms proves the claim since $r-r_0\le u$. If a prefix ends between the two pivots of an exchange, apply the bound just before the deletion.
\end{proof}

\subsection{Precision and stability of the pivots}

A forward error estimate at each pivot could amplify all previous errors. Instead, we interpret every rounding as a perturbation of the same matrix $C_\lambda$. The next lemma serves twice. Since $T_K$ is an involution, applying the lemma in reverse bounds the perturbation caused by one rounding, and applying it to any later transform bounds the effect of all accumulated perturbations.

\begin{lemma}[Perturbation of a principal pivot transform]\label{lem:realerror}
Let $T=T_K(Z)$ exist. If $(1+\op T)\op F\le1/2$, then $T'=T_K(Z+F)$ exists and
\begin{equation}\label{eq:realerror}
 \op{T'-T}\le2(1+\op T)^2\op F.
\end{equation}
\end{lemma}
\begin{proof}
Let $\Pi$ project onto the coordinates in $K$. In the relation $y=Zx$, the transform has input $w=\Pi y+(I-\Pi)x$ and output $Tw=\Pi x+(I-\Pi)y$. Hence $x=(I-\Pi+\Pi T)w$. Replacing $y$ by $y+Fx$ changes the input to $w'=w+\Pi Fx$ and the output to $Tw+(I-\Pi)Fx$. By hypothesis the map $w\mapsto w'$ lies within $1/2$ of the identity in operator norm. It is therefore invertible with inverse norm at most two. This proves existence of $T'$, and $(T'-T)w'=(I-\Pi-T\Pi)Fx$ gives \eqref{eq:realerror}.
\end{proof}

\begin{lemma}[Uniform stage precision]\label{lem:realstable}
Suppose the determinant hypothesis of Lemma~\ref{lem:realcount} holds and either $I_0$ is empty or $\sigma_{\min}(A_{:,I_0})\ge\Lambda^{-4}$. Start with the exact transform for $I_0$. Every requested pivot exists and the stage ends after $O(u\log(2n))$ pivots. The terminal set satisfies \eqref{eq:realinvariant}. Immediately before exact recovery, each entry of the computed matrix differs from the corresponding entry of $T_K(C)$ by less than $1/4$.
\end{lemma}

\begin{proof}
\emph{Bounds for all sets.}
If $I_0$ is nonempty, $\|(G_{I_0I_0})^{-1}\|_2\le\Lambda^8$. In block elimination of $Q$ on $I_0$, the multiplier has norm at most $\Lambda^{10}$ since $\op G\le\Lambda^2$. The Schur complement is the corresponding Schur complement of $G$ plus $\lambda I$, so it dominates $\lambda I$. The block triangular factors therefore give
\[
 \op{Q^{-1}}\le(1+\Lambda^{10})^2\Lambda^{64}\le\Lambda^{86}.
\]
For empty $I_0$ this follows from $Q\succeq\lambda I_n$. Every principal submatrix of $Q$ inherits the inverse norm bound by interlacing. By the triangular form of $C_\lambda$,
\[
 \op{C_\lambda}\le\Lambda^3,\qquad
 \|(C_\lambda)_{KK}^{-1}\|_2\le\Lambda^{88},\qquad
 \op{T_K(C_\lambda)}\le\Lambda^{100},
\]
where the last estimate follows from \eqref{eq:realpivot}. These estimates hold for every selection, even between the deletion and addition of an exchange.

\emph{Accumulated rounding.}
We first bound the error for up to $\Lambda^6$ roundings, then show that the stage ends before this limit. Just before each rounding, write the current matrix as $T_K(Z)$, starting with $Z=C_\lambda$. Rounding changes the transform by a matrix of norm at most $2n\mu\le\Lambda\mu$. Apply Lemma~\ref{lem:realerror} in reverse, using $T_K(T_K(Z))=Z$. As long as $\op Z\le2\Lambda^3$, the change to $Z$ has norm at most
\[
 2(1+2\Lambda^3)^2\Lambda\mu\le\Lambda^{10}\mu.
\]
An exact pivot changes only the index set. The accumulated perturbation thus has norm at most $\Lambda^{16}\mu$, preserving $\op Z\le2\Lambda^3$. To complete the induction, apply Lemma~\ref{lem:realerror} in the forward direction for \emph{every} set $K$. Each transform exists and satisfies
\[
 \op{T_K(Z)-T_K(C_\lambda)}
 \le2(1+\Lambda^{100})^2\Lambda^{16}\mu<\Lambda^{-250}.
\]
In particular, the transform after the next requested pivot exists. The graph interpretation of \eqref{eq:realpivot} then guarantees a nonzero scalar pivot.

\emph{Validity of the tests.}
Each matrix entry used in \eqref{eq:realgain} has true magnitude at most $\Lambda^{100}$ and error below $\Lambda^{-250}$. Expanding the square and product bounds the absolute error in the exchange ratio by $4\Lambda^{-150}+2\Lambda^{-500}<1/4$. Thus the threshold $3$ ensures that every accepted exchange has true ratio at least two and every true ratio at termination is at most four.

Before each \emph{greedy addition}, $\max_{j\in J}R_{jj}\ge\sigma_{r+1}^2/n\ge\Lambda^{-2}/n$. Maximizing the computed diagonal loses at most $2\Lambda^{-250}$ and thus achieves at least half the true maximum. In an exchange the chosen pair fixes the incoming column. Lemma~\ref{lem:realcount} counts both pivots together using the gain in squared volume.

For any prefix considered above, Lemma~\ref{lem:realcount} bounds the number $a$ of completed exchanges. Allowing one rounding for initialization, at most $u$ for greedy additions and one for a possible unfinished exchange gives at most $1+u+2a+1<\Lambda^6$ roundings. The stage therefore cannot reach the cutoff. It ends after $O(u\log(2n))$ pivots, and Lemma~\ref{lem:realterminal} gives \eqref{eq:realinvariant}.

\emph{Removing the perturbation.}
At the terminal set, $\|(G_{II})^{-1}\|_2\le\Lambda^8$ gives $\op{T_K(C)}\le\Lambda^{20}$ by \eqref{eq:realpivot}. Since $\op{C_\lambda-C}\le\lambda$, Lemma~\ref{lem:realerror} yields
\[
 \op{T_K(C_\lambda)-T_K(C)}\le2(1+\Lambda^{20})^2\lambda<1/8.
\]
Combining this estimate with the rounding error below $\Lambda^{-250}$ gives the claimed entrywise bound.
\end{proof}

\subsection{Exact reconstruction and bit complexity}

\begin{proof}[Proof of Theorem~\ref{thm:realborder}]
The initial set $I_0=\varnothing$ satisfies both hypotheses of Lemma~\ref{lem:realstable}. At the end of the stage, every computed entry differs from its true value by less than $1/4$. Thus \eqref{eq:roundintro} recovers the exact transform using the fractional parts of the bordered inverse. At the next stage $u$ equals the previous $k$ and $\Lambda$ cannot decrease, so \eqref{eq:realinvariant} restores both hypotheses. Induction gives the exact transform at every stage boundary. When $k=0$, this is $C^{-1}$, whose upper-right block is $A^{-1}$.

A scalar pivot or a full scan for exchanges takes $O(n^2)$ operations. Each scan either produces an exchange or ends the search after a greedy addition. Rounded entries are multiples of $\Lambda^{-512}$ of magnitude at most $\Lambda^{100}+1$. Each update or comparison uses a constant number of operations on these dyadic numbers, so intermediate numerators and denominators have $O(\log\Lambda)$ bits even before rounding. The cost per stage is
\[
 \so(n^2u\log\Lambda)=\so(n^3h),
 \qquad \log\Lambda=O(nh/(k+1)),\quad u\le2k+1.
\]
By Hadamard's inequality for minors of $P_I$, every exact numerator and denominator has $O(nh)$ bits. Forming $G$, initializing each stage and reconstructing the entries therefore fit the same bound. A balanced lcm tree recovers $s$ from the reduced denominators of $A^{-1}$. Every intermediate lcm divides $|\det A|$, so recovering $s$ and scaling the entries costs $\so(n^3h)$ bit operations. Halving $u$ gives $O(\log n)$ stages, each with one fractional-part call.
\end{proof}

\lead{Proof of the deterministic bound in Theorem~\ref{thm:main}.}
Use Theorem~\ref{cor:frac} on the bordered matrices $P_I$ required by Theorem~\ref{thm:realborder} and on $A$ itself for the signed determinant. The $O(\log n)$ calls all have order $O(n)$ and height $O(h(A))$, giving $\so(n^3h(A))$ bit operations in total.

\lead{Example of exact reconstruction.}
Consider
\[
 A=\begin{pmatrix}2&-19\\0&3\end{pmatrix},\qquad
 A^{-1}=\begin{pmatrix}1/2&19/6\\0&1/3\end{pmatrix},\qquad
 [A^{-1}]=\left[\frac16\begin{pmatrix}3&1\\0&2\end{pmatrix}\right].
\]
For a cutoff below six in Lemma~\ref{lem:remove}, take the second column $[m/6]$, where $m=(1,2)\tr$. With $u=(7,0)\tr$ we have $u\tr m=7$ and $[u\tr A^{-1}]=[(3,1)/6]$. Subtracting $m(3,1)/6$ kills the image. Its order is six, and $\det A\equiv1\pmod5$ fixes the sign. For the upper-right entry, the estimate $z=25/8$ and \eqref{eq:roundintro} give $1/6+\round{25/8-1/6}=19/6$.

\newpage
\subsection{Exchanges and the cost of deterministic inversion}
\lead{Why exchanges use a different test.}
A greedy addition maximizes a diagonal entry. An exchange must increase the volume over the two pivots taken together. The following example explains why Lemma~\ref{lem:realcount} imposes the half-maximum condition only on greedy additions. Take
\[
 A=\begin{pmatrix}
 10000&9900&7000&-9900&-9900\\
 0&1000&-990&0&0\\
 0&0&100&46&99\\
 0&0&0&1&0\\
 0&0&0&0&1
 \end{pmatrix}.
\]
In the first stage, $h=18$, $k=2$ and $\lambda=2^{-1920}$. The greedy choices are $1,2,3$. At sizes one and two all exchange ratios are below $2.84$. For $I=\{1,2,3\}$, the ratios in \eqref{eq:realgain} for $(1,4)$ and $(1,5)$ are approximately $3.10790928$ and $7.04027885$, respectively. To verify these comparisons, take ratios of equal-order principal minors of $2^{1920}A\tr A+I_5$. The error bound $4\Lambda^{-150}+2\Lambda^{-500}$ preserves the comparisons with $3$.

The lexicographic rule selects $(1,4)$. Write $v(S)^2=\det Q_{SS}$. After deleting $1$, we can compare adding $4$ with adding $5$ to the same set $\{2,3\}$. By \eqref{eq:realgain}, the common denominator $v(\{2,3\})^2$ cancels, giving
\[
 \frac{R_{44}}{R_{55}}=\frac{v(\{2,3,4\})^2}{v(\{2,3,5\})^2}
 \approx\frac{3.10790928}{7.04027885}\approx0.44145 .
\]
Thus the prescribed addition achieves less than half the largest available diagonal, yet the exchange as a whole more than triples the squared volume.

\lead{Cost summary.}
Let $r_p\le\sqrt n$ be the rank deficiency in Lemma~\ref{lem:prime}. Table~\ref{tab:detcost} accounts separately for the two lists of primes and the auxiliary bordered matrix. This matrix has order $n+r_p$ and a known lifting prime. Computing the fractional parts of its inverse uses the same queries, updates and certificates as for $A$, with no further prime search. The cost of rounded pivots stays within budget because their number falls as the precision rises.
\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Step & Quantity controlling the cost & Bit operations\\
\midrule
First prime list & $O(\sqrt n\,h)$ rank tests & $\so(n^{\tau+1/2}h)$\\
Second prime list & $O(nh)$ tests of order $r_p$ & $\so((1+r_p^2+r_p^3)nh)$\\
Lifting and residues & Precision $O(\sqrt n\,h)$ & $\so(n^3h)$\\
Row and column queries & $\so(\sqrt n)$ queries including the border & $\so(n^3h)$\\
Correction updates & $\sum_i\log e_i\le 2nh$ for order $n$ & $\so(n^3h)$\\
Batch certificates & $O(n^2)$ entries in all attempts & $\so(n^3h)$\\
Image order & $\sum_i\log s_i\le nh$ & $\so(n^3h)$\\
\midrule
Rounded pivots & $\so(u)$ pivots at $O(nh/u)$ bits & $\so(n^3h)$\\
Exact reconstruction & $O(n^2)$ entries of $O(nh)$ bits & $\so(n^3h)$\\
\bottomrule
\end{tabular*}
\caption{Principal costs of uniform deterministic inversion, with $h=h(A)$. The first seven rows cover one fractional-part computation, including the auxiliary border. The last two cover one of $O(\log n)$ stages, with $u$ columns unselected at its start.}\label{tab:detcost}
\end{table}

\clearpage

\setlength{\parskip}{2pt}
\section{Output-dependent integer inversion}\label{sec:height}
A fractional inverse loses all information on unimodular inputs. To retain the integer parts we use an intermediate equality over $\Q$ from the Schur complement algorithm of Zhou and Wang \cite[Section~3.1]{ZW}. Our first step is to expand that equality along a single sequence of smaller matrices. The result is a sum of rectangular products. The sum of their inner dimensions weighted by entry length is at most $n^{1+o(1)}h$. This estimate lets us evaluate the sum at a cost that depends on the actual height~\eqref{eq:BA}.

\subsection{The exact identity for one step}\label{sec:oneschur}
Let $T$ be nonsingular of order $m$, with $\ell(T)\le H$. For $m$ above an absolute cutoff set
\[
 b=\lceil\log(2m)\rceil,\qquad l=\lceil m/b\rceil,\qquad t=b(H+b^4).
\]
With height parameter $H+b^4$ and $w=\lceil4m(H+b^4)/l\rceil\le4t$, Proposition~A.1 of \cite{ZW} gives unimodular integer shears $X,Y$ of entry length $O(b)$ such that
\[
 YTX=\begin{pmatrix}W&D\\E&F\end{pmatrix},\quad
 W\in\Z^{(m-l)\times(m-l)},\qquad \op{W^{-1}}\le 2^{4t}(2m)^{32}.
\]
Here we use the prescribed order $m-l$ available for nonsingular inputs. The spectral bound controls the integer part of the pivot inverse.

\lead{Compressing the fractional part.}
Take the Smith factors $d_1\mid\cdots\mid d_{m-l}$ of $W$ and the paired generators of \cite[Corollary~4.4]{ZW}, so $W^{-1}\equiv\sum_j f_jg_j\tr/d_j\bmod 1$. Set
\[
 \sigma=\max\bigl(\{1\}\cup\{d_j:d_j<2^t\}\bigr).
\]
Multiplication by $\sigma$ kills every term with $d_j\le\sigma$. For each remaining term reduce the two vectors modulo $d_j/\sigma$. The digit construction of \cite[Lemma~4.1]{ZW} uses $1+\lfloor\log(d_j/\sigma)/t\rfloor$ coordinates for this term. Every survivor has $\log d_j\ge t$. Hence the total number $a$ satisfies
\[
 a\le \frac{2\log|\det W|}{t}=O(m/b),
\]
by Hadamard's inequality and $\ell(W)=O(H+b)$. Taking the direct sum of the auxiliary blocks gives
\begin{equation}\label{eq:schurK}
 \sigma W^{-1}=K+LJ^{-1}R,\qquad K\in\Z^{(m-l)\times(m-l)}.
\end{equation}
Here $J$ has order $a$, $|\det J|=\prod_{d_j>\sigma}(d_j/\sigma)$, $\mx{J^{-1}}\le2$, and $L,J,R$ have entries of magnitude at most $(a+1)2^t$. For $a=0$ omit this term.

\lead{Recovering the integer part.}
The difference in~\eqref{eq:schurK} defining $K$ has maximum entry magnitude at most
\[
 \sigma\,2^{4t}(2m)^{32}+2a^2(a+1)^2 2^{2t}.
\]
Choose an odd prime avoiding $|\det W|=\prod_j d_j$ by sieving and a remainder tree \cite[Section~2.3]{ZW}. This prime also avoids $\det J$. Invert both matrices modulo a power of the prime exceeding twice the displayed bound and center the difference. This gives $K$ exactly with a modulus of $O(t)$ bits.

\newpage
\lead{Passing to the smaller matrix.}
Define $K_*=X\diag(K,0_l)Y$ and
\[
 M=\begin{pmatrix}J&RD\\EL&\sigma F-EKD\end{pmatrix},\quad
 P=X\begin{pmatrix}L&-KD\\0&\sigma I_l\end{pmatrix},\quad
 Q=\begin{pmatrix}R&0\\-EK&\sigma I_l\end{pmatrix}Y .
\]
The Schur complement of $J$ in $M$ is $\sigma S_0$, where $S_0=F-EW^{-1}D$ is nonsingular. Consequently $M$ is nonsingular of order $a+l=O(m/b)$. We claim that
\begin{equation}\label{eq:schurstep}
 \boxed{\sigma T^{-1}=K_*+PM^{-1}Q.}
\end{equation}
Indeed, $M^{-1}$ is the sum of $\diag(J^{-1},0_l)$ and
\[
 \binom{-J^{-1}RD}{I_l}(\sigma S_0)^{-1}
 \begin{pmatrix}-ELJ^{-1}&I_l\end{pmatrix}.
\]
Between the two maps in $P,Q$, omitting the outer shears, the first summand adds $LJ^{-1}R$ to $K$. The second gives
$\sigma\binom{-W^{-1}D}{I_l}S_0^{-1}\begin{pmatrix}-EW^{-1}&I_l\end{pmatrix}$
by~\eqref{eq:schurK}. The block inverse formula and $T^{-1}=X(YTX)^{-1}Y$ now give~\eqref{eq:schurstep}, the identity of \cite[Eq.~(10)]{ZW} in our notation. All new entries have $O(t)$ bits. Including the computation on $W$, the step costs $\so_\eta(m^{\rho(1)+\eta}t)$ bit operations for any fixed $\eta>0$, by the cited results and modular inversion by lifting.

\subsection{Composing the integer maps}
Start at $A_0=A$ and continue only on $A_{i+1}=M$ in~\eqref{eq:schurstep}. Write $m_i$ for the order of $A_i$ and $K_i,P_i,Q_i,\sigma_i$ for the corresponding $K_*,P,Q,\sigma$. Choose the cutoff so that $m_{i+1}\le m_i/2$ above it. At the constant-order leaf $A_d$ take $\sigma_d=\det A_d$ and $K_d=\adj A_d$.

Set $U_0=V_0=I_n$ and $D_{-1}=1$. Form the integer matrices and scalars
\[
 U_{i+1}=U_iP_i,\qquad V_{i+1}=Q_iV_i\quad(i<d),\qquad
 N_i=U_iK_i,\qquad D_i=D_{i-1}\sigma_i\quad(i\le d).
\]
Substitution replaces $U_iA_i^{-1}V_i/D_{i-1}$ by $N_iV_i/D_i$ and, if $i<d$, the next such term. Thus
\begin{equation}\label{eq:schursum}
 A^{-1}=\sum_{i=0}^d \frac{N_i V_i}{D_i},\qquad
 N_i\in\Z^{n\times m_i},\qquad V_i\in\Z^{m_i\times n}.
\end{equation}
We store the two factors separately. In particular we need not identify $D_d$ with the least denominator $s$. The product can contain factors that cancel in the sum.

\lead{Heights along the recursion.}
Put $b_i=\lceil\log(2m_i)\rceil$, $u_0=h+b_0^4$ and $u_{i+1}=c b_i u_i$ for a sufficiently large absolute $c$. The entries of $A_i$ have at most $u_i$ bits and those produced at this step have at most $u_{i+1}$ bits, including at the leaf. Since $m_{i+1}=O(m_i/b_i)$, we have $m_i u_i\le c_0^i n u_0$ for an absolute $c_0$. While $\log m_i\ge\sqrt{\log n}$, each step decreases $\log m_i$ by $\Omega(\log\log n)$ for large $n$. At most $O(\sqrt{\log n})$ halvings follow. Thus $d=O(\log n/\log\log n)$.

\newpage
Writing $v_i=\max\{h,\ell(N_i),\ell(V_i),\ell(D_i)\}$, we have $v_i=O(u_{i+1})$ since the lengths add with $O(\log n)$ extra bits per product and the $u_i$ grow at least geometrically. It follows that
\begin{equation}\label{eq:weighted}
 \sum_{i=0}^d m_i v_i=O\!\left(\sum_{i=0}^d m_i u_{i+1}\right)
 \le n^{1+o(1)}h .
\end{equation}
Indeed the last sum is at most $c(d+1)b_0\max\{1,c_0\}^d n u_0$. The factor $\max\{1,c_0\}^d=n^{o(1)}$ is absorbed into exponent slack.

\lead{Preprocessing cost.}
Tile each product defining $U_{i+1},V_{i+1},N_i$ into $O(n/m_i)$ square products of order $m_i$, padding with zeros as needed. Including the compression itself, step $i$ costs
$\so_\eta(n m_i^{\rho(1)-1+\eta}u_{i+1})$ bit operations. Since $\rho(1)\ge2$, summing by~\eqref{eq:weighted} gives $\so_\eps(n^{\rho(1)+\eps}h)$ for any $\eps>\eta$. The factors and denominators in~\eqref{eq:schursum} occupy at most $n^{2+o(1)}h$ bits.

\subsection{Evaluating the expansion at unknown height}
\lead{Denominator and sign.}
Compute the Smith diagonal of $A$ separately by \cite[Theorem~1.1]{ZW} within the preprocessing bound. Its last entry is $s$ and its product is $\Delta=|\det A|$. Choose an odd prime $p$ coprime to $\Delta D_d$. There are at most $\log|\Delta D_d|$ distinct prime divisors. Sieving this many plus two primes and using a product and remainder tree costs $\so(n^{1+o(1)}h)$ by~\eqref{eq:weighted}, with $\log p=O(\log(nh))=O(h)$. One determinant modulo $p$ distinguishes $\Delta$ from $-\Delta$.

\lead{Certification.}
For $z=h,2h,4h,\ldots$ take the least power $q$ of $p$ with $q\ge2^z$. Its bit length is $O(z)$. Compute the centered representative
\begin{equation}\label{eq:schurcert}
 C'=\ctr_q\!\left(\sum_{i=0}^d (sD_i^{-1}\bmod q)(N_iV_i\bmod q)\right).
 \qquad\text{Accept if }\quad n\mx A\mx{C'}+s<q .
\end{equation}
All $D_i$ divide $D_d$. Equation~\eqref{eq:schursum} therefore gives $AC'\equiv sI_n\bmod q$. The test forces equality entrywise, as in the size test of \cite[Section~3.2]{CS}. Once $q>2(n\mx A\mx C+s)$, centering gives $C'=C$ and the test succeeds. Since $s\le n\mx A\mx C$, the last $z$ is $O(\BA)$ and there are $O(\log n)$ trials.

\lead{Order of operations.}
Fix $r=\lceil n^\alpha\rceil$. Split the inner dimension of each $N_iV_i$ into blocks of width at most $r$. Keep short signed entries and center long entries modulo $q$. Each operand then has $O(\min\{z,v_i\})$ bits. Compute each block product over $\Z$, add the blocks for this level and only then apply the scalar $sD_i^{-1}\bmod q$. Applying this possibly long scalar to every input block could destroy the saving from short entries.

The products and their partial sums need at most twice the operand length plus $O(\log n)$ bits. As in Appendix~\ref{app:exponent}, recursion with a fixed rational bilinear scheme and padding adds only $O_\eta(\log n)$ guard bits. Thus each block product costs
$\so_\eta(n^{\rho(\alpha)+\eta}\min\{z,v_i\})$ bit operations, including its addition to the current sum.

\newpage
\lead{Proof of Theorem~\ref{thm:height}.}
Summing the precisions charged to all blocks in a trial gives
\begin{equation}\label{eq:charges}
 \sum_{i=0}^d\left\lceil\frac{m_i}{r}\right\rceil\min\{z,v_i\}
 \le (d+1)z+\frac1r\sum_i m_i v_i
 \le n^{o(1)}(z+n^{1-\alpha}h).
\end{equation}
Reading and reducing the factors and denominators costs $\so(n^{2+o(1)}h)$ per trial. Computing the scalars, reducing the level sums and applying the scalars costs another $\so(n^2z)$ per level. Entrywise reduction of the final fractions to lowest terms costs $\so(n^2\BA)$. These costs fit~\eqref{eq:heightgeneral} since $\rho(\alpha)\ge2$. Splitting a square product into width-$r$ products gives $\rho(1)\le\rho(\alpha)+1-\alpha$, so preprocessing fits as well. Choose $\eta<\eps/2$ and absorb the subpolynomial factors into the remaining slack. This proves~\eqref{eq:heightgeneral}. By \cite[Corollary~4.17]{AVZ},
\[
 \rho(t)\le 1+t+\frac{1}{4t}\qquad (t\ge1/2).
\]
In particular $\rho(1/2)=2$, so $\alpha=1/2$ gives~\eqref{eq:heightfast}. \hfill$\square$

\subsection{Comparison and sharpness at a prescribed height}\label{sec:compareheight}
If $\BA=O(n^\beta h)$ and $\beta\le1/2$, take $\alpha=1-\beta$. The two lengths in~\eqref{eq:heightgeneral} balance, giving $\rho(1-\beta)+\beta\le2+1/[4(1-\beta)]$. For $\beta\ge1/2$ use $\alpha=1/2$. These choices give $f$ in~\eqref{eq:fg}. For real exponents one can round $\alpha$ up on a fixed rational grid of mesh sufficiently small in terms of $\eps$. The displayed bound for $\rho$ changes by at most the mesh. Interleaving these finitely many algorithms and Theorem~\ref{thm:main} on a bit-operation basis attains the best bound up to a constant depending on $\eps$, without knowing $\beta$.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}ccccc@{}}
\toprule
Height $\beta$ & Square lifting & Adaptive $g(\beta)$ & $\min\{3,g(\beta)\}$ & Theorem~\ref{thm:height} $f(\beta)$\\
\midrule
$0$      & $9/4$   & $9/4$   & $9/4$   & $9/4$\\
$1/4$    & $5/2$   & $49/20$ & $49/20$ & $7/3$\\
$1/2$    & $11/4$  & $8/3$   & $8/3$   & $5/2$\\
$3/4$    & $3$     & $81/28$ & $81/28$ & $11/4$\\
$9/10$   & $3.150$ & $3.032$ & $3$     & $2.900$\\
$1$      & $13/4$  & $25/8$  & $3$     & $3$\\
\bottomrule
\end{tabular*}
\caption{Deterministic exponents for $\BA=O(n^\beta h)$, omitting the factor $h$, polylogarithms and arbitrarily small exponent slack. Square lifting uses $9/4+\beta$. Appendix~\ref{app:adaptive} derives the adaptive bound for the same outputs. Decimals are rounded to three places.}\label{tab:height}
\end{table}

We compare the explicit upper bounds. Subtraction gives
\[
 g(\beta)-f(\beta)=
 \begin{cases}
 \beta(1-2\beta^2)/(2(1-\beta^2)), & 0\le\beta\le1/2,\\
 1/[4(1+\beta)],& 1/2\le\beta\le1 .
 \end{cases}
\]
The adaptive comparison reaches $3$ at $\beta=\sqrt3/2$. Beyond this point the uniform algorithm gives the stronger comparison. Since $f(\beta)<3$ for $\beta<1$, the saving over their minimum is strict on the entire open interval.

\newpage
\lead{How much output can a height class contain?}
Fix $0<\beta\le1$ and an integer $H\ge1$. An inverse with $\BA=O(n^\beta h)$ takes $O(n^{2+\beta}h)$ bits, even if we write its entries as separate reduced fractions. We show that this much output is sometimes necessary. The construction copies a single large inverse entry into a dense rectangle while keeping the determinant equal to one.

Let $m$ be the largest power of two at most $n^\beta/4$ for sufficiently large $n$. Use the order-$2m$ block from~\eqref{eq:hard},
\[
 T=\begin{pmatrix}I_m&HQ\\ HJQ\tr&I_m\end{pmatrix},\qquad
 Q\tr Q=mI_m ,
\]
where $Q$ has entries $\pm1$ and $J$ is the upper shift. Its lower Schur complement is $I_m-mH^2J$, so $\det T=1$ and
\[
 e_{m+1}\tr T^{-1}e_{2m}=(mH^2)^{m-1}.
\]
Write $p+r=n-2m$ with $|p-r|\le1$ and let $\mathbf1_j$ denote the column of $j$ ones. Set
\[
 A=\begin{pmatrix}
 I_p&-\mathbf1_p e_{m+1}\tr&0\\
 0&T&-e_{2m}\mathbf1_r\tr\\
 0&0&I_r
 \end{pmatrix}.
\]
Then $\mx A=H$ and $\det A=1$. Block back substitution gives
\[
 A^{-1}=\begin{pmatrix}
 I_p&\mathbf1_p e_{m+1}\tr T^{-1}&(mH^2)^{m-1}\mathbf1_p\mathbf1_r\tr\\
 0&T^{-1}&T^{-1}e_{2m}\mathbf1_r\tr\\
 0&0&I_r
 \end{pmatrix}.
\]
Every entry has $O(m\log(mH))$ bits by the cofactor bound on $T$. Conversely each of the $pr=\Theta(n^2)$ entries in the upper right block has $\Theta(m\log(mH))=\Theta(n^\beta h)$ bits. Thus $\BA=\Theta(n^\beta h)$ and the inverse requires $\Omega(n^{2+\beta}h)$ bits. In particular the example uses only $0,1,-1$ when $H=1$.

For $1/2\le\beta\le1$ the power of $n$ in Theorem~\ref{thm:height} is therefore best possible for explicit output, up to arbitrarily small exponent slack. This is a worst-case statement within each height class. 
\lead{Height versus total length.}
For example, take $A=\diag(p_1,\ldots,p_n)$ for distinct primes between $n^2$ and $2n^2$ (there are enough for large $n$ by the prime number theorem). Then $s=\prod_i p_i$, $C_{ii}=s/p_i$ and $\BA=\Theta(n\log n)$. Yet every nonzero entry of the reduced inverse is just $1/p_i$, and the whole dense array of reduced fractions takes $O(n^2+n\log n)$ bits. Theorem~\ref{thm:height} adapts to the largest common numerator, which can be much longer than an individual reduced numerator.

\clearpage

\section{Applications}\label{sec:applications}

All five problems in Table~\ref{tab:apps} can be solved deterministically in $\so(n^3)$ bit operations for inputs with $O(\log n)$-bit entries. For matrix equations, adjugates and pseudoinverses, either inversion algorithm of Theorem~\ref{thm:main} suffices. For unit triangular matrices we give a direct deterministic algorithm, which also counts paths in a directed acyclic graph.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.24}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Explicit output & Bit operations & Main step\\
\midrule
$X$ in $AX=B$ or $XA=B$ & $\so(n^3\log(n\mx A)+n^{2.134}\log(1+\mx B))$ & Modular reduction\\
Unit triangular inverse $T^{-1}$ & $\so(n^3\log(n\mx T))$ & Rounded elimination\\
Adjugate $\adj(A)$ & $\so(n^3\log(n\max\{1,\mx A\}))$ & Rank and bordering\\
Moore--Penrose inverse $A^+$ & $\so(n^3\log(n\max\{1,\mx A\}))$ & Block inversion\\
All path counts in a DAG & $\so(n^3\log(n\mx{I-U}))=\so(n^3)$ & Triangular inversion\\
\bottomrule
\end{tabular*}
\caption{Bit bounds for $n\ge2$. In the first row, $A$ and $B$ have order $n$ and $A$ is nonsingular. In the last row, $U$ is the adjacency matrix of a simple directed acyclic graph in topological order.}\label{tab:apps}
\end{table}

\subsection{Solving \texorpdfstring{$AX=B$ and $XA=B$}{AX = B and XA = B}}\label{sec:systems}

\begin{corollary}\label{cor:solve}
Let $A,B\in\Z^{n\times n}$ with $A$ nonsingular. The unique rational solution of either $AX=B$ or $XA=B$ can be computed deterministically in
\begin{equation}\label{eq:solvecost}
 \boxed{\so\!\left(n^3\log(n\mx A)+n^{2.134}\log(1+\mx B)\right)}
 \quad\text{bit operations}.
\end{equation}
A Las Vegas algorithm attains the same bound in expectation.
\end{corollary}

\begin{proof}
Transposition reduces $XA=B$ to $A\tr X\tr=B\tr$ without changing the entry bounds, so we focus on $AX=B$. Put $h=h(A)$ and $b=\ell(B)$ as in \eqref{eq:height}. Direct block inversion gives
\[
 \begin{pmatrix}A&-B\\0&I\end{pmatrix}^{-1}
 =\begin{pmatrix}A^{-1}&A^{-1}B\\0&I\end{pmatrix},
 \qquad
 \begin{pmatrix}I&-B\\0&A\end{pmatrix}^{-1}
 =\begin{pmatrix}I&BA^{-1}\\0&A^{-1}\end{pmatrix}.
\]
Either inversion costs $\so(n^3(h+b))$ by Theorem~\ref{thm:main}. When $b$ is large, we can keep the block inversion independent of $b$ by first solving modulo a large prime power. The new right-hand side is then a residual with $O(h)$-bit entries.

\medskip\hrule\smallskip
\noindent\textbf{Algorithm 4. Solving $AX=B$ with a large right-hand side}
\begin{enumerate}\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}\setlength{\topsep}{4pt}
\item \textbf{Choose the precision.} Find a prime $p\nmid\det A$ with $\log p=O(h)$. Let $q$ be the least power of $p$ at least $2^{4h}$. Find the least positive $t$ with $M=q^t>\mx B$ by doubling the exponent and then using binary search.
\item \textbf{Solve modulo $M$.} Compute $Y=\ctr_M(A^{-1}B)$ by the lifting procedure below.
\item \textbf{Form the residual.} Compute $R=(B-AY)/M$ by exact division.
\item \textbf{Solve and combine.} Invert $\left(\begin{smallmatrix}A&-R\\0&I\end{smallmatrix}\right)$ using Theorem~\ref{thm:main}. Read $Z=A^{-1}R$ from the upper-right block and return $X=Y+MZ$ in lowest terms.
\end{enumerate}
\smallskip\hrule\medskip
The congruence $AY\equiv B\bmod M$ makes $R$ integral. Since centering gives $\mx Y\le M/2$, we have
\begin{equation}\label{eq:smallrhs}
 \mx R\le\frac{\mx B+n\mx A\mx Y}{M}\le 1+\frac{n\mx A}{2}.
\end{equation}
The matrix in step~4 thus has order $2n$ and height $O(h)$, and its inversion costs $\so(n^3h)$. Substituting $AZ=R$ gives $AX=AY+MR=B$. The same choices work for $B=0$, with $b=0$ and $t=1$.

\newpage
\lead{Lifting at arbitrary precision.}
Choose $p$ deterministically by Lemma~\ref{lem:prime}. In the Las Vegas variant, retain the prime from the proof of \cite[Lemma~13]{BLS} and retry on failure. Either search costs $\so(n^3h)$ in its model. Since $\log q=\Theta(h)$, we have $t=O(1+b/h)$ and $\log M=O(h+b)$. The doubling search tests only exponents below $2t$, so binary powering keeps the combined cost of both searches for $t$ within $\so(h+b)$.

Apply \eqref{eq:liftrec} with $U=A$ and radix $q$ up to the first $s=2^j-1\ge t$. Then $t\le s<2t$ even for $t=1$. For large $b$ the hypothesis $\log s=O(\log n)$ of \cite[Lemma~15]{BLS} may fail. The induction in Lemma~\ref{lem:lift} still gives $AD_s=I-q^sR_s$ at every level, with $O(h)$-bit entries in $D_1,R_\ell,C_\ell$. We store only these short matrices. Constructing all $O(\log(2t))$ levels costs $\so(n^3h)$ bit operations, since $\so$ allows polylogarithms in the input bit lengths.

To apply $D_s$ without expanding it, define $\Phi_j(V)=D_jV\bmod M$. Equation~\eqref{eq:liftrec} gives
\begin{align*}
 \Phi_1(V)&=D_1 V\bmod M,\\
 \Phi_{2\ell+1}(V)&=\bigl(\Phi_\ell((V+q^\ell R_\ell V)\bmod M)
                      +q^{2\ell}C_\ell V\bigr)\bmod M .
\end{align*}
Each level makes a single recursive call at the \emph{same modulus $M$}. Since $M\mid q^s$, centering $\Phi_s(B\bmod M)$ gives all $n$ columns of $Y$ without forming $D_s$.

\lead{Turning long entries into additional columns.}
In each product $SV$ in the recurrence, as well as in $AY$, the entries of the left factor have $O(h)$ bits and those of the right factor have $O(h+b)$ bits. Split $V$ into $d=O(1+b/h)$ signed base-$2^h$ digits and compute
\[
 S[V_0\ \cdots\ V_{d-1}]=[SV_0\ \cdots\ SV_{d-1}],
 \qquad SV=\sum_{i=0}^{d-1}2^{hi}SV_i .
\]
Each entry of a digit product has $O(h+\log n)=O(h)$ bits. Balanced shifts and additions use $O(n^2dh)$ bits per level. Binary powering for the powers of $q$ modulo $M$, entrywise reductions and digit recombination cost $\so(n^2(h+b))$ in total. By \eqref{eq:smallrhs} and Hadamard's inequality, the numerators and denominators of $Z$ have $O(nh)$ bits. Forming $Y+MZ$ and reducing to lowest terms costs $\so(n^3h+n^2b)$.

\lead{Choosing the group width.}
Grouping more digit columns together reduces the number of products when $b$ is large but increases the cost of a single product. For fixed rational $k\ge1$ and fixed $\eta>0$, put $f=1+k+1/(4k)+\eta$. By tensor symmetry and the rectangular bounds of \cite{U} and \cite[Corollary~4.17]{AVZ}, an $n\times n$ by $n\times\lceil n^k\rceil$ product on $O(h)$-bit entries costs $\so_{k,\eta}(n^fh)$ bit operations. To see the bit cost, fix a rational bilinear scheme within the exponent slack. For $k=a/c$ choose a sufficiently large perfect $c$th power as the base. Padding $n$ to the next power of this base changes dimensions by constant factors. Each linear form has fixed coefficients and bounded length, so clearing a common denominator at each level adds only $O_{k,\eta}(\log n)$ bits along a path.

With zero padding in the last group, the $nd$ digit columns require
\[
 \left\lceil\frac{nd}{\lceil n^k\rceil}\right\rceil
 =O\bigl(1+n^{1-k}b/h\bigr)
\]
groups. Summing over the lifting levels and including the final solve gives
\begin{equation}\label{eq:solvewidth}
 \so_{k,\eta}\!\left(n^3h+n^{1+k+1/(4k)+\eta}h+n^{2+1/(4k)+\eta}b\right).
\end{equation}
Take $k=1.866=933/500$ and $\eta=10^{-5}$. Define the common margin
\[
 \delta=0.134-\frac{125}{933}-10^{-5}=\frac{1267}{93300000}>0.
\]
The last two exponents in \eqref{eq:solvewidth} are $3-\delta$ and $2.134-\delta$. This proves \eqref{eq:solvecost} in both models with the exponent slack included.
\end{proof}

\newpage
\lead{The limiting group width.}
To keep the coefficient of $h$ cubic, we require $1+k+1/(4k)+\eta\le3$. As $\eta$ tends to zero, the largest admissible $k$ tends to $1+\sqrt3/2$. Taking a rational $k$ just below this limit and then choosing $\eta>0$ sufficiently small gives, for each fixed $\varepsilon>0$,
\[
 \so_\varepsilon\!\left(n^3h+n^{3-\sqrt3/2+\varepsilon}b\right).
\]
When $b\ge nh$, the choice $k=2$ gives $\so_\varepsilon(n^{2.125+\varepsilon}b)$ because $n^{3.125+\varepsilon}h\le n^{2.125+\varepsilon}b$. This improves \eqref{eq:solvecost} for $0<\varepsilon<0.009$.

\lead{Example.}
To illustrate the residual identity, take $M=32$, $A=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$ and $B=\left(\begin{smallmatrix}17&-14\\5&7\end{smallmatrix}\right)$. Here $M>\mx B$ and $\gcd(M,\det A)=1$. Direct calculation gives
\[
 Y=\begin{pmatrix}-1&-1\\-13&-12\end{pmatrix},\quad
 R=\begin{pmatrix}1&0\\1&1\end{pmatrix},\quad
 X=Y+32A^{-1}R=\frac13\begin{pmatrix}29&-35\\-7&28\end{pmatrix}.
\]

\lead{Output size.}
Fix integers $H_A,H_B\ge1$. Over inputs with $\mx A\le H_A$ and $\mx B\le H_B$, the maximum bit length of the explicit answer to either equation is
\begin{equation}\label{eq:solveout}
 \Theta\!\left(n^3\log(nH_A)+n^2\log(1+H_B)\right).
\end{equation}
In Cramer's rule for $AX=B$, each numerator uses exactly one column of $B$, so Hadamard's inequality contributes only one term $\log(1+H_B)$ per entry for $B$. For the lower bound, Theorem~\ref{thm:lower} with $B=I_n$ forces the first term, even for $n=2,3$. Taking $A=I_n$ and every entry of $B$ equal to $H_B$ forces the second. The larger bound is at least half their sum. Transposition preserves the bit length.

Thus \eqref{eq:solvecost} matches \eqref{eq:solveout} up to logarithmic factors whenever $\log(1+H_B)=O(n^{0.866}\log(nH_A))$. The limiting estimate allows any fixed exponent below $\sqrt3/2$ in place of $0.866$.

\lead{An equivalent rectangular product problem.}
The bound $\so(n^3h+n^2b)$ is attainable if and only if two binary matrices of sizes $n\times n$ and $n\times n^2$ can be multiplied over $\Z$ in $\so(n^3)$ bit operations. First assume the system bound. Pack the columns of the wide matrix into a single block. For binary matrices $U,V_0,\ldots,V_{n-1}$ of order $n$, put $V=[V_0\ \cdots\ V_{n-1}]$, $r=2^{\lceil\log(n+1)\rceil}$ and $D=\sum_{i=0}^{n-1}r^iV_i$. Then
\[
 \begin{pmatrix}I&-U\\0&I\end{pmatrix}^{-1}
 \begin{pmatrix}0&D\\0&0\end{pmatrix}
 =\begin{pmatrix}0&UD\\0&D\end{pmatrix}.
\]
Since $r>n$, no digit of $UD$ carries into the next, so its digits recover all the $UV_i$. Each entry of $D$ has $O(n\log n)$ bits. The solver would therefore compute $UV$ in $\so(n^3)$ bit operations even for a unit triangular ternary coefficient matrix.

Conversely, assume the binary product bound. We first extend it to signed $O(h)$-bit entries. The outputs have $O(h)$ bits since $h\ge\log n$. Choose $O(h)$ small primes whose product exceeds twice the largest possible output magnitude. Splitting residues into bit planes uses $O(\log^2(2h))$ binary products per prime. With remainder trees and centered Chinese remaindering, the total cost is $\so(n^3h)$.

Given a prime $p\nmid\det A$ with $\log p=O(h)$, apply step~2 of Algorithm~4, now taking the least $t$ with $M=q^t>2^{2nh+b+1}$. Hadamard's inequality bounds the numerator and denominator of each reduced entry by $2^{nh+b}$ and $2^{nh}$, respectively. We can therefore reconstruct the solution directly as in Section~\ref{sec:frac}. The $O(n(n+b/h))$ digit columns fit into $O(1+b/(nh))$ groups of width $n^2$, giving a total cost of $\so(n^3h+n^2b)$.

Finally, find $p$ by Lemma~\ref{lem:prime}. The bordered matrix in that lemma already has a good prime, so the preceding reconstruction with identity right-hand side gives its inverse. A balanced least common multiple tree supplies the denominator. Both steps fit within $\so(n^3h)$, avoiding recursion and proving the converse independently of Theorem~\ref{thm:main}. The two reductions preserve deterministic and Las Vegas expected bounds.

\newpage
\subsection{Unit triangular matrix inversion}\label{sec:tri}
\begin{theorem}\label{thm:tri}
Let $T,F\in\Z^{n\times n}$ with $T$ unit triangular. A deterministic algorithm solves $TX=F$ in $\so(n^3\log(n\mx{[T\ F]}))$ bit operations. In particular, it computes $T^{-1}$ in $\so(n^3\log(n\mx T))$ bit operations.
\end{theorem}

Reverse the equations and unknowns if necessary to make $T$ upper triangular. The expensive step in block back substitution is a product $DB$, where $D$ is a block of $T$ and $B$ is part of the solution. Even for ternary input, entries of $B$ can have $\Theta(n)$ bits. We approximate $B$ by a sum of rank-one matrices, multiply each term by $D$ and correct the resulting product with one modular computation.

\medskip\hrule\medskip
\noindent\textbf{Algorithm 5. Recursive triangular solve}\\
\textbf{Input.} A row interval $S$ and a right-hand side $G$ with $n$ columns. Initially $S$ contains all rows and $G=F$.\\
\textbf{Output.} The solution of $T[S,S]X[S,:]=G$.\\
All rounding is entrywise to the nearest integer, with a fixed rule for ties.
\begin{enumerate}\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}\setlength{\topsep}{3pt}
\item \textbf{Solve the lower block.} If $s=|S|=1$, return $G$. Otherwise split $S$ into consecutive intervals of lengths $\lfloor s/2\rfloor$ and $m=\lceil s/2\rceil$. Write
\[
 T[S,S]=\begin{pmatrix}T_{11}&D\\0&T_{22}\end{pmatrix},
 \qquad G=\begin{pmatrix}G_1\\G_2\end{pmatrix}.
\]
Solve $T_{22}B=G_2$ recursively.
\item \textbf{Eliminate with rounding.} Start with $R=B$. While $R\ne0$, choose an entry $p_i=R_{\alpha_i,\beta_i}$ of maximum magnitude, breaking ties in row order. Save $p_i$, its column $u_i=R_{:,\beta_i}$ and its row $v_i\tr=R_{\alpha_i,:}$. Set
\begin{equation}\label{eq:pivot}
 R\gets R-\round{u_i v_i\tr/p_i}.
\end{equation}
The unrounded update agrees with $R$ on the pivot row and column. Each step therefore zeros a new row and column permanently. After $t\le m$ steps,
\begin{equation}\label{eq:round}
 B=\sum_{i=1}^t u_i v_i\tr/p_i+E,\qquad \mx E\le t/2 .
\end{equation}
We need only the bound on $E$, so we never form it.
\item \textbf{Recover the product.} Use balanced summation to form $Q=\sum_{i=1}^t\round{(Du_i)v_i\tr/p_i}$. Choose the least power of two $q>m^2\mx D+m$ and set
\begin{equation}\label{eq:fix}
 P=Q+\ctr_q\big((D\bmod q)(B\bmod q)-(Q\bmod q)\big).
\end{equation}
\item \textbf{Solve the upper block.} Solve $T_{11}X_1=G_1-P$ recursively and return $X_1$ stacked above $B$.
\end{enumerate}
\hrule\medskip

\lead{Exactness of the correction.}
There are two sources of error. Rounding in \eqref{eq:pivot} contributes at most $mt\mx D/2$ per product entry. Rounding the summands of $Q$ contributes at most $t/2$. Indeed, with $\Delta_i=\round{(Du_i)v_i\tr/p_i}-(Du_i)v_i\tr/p_i$, we have
\[
 DB-Q=DE-\sum_i\Delta_i,\qquad
 \mx{DB-Q}\le \tfrac t2(m\mx D+1)<q/2.
\]
Thus the centered residue in \eqref{eq:fix} is exactly $DB-Q$, including when $D=0$ or $B=0$. Hence $P=DB$, and induction on $s$ proves the recursive solve correct. In particular, each $B$ consists of rows of the global solution $X$.

\lead{Total pivot length.}
A single pivot can be large. To control the sum of all pivot lengths at a node, we express the product of the pivots as a determinant of order $n$.
\begin{lemma}\label{lem:pivot}
Put $M_0=\mx{[T\ F]}$. At each node, $\sum_{i=1}^t(1+\log|p_i|)=O(n\log(nM_0))$.
\end{lemma}
\begin{proof}
List the pivot rows and columns in selection order as $I,J$, using their indices in $X$. Extend $E$ by zero rows to $E'\in\Q^{n\times n}$ supported on the rows of $B$. Restrict \eqref{eq:round} to $I,J$. Since earlier pivot rows and columns stay zero, the restricted columns $u_i$ form a lower triangular matrix with diagonal $p_i$, while the restricted rows $v_i\tr/p_i$ form a unit upper triangular matrix. Hence
\[
 \prod_{i=1}^t|p_i|=\big|\det((X-E')[I,J])\big|.
\]
For each $i$, replace column $I_i$ of $T$ by column $J_i$ of $F-TE'$ and call the resulting matrix $M$. The replacement columns in $T^{-1}M$ come from $X-E'$ and the others from the identity. Expanding along the latter and using $\det T=1$ gives
\[
 \big|\det((X-E')[I,J])\big|=|\det M|\le n!\big(M_0(1+n^2)\big)^n.
\]
The inequality follows from $\mx{E'}\le n/2$. Taking logarithms and using $t\le n$ proves the claim.
\end{proof}

\begin{proof}[Bit complexity in Theorem~\ref{thm:tri}]
Write $b=\log(nM_0)$. We first bound the work at an internal node, excluding recursive calls.

\emph{Elimination and summation.}
At step $i$, $\mx R=|p_i|$. Finding the pivot, updating $R$, multiplying $D$ by $u_i$ and computing the rounded summand of $Q$ take $O(mn)$ operations on integers of $O(b+\log|p_i|)$ bits, since $\mx{Du_i}\le mM_0|p_i|$ and $\mx{v_i}\le|p_i|$. Lemma~\ref{lem:pivot} gives a total cost of
\[
 \so\!\left(mn\sum_{i=1}^t(b+\log|p_i|)\right)=\so(mn^2b).
\]
For each entry of $Q$, the summands have total length $O(nb)$. At each level of a balanced summation tree, the groups are disjoint and each partial sum uses at most $\lceil\log n\rceil$ bits beyond its longest summand. Since there are at most $n$ groups and $b\ge\log n$, the total length per level is $O(nb)$ even when pivot lengths differ.

\emph{Correction and block updates.}
Since $\log q=O(b)$, classical modular multiplication costs $\so(m^2nb)$ bit operations. Cramer's rule bounds each entry of $X$ by $O(nb)$ bits. If $L$ indexes the rows below $S$, then $G=F[S,:]-T[S,L]X[L,:]$ throughout the recursion. Hence $G$ and $DB$ also have $O(nb)$-bit entries. Reading the blocks, reducing $B$ and $Q$, and updating the right-hand side cost $\so(mn^2b)$ bit operations.

\emph{Summing over the recursion.}
At each depth the intervals are disjoint, so $\sum m\le n$. Each of the $O(\log n)$ depths costs $\so(n^3b)$ bit operations, and each of the $n$ leaves costs $O(n^2b)$. Taking $F=I_n$ gives the inversion bound.
\end{proof}

\lead{Output size.}
For $H\ge1$, let $U$ have ones strictly above the diagonal and zeros elsewhere. If $T=I-HU$, then
\[
 (T^{-1})_{ij}=H(1+H)^{j-i-1}\qquad (i<j).
\]
In $\sum_{a=0}^{n-1}(HU)^a$, each subset of intermediate vertices specifies one path. Its weight is $H$ for the first edge times a further factor $H$ for each intermediate vertex. By the triangle inequality, the same expression bounds the magnitude of the corresponding inverse entry for every unit upper triangular $T$ with $\mx T\le H$. Since $\Theta(n^2)$ pairs have $j-i=\Theta(n)$, the worst-case output length is $\Theta(n^3\log(1+H))$ bits, hence cubic for ternary input.

\subsection{Computing the adjugate}\label{sec:adj}

For singular $A$, a single border links rank computation to the adjugate. The lower-right block of the bordered inverse tests whether the chosen nonsingular minor has maximum order. At rank $n-1$, the off-diagonal blocks determine the adjugate.

\begin{lemma}[Rank and a pivot minor]\label{lem:rank}
Given $A\in\Z^{n\times n}$, one can find $r=\rank_{\Q}A$ and a nonsingular submatrix $A[I,J]$ of order $r$ in $\so(n^3\log(n\max\{1,\mx A\}))$ bit operations. The deterministic and Las Vegas versions use the corresponding inversion algorithms of Theorem~\ref{thm:main}.
\end{lemma}
\begin{proof}
Let $h=h(A)$. Start with the empty minor, of determinant one. For a nonsingular pivot minor $D=A[I,J]$ of order $k$, write $I^c,J^c$ for the complementary index sets. Let $U,V$ consist of the columns of $I_n$ indexed by $I^c,J^c$, respectively. Set
\begin{equation}\label{eq:rank}
 E=\begin{pmatrix}A&U\\ V\tr &0\end{pmatrix},\qquad
 E^{-1}=\begin{pmatrix}X&Y\\Z&W\end{pmatrix}.
\end{equation}
Expansion along the border gives $\det E=\pm\det D$. The last $n-k$ columns of $EE^{-1}=I$ give $V\tr Y=I$ and $AY+UW=0$. Solving first for the rows of $Y$ indexed by $J$ yields
\[
 -W=S:=A[I^c,J^c]-A[I^c,J]D^{-1}A[I,J^c],
 \qquad \rank S=r-k.
\]
For $k=0$ we have $S=A$. Thus one inversion of order at most $2n$ recovers the exact Schur complement, and $S=0$ certifies that the current minor has maximum order.

\lead{Deterministic pivot selection.}
At each stage we halve an upper bound $t$ on $\rank S$, starting with $t=n$. Write $\nu_2$ for the exponent of two in a rational number, with $\nu_2(0)=+\infty$. We maintain $\nu_2(S_{ij})\ge0$. Recompute $S=-W$ exactly at the start of each stage, then work modulo $2^L$ with
\[
 L=\left\lceil 2nh/t\right\rceil .
\]
First reduce each fraction in $-W$ to lowest terms. The common denominator of $E^{-1}$ may be even, but the valuation invariant makes every reduced denominator in $S$ odd. Thus each residue is well defined. While the residue matrix is nonzero, choose a pivot $a$ of minimum valuation $v<L$. Append its row and column to $I,J$, multiplying the minor determinant by $a$ up to sign. For pivot column and row entries $b,c$, update an entry $z$ by
\[
 z\gets z-b(c/2^v)(a/2^v)^{-1}\pmod {2^L}.
\]
Both $b$ and $c$ have valuation at least $v$. Thus $(c/2^v)(a/2^v)^{-1}$ is integral at two and known modulo $2^{L-v}$. Multiplication by $b$ restores precision modulo $2^L$. By induction the residues represent the exact successive Schur complements, whose reduced denominators remain odd.

Let $D'$ be the enlarged pivot minor and $S'$ the remaining exact Schur complement. At termination every entry of $S'$ has valuation at least $L$. If $s=\rank S'>0$, choose a nonzero $s$-minor $\delta$ of $S'$. By the Schur determinant identity, $\det(D')\delta$ is, up to sign, a nonzero integer minor of $A$. Consequently
\[
 2^{Ls}\le|\det(D')\delta|\le 2^{nh}.
\]
Hence $s\le\lfloor t/2\rfloor$. Replace $t$ by this bound and repeat until $t=0$. Recomputing \eqref{eq:rank} at each stage lets us increase the precision without retaining discarded digits.

Inversion, entrywise gcd reduction and reduction modulo $2^L$ cost $\so(n^3h)$ per stage because the exact numerators and denominators have $O(nh)$ bits. Each pivot lowers the residual rank by one. There are at most $t$ pivots, each costing $\so(n^2L)$. Since $tL=O(nh)$ and $t$ halves at every stage, the total cost is $\so(n^3h)$.

\lead{Las Vegas alternative.}
Choose a prime uniformly among the first $8nh$ odd primes. Use modular elimination to select a pivot minor of maximum modular rank. Accept it exactly when $W=0$ in \eqref{eq:rank}. A fixed nonzero $r$-minor has magnitude at most $2^{nh}$, so at most $nh$ primes divide it. Each trial thus succeeds with probability at least $7/8$. Generating the primes, reducing the entries and performing elimination fit the stated bound. With Las Vegas inversion of $E$, each trial costs $\so(n^3h)$ in expectation.
\end{proof}

\begin{corollary}\label{cor:adj}
For $A\in\Z^{n\times n}$, one can compute $\adj(A)$ in $\so(n^3\log(n\max\{1,\mx A\}))$ bit operations.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:rank} and form \eqref{eq:rank} for a minor of order $r$. Return
\[
 \adj(A)=
 \begin{cases}
  \det(A)A^{-1}, & r=n,\\
  -\det(E)\,YZ, & r=n-1,\\
  0, & r<n-1 .
 \end{cases}
\]
At full rank $E=A$. Below rank $n-1$, every cofactor vanishes. At rank $n-1$, write $U=e_i$ and $V=e_j$. Since $W=0$, the inverse identities give $AY=0$, $ZA=0$ and $Y_j=Z_i=1$. Thus $Y$ and $Z$ span the right and left kernels, respectively. Now $A\adj(A)=\adj(A)A=0$ implies $\adj(A)=cYZ$, and expanding the bordered determinant gives $\det E=-e_j\tr\adj(A)e_i=-c$.

Theorem~\ref{thm:main} supplies the inverse and signed determinant of $E$. Scaling the inverse or forming the outer product takes $O(n^2)$ operations on numbers of $O(nh(A))$ bits. These operations and the rank computation fit the claimed bound.
\end{proof}

\subsection{The Moore--Penrose pseudoinverse}
\begin{corollary}\label{cor:pinv}
For every $A\in\Z^{n\times n}$, the exact Moore--Penrose inverse $A^+$ can be computed in $\so(n^3\log(n\max\{1,\mx A\}))$ bit operations.
\end{corollary}
\begin{proof}
Find $r,I,J$ by Lemma~\ref{lem:rank}. If $r=0$, return zero. Otherwise form
\[
 L=A[:,J],\qquad R=A[I,:],\qquad G=L\tr A R\tr .
\]
The columns of $L$ and rows of $R$ form bases of the column and row spaces of $A$, respectively. Thus $G$ represents the composition
\[
 \R^r \xrightarrow{\,R\tr\,} \row(A)
 \xrightarrow{\,A\,} \col(A)
 \xrightarrow{\,L\tr\,} \R^r.
\]
All four spaces have dimension $r$. The first map is bijective by construction. The second is injective because $\row(A)=(\ker A)^\perp$. The third is injective on $\col(A)$ because the columns of $L$ span it. Hence $G$ is nonsingular.

To avoid multiplying by the potentially large entries of $G^{-1}$, we obtain both products from a single block inverse. Block back substitution gives
\begin{equation}\label{eq:pinv}
 \left[\begin{pmatrix}
 I_n&-R\tr &0\\
 0&G&-L\tr \\
 0&0&I_n
 \end{pmatrix}^{-1}\right]_{1,3}=R\tr G^{-1}L\tr=A^+ .
\end{equation}
For the last equality, take $y\in\R^n$ and put $x=R\tr G^{-1}L\tr y$. Then $L\tr(Ax-y)=0$, so the residual is orthogonal to $\col(A)$ and $x$ minimizes $\op{Ax-y}$. Every other minimizer differs from $x$ by a vector in $\ker A$. Since $x\in\row(A)$, it is the unique minimizer of least norm, which characterizes $A^+y$ \cite{Penrose}.

Forming $G$ takes $O(n^3)$ integer operations, and $\mx G\le n^2\mx A^3$. All entries of the input matrix in \eqref{eq:pinv} therefore have $O(\log(n\mx A))$ bits. Its order is $2n+r\le3n$, so Theorem~\ref{thm:main} gives the claimed cost.
\end{proof}

\newpage
\subsection{Counting paths between all pairs in a DAG}
\begin{corollary}\label{cor:paths}
Let $U$ be the adjacency matrix of a simple directed acyclic graph on $n$ vertices in topological order. A deterministic algorithm computes all exact path counts in
\[
 \so\!\left(n^3\log(n\mx{I-U})\right)=\so(n^3)
\]
bit operations.
\end{corollary}
\begin{proof}
Use $U_{ij}=1$ for an edge from $i$ to $j$. The matrix $U$ is strictly upper triangular, so $U^n=0$ and
\[
 (I-U)^{-1}=I+U+\cdots+U^{n-1}.
\]
The $(i,j)$ entry of $U^a$ counts walks of length $a$ from $i$ to $j$. No walk in a DAG revisits a vertex, so every walk is a path \cite[Lemma 6.3]{DAG}. The identity counts the empty paths. Subtract it if only positive lengths are required.

Apply Theorem~\ref{thm:tri} to $I-U$, whose largest entry magnitude is one. If necessary, sort the vertices topologically in $O(n+m)$ graph operations for $m$ edges. In topological order a path is determined by its vertex set, so each count has $O(n)$ bits. Restoring the original labels therefore costs at most $O(n^3)$ bit operations.
\end{proof}

\lead{Example.}
Consider the graph on four vertices with edges $1\to2$, $1\to3$, $2\to3$, $2\to4$ and $3\to4$. The triangular matrix and its inverse are
\[
 I-U=\begin{pmatrix}
 1&-1&-1&0\\0&1&-1&-1\\0&0&1&-1\\0&0&0&1
 \end{pmatrix},
 \qquad (I-U)^{-1}=\begin{pmatrix}
 1&1&2&3\\0&1&1&2\\0&0&1&1\\0&0&0&1
 \end{pmatrix}.
\]
The $(1,4)$ entry counts two paths of length two, through $2$ or $3$, and one of length three, through both.

\lead{Comparison with dynamic programming.}
Running the single-source dynamic program \cite[Lemma~4]{Epp} from every vertex takes $O(n(m+n))$ additions of $O(n)$-bit counts. This gives an upper bound of $O(n^2(m+n))$ bit operations, or $O(n^4)$ on dense graphs. In the complete ordered graph of \eqref{eq:dagintro}, the count $2^{j-i-1}$ from $i$ to $j$ occupies $j-i$ bits. Summing over $i<j$ gives $\Theta(n^3)$ bits. Triangular inversion thus matches the worst-case output size up to logarithmic factors.

\clearpage
\section{Inversion of polynomial matrices}\label{sec:poly}

If all nonconstant entries lie in one row, every column may have degree $d$, yet each term in the determinant expansion uses only one entry from that row. A cofactor uses at most one. We exploit this distinction twice, first to bound the cost of expanding a factored inverse over a field and then to control entry lengths in a reduction to integer inversion.

\subsection{The degree parameter and the main result}
Let $A=(a_{ij})\in K[x]^{n\times n}$ be nonsingular over $K(x)$, where $K$ is a field and $n\ge2$. We compute the explicit pair
\[
 N=\adj A,\qquad \Delta=\det A,\qquad A^{-1}=N/\Delta .
\]
We store each input polynomial as a list of coefficients through its own degree, with a single zero for the zero polynomial. The output consists of all coefficients of $N$ and $\Delta$ before cancellation. For integer inputs these coefficients lie in $\Z$.

Give each nonzero entry weight $d_{ij}=\deg a_{ij}$ and each zero entry weight zero. Define
\begin{equation}\label{eq:pdeg}
 d=\max_{i,j}d_{ij},\qquad
 D=D(A)=\max_{\pi\in S_n}\sum_{i=1}^n d_{i,\pi(i)} .
\end{equation}
The \emph{generic determinant bound} $D$ \cite{GSSV,LNZ} satisfies $d\le D\le nd$. Each term in the expansion of a minor selects entries in distinct rows and columns. Extending this selection to a permutation shows that every minor has degree at most $D$. In the one-row example, $D=d$ even if every column has degree $d$.

For $A\in\Z[x]^{n\times n}$ put
\[
 H=\max_{i,j,k}|[x^k]a_{ij}|,\qquad h=\lceil\log(n(d+1)H)\rceil .
\]

\begin{theorem}[Polynomial inversion]\label{thm:poly}
For any admissible matrix multiplication exponent $2<\omega\le3$ over $K$, one can compute $(N,\Delta)$ deterministically in
\begin{equation}\label{eq:polyfield}
 \so(n^\omega+n^2D)\quad\text{field operations}.
\end{equation}
Over $\Z[x]$, a deterministic reduction to one integer inversion with signed determinant gives
\begin{equation}\label{eq:polybits}
 \boxed{\so\!\left(n^3(1+D)\log(n(d+1)H)\right)}
 \quad\text{bit operations}.
\end{equation}
The deterministic and Las Vegas algorithms of Theorem~\ref{thm:main} give this bound in the worst case and in expectation, respectively.
\end{theorem}

For $D=0$, \eqref{eq:polybits} recovers the integer bound. For $d\ge1$, concentrating all nonconstant entries in one row gives $D=d$ and saves a factor of order $n$ compared with $D=nd$. At the latter extreme, the bound is $\so(n^4d\log(n(d+1)H))$. Theorem~\ref{thm:polyout} shows that for $n\ge3$ the bound matches the worst-case output size up to polylogarithmic factors throughout the range of $D$.

\lead{Relation to earlier field algorithms.}
For $d\ge1$, Storjohann \cite[Corollary~6.12]{S} obtained $(n^3d)^{1+o(1)}$ expected field operations. Zhou, Labahn and Storjohann \cite[Theorem~12]{ZLS} obtained $(n^3s)^{1+o(1)}$ deterministically, where $s$ is one plus the average column degree. We refine their analysis by bounding the sum of column degrees in terms of $D$ and retaining $\omega$ in the expansion cost.

\subsection{Controlling the sum of column degrees}\label{sec:fieldpoly}
We use partial linearization \cite[Section~6]{GSSV} to replace a high-degree row by several equations of lower degree. A greedy matching gives an upper bound $W$ within a factor of two of $D$, so neither algorithm requires a maximum-weight assignment.

\begin{lemma}[Row expansion]\label{lem:horner}
One can construct an integer $W$ with $D\le W\le 2D$ and a matrix $F\in K[x]^{m\times m}$, $n\le m\le2n$, such that
\[
 \det F=\Delta,\qquad (F^{-1})_{1:n,1:n}=A^{-1},\qquad
 \xi:=\sum_{j=1}^m\deg F_{*,j}\le4D.
\]
Here the degree of a column is the largest degree of any entry in it. The construction takes $\so(n^2+nD)$ coefficient operations and uses only the input coefficients, their negatives and $0,\pm1$.
\end{lemma}

\begin{proof}
Scan all positions, including those of weight zero, in nonincreasing order of $d_{ij}$. If row $i$ and column $j$ are both unmarked, mark them and set $r_i=c_j=d_{ij}$. The selected positions form a permutation, since any unmatched row and column would have been matched at their intersection. For each position $(i,j)$, whichever of its row and column was marked first received a weight at least $d_{ij}$. Hence
\[
 d_{ij}\le r_i+c_j,\qquad D\le W:=\sum_i r_i+\sum_j c_j\le2D .
\]
Summing over a maximizing permutation gives the lower bound on $W$. The upper bound holds because $W$ is twice the weight of the selected permutation.

Set $\ell=1+\lfloor W/n\rfloor$ and $k_i=\lfloor r_i/\ell\rfloor$. Split the first $k_i\ell$ coefficients of row $i$ into blocks of length $\ell$ and place all remaining coefficients in one last block. Thus
\[
 A_{i,*}=\sum_{u=0}^{k_i}x^{u\ell}F_{iu},\qquad
 \deg F_{iu}<\ell\ (u<k_i),\qquad
 \deg (F_{i k_i})_j\le c_j+\ell-1 .
\]
The last inequality uses $d_{ij}-k_i\ell\le c_j+r_i-k_i\ell$. For $k_i>0$, replace row $i$ of $Av=b$ by the Horner recurrence
\[
 F_{i0}v+x^\ell z_{i1}=b_i,\qquad
 z_{iu}-F_{iu}v-x^\ell z_{i,u+1}=0\quad(1\le u\le k_i),
\]
where $z_{i,k_i+1}=0$. Keep rows with $k_i=0$ unchanged. Put the original equations and variables first and order the auxiliary equations and variables identically. The auxiliary block is unit upper triangular. Eliminating it recovers $A$ as the Schur complement, proving both matrix identities.

Since $\sum_i k_i\le W/\ell<n$, the order $m=n+\sum_i k_i$ is less than $2n$. The original columns have degrees at most $c_j+\ell-1$, and each auxiliary column has degree $\ell$. Therefore
\[
 \xi\le\sum_j c_j+n(\ell-1)+\ell\sum_i k_i\le 2W\le4D .
\]
The coefficient lists occupy at most $n^2+\sum_{ij}d_{ij}\le n^2+nW$ positions in the input and $m^2+m\xi$ after expansion. Sorting and copying thus fit the stated bound. Padding every entry to degree $d$ could instead require $n^2(d+1)$ slots even for $D=d$.
\end{proof}

\begin{proof}[Proof of the field bound \eqref{eq:polyfield}]
Pad $F$ with an identity block to obtain $\widehat F$ of power-of-two order $M<4n$. This leaves $\xi$ unchanged. Let $\alpha$ be the vector of column degrees of $\widehat F$. The $\alpha$-shifted degree of a vector $v$ is $\max_j(\alpha_j+\deg v_j)$, an upper bound on $\deg(\widehat Fv)$.

The factorization of Zhou, Labahn and Storjohann \cite[Theorem~8]{ZLS} gives
\[
 \widehat F^{-1}=V\operatorname{diag}(\beta_1,\ldots,\beta_M)^{-1}.
\]
Here $V$ is a product of structured polynomial matrices. Apply the shifted product and kernel basis bounds of \cite[Theorems~2.1 and~2.5]{LNZ} to the recurrence in \cite[Theorem~8]{ZLS}. Each node of order $u$ has shift sum at most $\xi$ and costs $\so(u^\omega(1+\xi/u))$. A zero shift requires only constant matrices. Summing over the $M/u$ nodes at each width and then over all widths gives $\so(M^\omega+M^{\omega-1}\xi)$.

To expand $V$, consider a level of width $u=M/2^i\ge2$. Each of its $M/u$ blocks requires two products of dimensions $M\times u$ by $u\times(u/2)$. The shift bounding the left column degrees has sum at most $\xi$, as do the shifted column degrees of the right factor \cite[Lemmas~10 and~11]{ZLS}. Splitting the left factor into $M/u$ groups of $u$ rows preserves both bounds. This gives $2(M/u)^2$ products, so \cite[Theorem~2.1]{LNZ} bounds the level cost by
\[
 \so\!\left((M/u)^2u^\omega(1+\xi/u)\right)
 =\so\!\left(M^2u^{\omega-2}+M^2\xi u^{\omega-3}\right)
 =\so(M^\omega+M^2\xi).
\]
The last step uses $1\le u\le M$ and $2<\omega\le3$. Summing over $O(\log M)$ levels preserves this bound.

Each column $V_{*,j}$ has $\alpha$-shifted degree at most $\xi$ \cite[Lemmas~6 and~10]{ZLS}. Hence its ordinary degree is at most $\xi$, and $\widehat FV_{*,j}=\beta_j e_j$ gives the same bound for $\deg\beta_j$. Compute $\det\widehat F=\Delta$ in $\so(M^\omega(1+\xi/M))$ operations \cite[Theorem~1.1]{LNZ}. Exact polynomial division now gives the columns $\Delta V_{*,j}/\beta_j$ of $\adj\widehat F$ in $\so(M^2(1+\xi))$ operations in total. The leading $n\times n$ block is $N$. The result follows from $M<4n$ and $\xi\le4D$.
\end{proof}

\subsection{One integer inversion suffices}\label{sec:bitpoly}

The reduction uses two radices for different purposes. The evaluation radix $B$ separates the coefficients of every minor, allowing recovery from a single evaluation. The splitting radix $T$ bounds the bit length of each integer passed to the inversion algorithm, so one high-degree column cannot set the precision for the entire matrix.

For $f\in\Z[x]$, write $\|f\|_1$ for the sum of the absolute values of its coefficients. Set $b=2+nh$ and $B=2^b$. For every minor $f$ of $A$ of order $k$, the determinant expansion and submultiplicativity of $\|\cdot\|_1$ give
\begin{equation}\label{eq:radix}
 \|f\|_1\le k!((d+1)H)^k\le 2^{nh}< B/2 .
\end{equation}
Thus the centered base-$B$ digits of $f(B)$ are exactly the coefficients of $f$. In particular, $\Delta(B)\ne0$ because $\Delta$ has at least one nonzero coefficient.

\medskip\hrule\medskip
\noindent\textbf{Algorithm 6. Polynomial inversion by integer evaluation}\\
\textbf{Input.} A nonsingular matrix $A\in\Z[x]^{n\times n}$ of order $n\ge2$.\\
\textbf{Output.} All coefficients of $(\adj A,\det A)$.
\begin{enumerate}\setlength{\itemsep}{3pt}\setlength{\parskip}{0pt}
\item \textbf{Evaluate.} Construct $F$ and $W$ by Lemma~\ref{lem:horner} and put $E=F(B)$. For $s_j=\deg F_{*,j}$ set
\[
 w_j=h+bs_j,\qquad
 t=\left\lceil\frac{\sum_jw_j}{m}\right\rceil,\qquad
 T=2^t,\qquad a_j=\lceil w_j/t\rceil .
\]
\item \textbf{Split columns.} Write $E_{*,j}=\sum_{u=0}^{a_j-1}T^u E_{ju}$, assigning each base-$T$ digit the sign of its entry \cite[Section~4]{BLS}. Use $E_{ju}$ as the column for $y_{ju}$. Order the $y_{j0}$ first by increasing $j$, then the auxiliary variables lexicographically by $(j,u)$ for $u\ge1$. Append the equations $y_{ju}-Ty_{j,u-1}=0$ in this same auxiliary order. Call the resulting matrix $G$.
\item \textbf{Invert and rescale.} Apply Theorem~\ref{thm:main} to $G$ to obtain the least denominator $s$ of $G^{-1}$, the matrix $C=sG^{-1}$ and the signed determinant $\delta=\det G$. Set $R=(\delta/s)C_{1:n,1:n}$.
\item \textbf{Decode.} For each entry of $R$ and for $\delta$, add $(B/2)\sum_{i=0}^W B^i$, split the result into $W+1$ blocks of $b$ bits, and subtract $B/2$ from each block. Return these signed coefficients in increasing order of degree.
\end{enumerate}
\hrule\medskip

\begin{proof}[Proof of \eqref{eq:polybits}]
Each entry in column $j$ of $E$ has magnitude less than $2HB^{s_j}\le2^{w_j}$, so $a_j$ digits suffice. Ordering the auxiliary rows and columns identically gives a unit lower triangular block. Eliminating it substitutes $y_{ju}=T^u y_{j0}$ and recovers $E$ without changing the determinant sign. Combining the two Schur complements gives
\[
 \det G=\Delta(B),\qquad (G^{-1})_{1:n,1:n}=A(B)^{-1},\qquad R=N(B).
\]
Hence $G$ is nonsingular, and Cramer's rule makes $\delta/s$ integral. Each output polynomial has degree at most $D\le W$. By \eqref{eq:radix} all coefficients lie strictly between $-B/2$ and $B/2$, so the offset in the decoding step moves every digit into $[0,B)$ without carries.

The order of $G$ satisfies $\sum_j a_j<m+\sum_jw_j/t\le 2m\le4n$, and $\mx G\le T$. Moreover,
\[
 \sum_jw_j=mh+b\xi=O(n(1+D)h),\qquad t=O((1+D)h).
\]
Thus the single call to Theorem~\ref{thm:main} costs $\so(n^3(1+D)h)$ bit operations, deterministically or in expectation according to the algorithm chosen.

Hadamard's inequality bounds the lengths of $\delta$, $s$ and the entries of $C$ by $O(n(t+\log n))$ bits, so rescaling $n^2$ entries fits the inversion bound. Evaluation and packing use direct bit blocks or balanced shifts and additions. Splitting columns and decoding require only block extraction and sign or offset adjustments. The total conversion cost is $\so(n^2(1+D)b)$, within \eqref{eq:polybits} since $b=O(nh)$.
\end{proof}

\lead{Why the signed determinant is needed.}
For $A=\operatorname{diag}(x,x+2)$, we have $h=3$ and $B=256$. The diagonal polynomials are coprime over $\Q[x]$, yet their evaluations share a factor of two. In this example
\[
 A(B)^{-1}=\frac{\operatorname{diag}(129,128)}{33024},\qquad \Delta(B)=66048 .
\]
The reduced inverse loses this common factor. Multiplying its numerator by $\Delta(B)/33024=2$ restores $\operatorname{diag}(258,256)$, whose centered digits give the polynomial adjugate $\operatorname{diag}(x+2,x)$.

\subsection{Modular reconstruction and output size}\label{sec:polyout}

\lead{An independent deterministic bound.}
Applying the field algorithm modulo several primes gives a second route to the integer coefficients. Its cost is
\begin{equation}\label{eq:polycrt}
 \so\!\left((n^{\omega+1}+n^3D)h\right)\quad\text{bit operations},
\end{equation}
for a uniform multiplication exponent $\omega$ over all prime fields outside a fixed finite set.

Use the first $2b+1$ eligible primes, with $b$ as in \eqref{eq:radix}. For each $p$, compute a shifted kernel basis of the entire matrix $F\bmod p$ using the original column degrees as upper bounds \cite[Theorem~2.5]{LNZ}. If $\xi=0$, use ordinary elimination. Discard $p$ exactly when the kernel over $\mathbb F_p(x)$ is nontrivial. Every discarded prime divides any fixed nonzero coefficient of $\det F=\Delta$. Fewer than $b$ primes do so, and the retained product therefore exceeds $2^b$.

For each retained prime compute $(N,\Delta)$ by \eqref{eq:polyfield}. Reduction preserves minors and cannot increase $D$. Pad the coefficient lists through the original $W$ to allow for degree drops. Centered Chinese remaindering then recovers all coefficients by \eqref{eq:radix}.

Each prime has $O(\log(2b))$ bits. Including the kernel tests, field computations cost $\so(b(n^\omega+n^2D))$ bit operations. Sieving, reduction and reconstruction by product and remainder trees cost $\so(n^2(1+D)b)$. This proves \eqref{eq:polycrt} independently of the integer inversion algorithm.

Up to polylogarithmic factors, the ratio of \eqref{eq:polycrt} to \eqref{eq:polybits} is $(n^{\omega-2}+D)/(1+D)$. The bounds thus agree within these factors when $D\ge n^{\omega-2}$. For smaller $D$, including $D=0$, the single integer inversion avoids the $n^{\omega+1}h$ term.

\newpage
\begin{theorem}[Size of the explicit coefficient lists]\label{thm:polyout}
Let $n\ge3$, $H\ge1$ and $0\le d\le D\le nd$ be integers. Among nonsingular matrices over $\Z[x]$ of order $n$ with entry degrees at most $d$, generic determinant bound at most $D$, and coefficient magnitudes at most $H$, the maximum binary length of $(N,\Delta)$ is
\[
 \Theta\!\left(n^3(1+D)\log(n(d+1)H)\right).
\]
The lower bound holds even for $\Delta=1$.
\end{theorem}

\begin{proof}
By \eqref{eq:radix}, every minor has at most $D+1$ coefficients of $O(nh)$ bits each. For the lower bound, we extend the construction of Theorem~\ref{thm:lower} so that many large entries also have many large coefficients.

\emph{The construction.}
Suppose $n\ge16$. As in Theorem~\ref{thm:lower}, take the largest power of two $m\le n/2$, a sign matrix $Q$ with $Q\tr Q=mI_m$, and the shift $J$ with ones on the first superdiagonal. Set $q=m/2$ and $L=\min(D,qd)$. Distribute $L$ as evenly as possible among the $q$ nonnegative integers $e_i$ with $m/4\le i<3m/4$. Set all other $e_i$ to zero. Write $p_e=1+x+\cdots+x^e$ and $P=\operatorname{diag}(p_{e_i})$. Define
\[
 A_*=\begin{pmatrix}I_m&HQ\\ HPJQ\tr&I_m\end{pmatrix}\oplus I_{n-2m}.
\]
Every $e_i$ is at most $d$, the row degrees sum to at most $L\le D$, and all coefficients have magnitude at most $H$. The Schur complement $S=I_m-mH^2PJ$ is unit upper triangular. Hence $\det A_*=1$, and the second diagonal block of $A_*^{-1}$ has entries
\[
 (S^{-1})_{ij}=(mH^2)^{j-i}\prod_{u=i}^{j-1}p_{e_u}\qquad(i<j).
\]

\emph{Counting coefficients.}
For $i\le m/4$ and $j\ge3m/4$, the product contains all $q$ designated factors. Every degree from $0$ to $L$ has a positive coefficient. Since $q>n/8$ and $D\le nd$, we have $L\ge D/8$. Thus $\Theta(n^2)$ entries each contain $\Theta(1+D)$ coefficients of $\Omega(n\log(nH))$ bits. If $L<q$, then $d\le D<q$, and the factor $\log(d+1)$ is absorbed by $\log n$.

\emph{The extra bits for large $d$.}
Assume $L\ge q$ and put $a=\lfloor L/q\rfloor$, $r=\lfloor q/4\rfloor$. Each designated $e_i$ is at least $a$. For every integer $v$ with $ra\le v\le(q-r)a$,
\[
 [x^v]\prod_{u=m/4}^{3m/4-1}p_{e_u}\ge(a+1)^r .
\]
Indeed, choose the first $r$ exponents freely from $\{0,\ldots,a\}$. The remaining sum lies in $[0,(q-r)a]$, so the other $q-r$ exponents can realize it. The interval contains $\Omega(L+1)$ choices of $v$. Since $r=\Theta(n)$ and $d\le L<q(a+1)$, each corresponding coefficient of $(S^{-1})_{ij}$ has bit length at least
\[
 \Omega\!\left(n\log(nH)+n\log(a+1)\right)
 =\Omega\!\left(n\log(n(d+1)H)\right).
\]
Summing over the chosen entries and degrees gives the stated lower bound.

\emph{Small dimensions.}
For $3\le n<16$, insert $-Hp_{\lfloor d/2\rfloor}$ and $-Hp_{\lceil d/2\rceil}$ in positions $(1,2)$ and $(2,3)$ of the identity. The generic determinant bound is $d$. The $(1,3)$ entry of the inverse is the product of these polynomials. A constant fraction of its $d+1$ coefficients have magnitude $\Omega(H^2(d+1))$. This suffices because $n$ is bounded and $D\le nd$.
\end{proof}

\lead{Storage and arithmetic over a field.}
To separate storage from arithmetic, take $d=D$ and put $-p_D$ in the middle position of the superdiagonal of a unit upper bidiagonal matrix, with $-1$ in its other superdiagonal positions. Each inverse entry spanning the middle equals $p_D$. The coefficient lists thus require $\Omega(n^2(1+D))$ field elements, although copying coefficients costs no arithmetic. At degree zero, inversion includes matrix multiplication since
\[
 \left(\begin{smallmatrix}I&-X&0\\0&I&-Y\\0&0&I\end{smallmatrix}\right)^{-1}
 =\left(\begin{smallmatrix}I&X&XY\\0&I&Y\\0&0&I\end{smallmatrix}\right).
\]

\newpage
\subsection{Exact computational checks}\label{sec:checks}
The following tests exercise the reconstruction steps, including retries and exchanges. For the combined tests we formed $D_k$ explicitly and used dense products. The bit bounds rely on implicit lifting, \eqref{eq:mass} and the precision and pivot bounds of Lemma~\ref{lem:realstable}.

\lead{Fractional parts.}
We tested $7{,}536$ ternary matrices of order three with odd determinant, all $58{,}482$ matrices of order two modulo $6$, $9$ or $15$ interpreted as fractional matrices, and ten further examples. We lowered the cutoff to trigger removals on small inputs. Enumeration confirmed the image orders and all $102{,}431$ removals on $66{,}028$ inputs.

We also tested Lemma~\ref{lem:remove} at its stated cutoff on $U=2I-J$, where $J$ is the upper shift of order $1{,}024$. For $p=3$, $h=13$ and $T=416$, column $417$ has order $2^{417}$. The row query has order $2^{1024}>(2^{417})^2$, forcing a new column combination. We used $[Y]=X^{-k}[U^{-1}]$ with the scalar inverse taken modulo $2^{1024}$. The formula $(U^{-1})_{ij}=2^{-(j-i+1)}$ for $i\le j$ and zero otherwise let us verify that one subsequent removal annihilated all $1{,}048{,}576$ entries.

\lead{Integer parts.}
Exact rational elimination supplied the fractional parts for $84$ nonsingular inputs. Across $194$ stage boundaries, all $9{,}024$ entries had absolute error below $1/4$ before correction and were exact afterwards. Two inputs required exchanges. With Algorithm~2 supplying the fractional parts, $22$ inputs of orders two to six gave the correct inverse and signed determinant over $56$ stages. In three further tests we started with the single bad prime $3$ to force the border construction of Lemma~\ref{lem:prime}.

\lead{Random borders and triangular solves.}
We tested nested borders on $117$ exact inverses and $455$ certified levels, as well as rejection cases. The triangular tests covered $79$ instances and $1{,}076$ block updates. The modular step corrected $6{,}375$ entries.
\lead{Matrix equations.}
For each of the $496$ nonsingular matrices in $\{-2,-1,0,1,2\}^{2\times2}$, we tested five right-hand sides of up to $257$ bits per entry in both orientations. All $4{,}960$ solutions satisfied their equations. A further $96$ equations of orders two to five used up to $16{,}385$ bits per entry and up to nine nontrivial lifting levels. We checked digit recombination against direct multiplication, solved the residual systems exactly and verified the solutions by substitution.

\lead{Rank, adjugates and pseudoinverses.}
On all $19{,}683$ ternary matrices of order three, modular rank updates agreed with exact minor quotients. The counts at ranks zero to three were $1$, $338$, $7{,}536$ and $11{,}808$. Three further inputs forced pivots at multiple precision levels. For each nonzero ternary input we formed $G$ as in Corollary~\ref{cor:pinv}. With $N=R\tr\adj(G)L\tr$ and $d=\det G$, we verified
\[
 ANA=dA,\qquad NAN=dN,\qquad (AN)\tr=AN,\qquad (NA)\tr=NA .
\]
At rank two we also verified that $\adj(E)$ has bottom-right entry zero and that $\det(E)\adj(A)=-\widehat Y\widehat Z$, where $\widehat Y,\widehat Z$ are its off-diagonal blocks.

\lead{Polynomial matrices.}
Decoding agreed with cofactor expansion on all $6{,}561$ matrices of order two with entries $a+bx$, $a,b\in\{-1,0,1\}$, including $6{,}048$ nonsingular cases. Eight matrices of order three and one of order six with uneven degrees brought the total to $6{,}570$. For singular inputs we compared minors directly.

\subsection{Conclusion and open questions}
Fractional inversion alone yields the Hermite and Smith forms. For full inversion, the uniform algorithms bound the number of directions needing high precision. Theorem~\ref{thm:height} instead bounds the sum of the inner dimensions weighted by entry length. At heights $\BA=O(n^\beta h)$ this attains the output exponent up to arbitrary slack for $1/2\le\beta\le1$. For $0<\beta<1/2$, can one attain $\so_\eps(n^{\rho(1)+\eps}h+n^{2+\eps}\BA)$?

Can one solve $AX=B$ and $XA=B$ in $\so(n^3\log(n\mx A)+n^2\log(1+\mx B))$ bit operations? Section~\ref{sec:systems} shows that this is equivalent to multiplying $n\times n$ and $n\times n^2$ binary matrices over $\Z$ in $\so(n^3)$ bit operations.

\clearpage

\appendix
\section{Deterministic bounds via full-precision lifting}\label{app:prior}
We derive the two bounds marked $\dagger$ in Table~\ref{tab:prior}. The computation has three steps. First solve $AX=I_n$ at sufficient precision for rational reconstruction. Then recover the Smith factors and a reduced Smith massager from the fractional inverse. Finally convert the massager to the row Hermite form. The first step costs $\so_\varepsilon(n^{25/8+\varepsilon}h)$ bit operations and the remaining steps together cost $\so(n^3h)$. This derivation uses neither Theorem~\ref{cor:frac} nor Lemma~\ref{lem:order}.

Throughout, $A\in\Z^{n\times n}$ is nonsingular, $n\ge2$, $H=\mx A$, $h=h(A)$ and $\varepsilon>0$ is fixed.

\subsection{The exponent in the linear system solver}\label{app:exponent}
As in Theorem~\ref{thm:height}, let $\rho(t)=\omega_{\Q}(1,1,t)$ denote the exponent of multiplying an $n\times n$ matrix by an $n\times n^t$ matrix over $\Q$. For an integer matrix of order $a$ and height $h$, with $b$ right-hand sides of entry length $O(ah)$, Klein and Reuter \cite[Lemma~5]{KR} give the bound
\[
 \so_\varepsilon\!\left(\max\{b,a^k\}\,a^{\rho(k+1)-k+\varepsilon}h\right)
 \qquad(k>0).
\]
For $AX=I_n$ the right-hand sides have constant entry length. Taking $a=b=n$ and $k=1$ gives $n\cdot n^{\rho(2)-1+\varepsilon}=n^{\rho(2)+\varepsilon}$. By symmetry of the matrix multiplication tensor and \cite[Corollary~4.17]{AVZ},
\[
 \rho(2)=\omega_{\Q}(1,2,1)\le 1+2+\frac{1}{4\cdot2}=\frac{25}{8}.
\]
For any fixed $\varepsilon>0$, choose a fixed rational bilinear scheme within this exponent slack. Clearing its fixed denominators at each level of the recursion adds $O_\varepsilon(\log n)$ bits in total, as in Section~\ref{sec:frac}. Thus an $n\times O(n)$ by $O(n)\times O(n^2)$ product on $O(h)$-bit entries costs $\so_\varepsilon(n^{25/8+\varepsilon}h)$ bit operations.

\subsection{Counting the digit columns}\label{app:digits}
We check the two products in \cite[Algorithm~3]{KR} because the first display on page~22 of the cited arXiv version charges the long entry length twice. Expanding an $O(ah)$-bit entry produces $O(a)$ digits of $O(h)$ bits each. With $b'=\max\{b,\lceil a^k\rceil\}$ columns after padding, \cite[Corollary~8]{KR} gives, up to exponent slack,
\[
 \so\!\left(\max\{b'a,a^{k+1}\}a^{\rho(k+1)-(k+1)}h\right)
 =\so\!\left(\max\{b,a^k\}a^{\rho(k+1)-k}h\right).
\]
The number of columns already accounts for the expansion, so the final factor is $h$.

\lead{Lifting.}
The deterministic preprocessing of \cite[Theorems~18 and~21]{BL19}
computes a reduced $2$-massager $(P,S_2,Q)$ and $U=APQS_2^{-1}$
in $\so(n^\omega h)$ bit operations. Here $P$ is a permutation matrix,
$S_2$ is the $2$-Smith form of $A$, $Q$ is unit upper triangular,
$\det U$ is odd and $\mx U\le nH$. Put $e=\log (S_2)_{nn}$.
We evaluate the modular formula of \cite[Algorithm~3]{KR} at the
precision $d=2nh+2$ required below.

To ensure a lifting radix of $\Theta(h)$ bits even when $\mx U\ll H$,
apply \cite[Figure~1 and Lemma~6]{BL19} to
$\widehat U=\operatorname{diag}(U,2H+1)$. Its determinant is odd and
$2H+1\le\mx{\widehat U}\le\max\{nH,2H+1\}$. For the prescribed
power-of-two radix $X$, take the least $k\ge1$ such that
$(2^{k+1}-1)\log X\ge d$. This meets the positive-index requirement of \cite[Figure~1]{BL19} even when $\log X\ge d$, and $k=O(\log n)$.
Evaluate the resulting formula modulo $2^d$ on the first $n$ coordinate
columns and retain their first $n$ rows to obtain $Y=U^{-1}\bmod 2^d$.
Each of the $O(\log n)$ products pairs a matrix of $O(h)$-bit entries
with one of $O(nh)$-bit entries. Transpose if necessary to put the latter
on the right. Expanding in base $2^h$ gives $O(n)$ digit columns per
column and $O(n^2)$ in total. Each product therefore has the rectangular
bit bound above. Balanced recombination costs $\so(n^3h)$ per product.

The same padding applies to steps~2 and~7 in the proof of \cite[Theorem~19]{BL19}.
For each nonempty solve, pad the coefficient block $C_0$ of order $s$ to
$\operatorname{diag}(C_0,I_{n-s},2H+1)$ and append zero rows to the right-hand side.
The first $s$ solution rows are unchanged. The padded matrix has odd determinant
and height $\Theta(h)$. With $r<n$ columns completed, there are at most $n-r$
right-hand sides, each at precision $\lceil 2n/(n-r)\rceil\log X_0$ bits for the
preprocessing radix $X_0$. Since $\log X_0=\Theta(h)$, the total precision
is at most $3n\log X_0=O(nh)$, as required by \cite[Corollary~7]{BL19}.

\newpage
\lead{Final product.}
Put $Z=(2^eS_2^{-1})Y\bmod 2^d$. Then $PQZ\equiv 2^e A^{-1}\pmod{2^d}$. Let $B=2^L$ be the least power of two at least $\sqrt n H$, so $L=\Theta(h)$. Write $Q_{*,j}=\sum_{r=0}^{\ell_j-1}C_{j,r}B^r$ with digit columns $C_{j,r}$, using signed digits if necessary. By \cite[Lemma~17]{BL19}, $\sum_j\ell_j\le2n$. Write $Z_{jk}=\sum_{t=0}^{p-1}z_{jk,t}B^t$, where $p=\lceil d/L\rceil=O(n)$. With negative-index digits set to zero, form
\[
 C=[C_{j,r}]_{j,r},\qquad V_{(j,r),(k,t)}=z_{jk,t-r},\qquad
 (QZ)_{*,k}\equiv\sum_{t=0}^{p-1}(CV)_{*,(k,t)}B^t\pmod{2^d}.
\]
The formula follows by collecting terms of degree $t$ in the radix expansion. Terms of degree at least $p$ vanish because $2^d\mid B^p$. The product in \cite[Eq.~(5)]{KR} therefore has inner dimension at most $2n$ and width $np=n\lceil d/L\rceil$. Packing the inputs and recombining the output by balanced shifts and additions costs $\so(n^3h)$ bit operations.

\subsection{From the modular solution to the Smith factors}\label{app:recovery}
\lead{Rational reconstruction.}
Let $S=\operatorname{diag}(d_1,\ldots,d_n)$ be the Smith form of $A$, with $d_j\mid d_{j+1}$. By Smith equivalence, $d_n$ is the least common denominator of $A^{-1}$. At precision $d=2nh+2$, Klein and Reuter's algorithm \cite[Algorithm~3]{KR} returns $e$ and $2^eA^{-1}\bmod 2^d$. By \cite[Figure~8 and Theorem~22]{BL19}, $e=\nu_2(d_n)$. Every \emph{reduced} denominator of $2^eA^{-1}$ divides the odd integer $d_n/2^e$, so each is invertible modulo $2^d$.

For the size bound, put $\Delta=|\det A|$. Cramer's rule gives $2^e\mid d_n\mid\Delta$ and
\[
 2^e A^{-1}=\frac{\operatorname{sgn}(\det A)\,\adj A}{\Delta/2^e}.
\]
We use $\Delta/2^e$ only to bound entry sizes. This common denominator may be even. For example, if $A=2I_2$, then $\Delta/2^e=2$ although $2^eA^{-1}=I_2$. By Hadamard's inequality, the reduced numerators and denominators have magnitude at most $2^{nh}$. Since $2^d>2(2^{nh})^2$, the criterion in Section~\ref{sec:frac} recovers each entry uniquely in $\so(nh)$ bit operations without prior knowledge of $d_n$ or $\Delta$. Dividing by $2^e$ and reducing modulo one takes the same time per entry.

\lead{Common denominator.}
Taking fractional parts preserves the reduced denominators. Their least common multiple $s$ therefore equals $d_n$. Each intermediate lcm divides $\Delta$ and has $O(nh)$ bits. Computing $s$ and $F=s[A^{-1}]$ with $0\le F_{ij}<s$ costs $\so(n^3h)$ bit operations, including the cost of reading the full inverse even when $\Delta=1$.

If $s=1$, then $A$ is unimodular and both normal forms are $I_n$. Otherwise we recover the Smith factors using only $s$ and $F$.

\lead{Deterministic pivots.}
Apply Storjohann's outer product adjoint algorithm \cite[Recipe~3.16]{S} to $B_1=F$ and $m_1=s$. The implementation in \cite[Algorithm~5.1]{S} uses a random projection to access an implicit matrix. We have the full residual $B_i$ modulo $m_i$ at each step, so we can apply the deterministic pivot algorithm of \cite[Lemma~5.5]{S} directly to all $n$ columns.

For $i=1,\ldots,n$, put $g_i=\gcd(m_i,\text{entries of }B_i)$. If $g_i=m_i$, then $[B_i/m_i]=0$ and we stop. Otherwise the cited lemma gives an integer row $x$ and column $y$ with $xB_i y\equiv g_i\pmod{m_i}$. Equivalently, for $C_i=B_i/g_i$ and $m_{i+1}=m_i/g_i$, choose a column combination $C_i y$ primitive modulo $m_{i+1}$ by modular column operations \cite[Section~4.1]{Stab97} and scalar stabilization \cite[Corollary~1.2]{Stab00}, then find $x$ by extended gcd. For $j=n-i+1$, save
\[
 d_j=m_{i+1},\qquad v_j=C_i y\bmod d_j,\qquad u_j=xC_i\bmod d_j,
 \qquad B_{i+1}=(C_i-v_j u_j)\bmod d_j .
\]
All divisions are exact, and changing representatives modulo $m_i$ changes $C_i$ only by multiples of $d_j$. In particular,
\[
 [B_i/m_i]=[v_j u_j/d_j]+[B_{i+1}/m_{i+1}].
\]

\newpage
\lead{Invariant factors and cost.}
Since $xv_j\equiv1\pmod{d_j}$, the class $[v_j/d_j]$ has order $d_j$. It belongs to the old column image because $[v_j/d_j]=[B_i y/m_i]$. The residual identity therefore expresses the old image as the sum of the new image and $\langle[v_j/d_j]\rangle$. The sum is direct because $x$ kills the new image and is injective on the cyclic summand. The successive orders decrease by divisibility, and the residual group order strictly decreases. Since $\im[A^{-1}]\cong\Z^n/A\Z^n$, uniqueness of invariant factors gives at most $n$ nontrivial orders, in reverse Smith order. For the remaining indices take $d_j=1$ and $v_j=u_j^{\mathsf T}=0$.

Each iteration costs $\so(n^2\log(2m_i))$ bit operations, including both matrix--vector products, the outer product and all reductions. The list of moduli consists of $d_n$ followed by a prefix of $d_n,d_{n-1},\ldots,d_1$. We stop at the first zero residual or after $n$ successful pivots. With $D=n+\log\Delta$, this gives
\[
 \sum_i\log(2m_i)\le n+\log d_n+\sum_{j=1}^n\log d_j=O(D),
 \qquad \so(n^2D)\subseteq\so(n^3h).
\]
This accounts for at most $n$ iterations, including any final zero test. The diagonal of $S$ gives the Smith form.

\subsection{From the Smith factors and generators to the Hermite form}\label{app:priorhnf}
Let $M$ have columns $v_j$ and $R$ have rows $u_j$, in increasing order of $j$. Summing the residual identities gives the outer product adjoint \cite[Definition~3.3]{S}
\[
 [A^{-1}]=[MS^{-1}R].
\]
To use the Hermite form algorithm of Birmpilis, Labahn and Storjohann \cite{BLSH}, we must verify both massager congruences in their Definition~9. Recall that $X\equiv0\pmod S$ means $XS^{-1}$ is integral.

\lead{The column congruence.}
For a rational matrix $T$ let $\mathcal C(T)=\{[Tz]:z\in\Z^n\}$ and $\mathcal R(T)=\{[z^{\mathsf T}T]:z\in\Z^n\}$. The formula above gives
\[
 \mathcal C(A^{-1})\subseteq\mathcal C(MS^{-1}),\qquad
 |\mathcal C(A^{-1})|=\Delta,\qquad
 |\mathcal C(MS^{-1})|\le\prod_{j=1}^n d_j=\Delta .
\]
The last inequality holds because the coefficient of column $j$ can be reduced modulo $d_j$. Thus the two column images coincide. Since $A$ kills $\mathcal C(A^{-1})$ modulo one, $AMS^{-1}$ is integral and $AM\equiv0\pmod S$.

\lead{The left inverse modulo $S$.}
Similarly $\mathcal R(A^{-1})\subseteq\mathcal R(S^{-1}R)$. The first group has order $\Delta$ by applying the column argument to $A^{\mathsf T}$. The second is the image of the homomorphism
\[
 \psi:\bigoplus_{j=1}^n\Z/d_j\Z\longrightarrow(\Q/\Z)^{1\times n},
 \qquad z\longmapsto[zS^{-1}R],
\]
where $z$ is a row vector. Its domain has order $\Delta$, so the row images coincide and $\psi$ is injective. Expressing each row of $[S^{-1}R]$ as an integer combination of rows of $[A^{-1}]$ gives an integer matrix $W$ such that
\[
 [S^{-1}R]=[WA^{-1}]=[WMS^{-1}R].
\]
Every row of $WM-I_n$ therefore maps to zero under $\psi$. Injectivity yields $WM\equiv I_n\pmod S$. Each $v_j$ is already reduced modulo $d_j$, so $M$ is a reduced Smith massager. We need only the existence of $W$ and never construct it.

\newpage
\lead{Deterministic conversion.}
Only phase~(i) of \cite[Theorem~48]{BLSH} uses randomness
\cite[Section~13]{BLSH}. We have already obtained its output $(S,M)$ deterministically.
We make the remaining steps explicit, writing $s=d_n$ and
$V=\bigoplus_k\Z/d_k\Z$. An active column is stored as a vector $u\in V$ and represents the class $[MS^{-1}u]$. Initially the $n$ active columns are the standard
generators of $V$.

\emph{Phase (ii). Computing the Howell generators.}
Process coordinates $j=n,\ldots,1$. Let $r_\ell$ be the residues in
\cite[Eq.~(39)]{BLSH}, so the $j$th coordinate of the image of
$u_\ell$ is $[r_\ell/s]$. Set
$t_j=\gcd(s,r_1,\ldots,r_n)$, $b_j=s/t_j$ and $a_\ell=r_\ell/t_j$.
If $b_j=1$, save $w_j=0$ and keep every active column. In the fixed
array of \cite[Section~9]{BLSH} this can be done by swapping the
outgoing column with the fresh zero slot before shifting the active
window.\footnote{The shortcut following (19) in \cite{BLSH} needs
this qualification. Even when $b_j=1$, the coefficient $b_j$ in
(19) copies the outgoing column into the new slot. For example, take $A=\operatorname{diag}(2,1)$, $S=\operatorname{diag}(1,2)$ and $M=[\,0\ \ e_1\,]$. The last coordinate vanishes, but shifting without the copy would discard the only nonzero generator.}

For $b_j>1$, the replacement in \cite[Eq.~(17)]{BLSH} needs
$\sum_\ell c_\ell a_\ell\equiv1\pmod{b_j}$ with $\gcd(c_n,s)=1$.
Put $g=\gcd(b_j,a_1,\ldots,a_{n-1})$. If $g=1$, take $c_n=1$.
Otherwise $\gcd(a_n,g)=1$. Compute $J=\gcd(s,g^{\lceil\log s\rceil})$
by modular powering. This is the full part of $s$ supported on
primes dividing $g$. Lift $\lambda=a_n^{-1}\bmod g$ to $c_n$ by
requiring $c_n\equiv\lambda\pmod J$ and $c_n\equiv1\pmod{s/J}$.
The moduli are coprime, $g\mid J$ and $c_n$ is a unit modulo $s$.
It remains to express $1-c_na_n$ as a combination of the first $n-1$ entries modulo $b_j$. For $g_0=b_j$, record the extended gcd steps
\[
 g_i=\gcd(g_{i-1},a_i)=\alpha_i g_{i-1}+\beta_i a_i,\qquad 1\le i<n .
\]
Since $g_{n-1}=g\mid 1-c_na_n$, start with $r=(1-c_na_n)/g$.
For $i=n-1,\ldots,1$, set $c_i=r\beta_i\bmod b_j$ and then $r\gets r\alpha_i\bmod b_j$. The remaining term is a multiple of $g_0=b_j$. This computes all coefficients in $\so(n\log(2s))$ bit operations.

Save $w_j=\sum_\ell c_\ell u_\ell$. Replacing $u_n$ by $w_j$ is
invertible modulo $s$, and the $j$th coordinate of the new image is $[1/b_j]$.
The next active columns in \cite[Eq.~(19)]{BLSH} are
\[
 b_jw_j,\quad u_1-a_1w_j,\ldots,u_{n-1}-a_{n-1}w_j .
\]
Their images generate the kernel of the current coordinate map. Indeed, after subtracting the appropriate multiples of the displayed differences, any kernel element is a multiple of the image of $w_j$. Its coefficient must be divisible by $b_j$ because that image has $j$th coordinate $[1/b_j]$. Hence $\prod_j b_j=\Delta$,
and the images of the saved columns generate $\mathcal C(A^{-1})$.

\emph{Phase (iii). Computing the Hermite denominator.}
Use \cite[Theorems~35 and~48]{BLSH}, with Lemma~51 there in place of
the prime-dependent product. Start with $N=M$ and process $j=1,\ldots,n$.
For $i<j$, take $0\le r_i<s$ with
$[N_{i,:}S^{-1}w_j]=[r_i/s]$. The previous row operations annihilate
the earlier saved columns, which generate the subgroup supported on
the first $j-1$ coordinates. This subgroup contains
$[b_jMS^{-1}w_j]$, so $t_j\mid r_i$.
Set $H_{jj}=b_j$ and $H_{ij}=(-r_i/t_j)\bmod b_j$ for $i<j$.
Add $H_{ij}$ times row $j$ of $N$ to each row $i<j$ before scaling
row $j$ by $b_j$, reducing columnwise modulo $S$. Row $j$ was still
the original row of $M$, so this kills the new column while preserving
earlier zeros. These operations construct the upper triangular $H$ one column at a time. Thus $HA^{-1}$ is integral with determinant $\pm1$,
and the residues above each pivot give the row Hermite form.

\emph{Bit cost.}
For the operations in \cite[Lemmas~49--51]{BLSH}, a scalar times a
vector in $V$ costs $\so(D)$ by reducing the scalar successively
modulo $d_n,\ldots,d_1$. To query $[zS^{-1}u]$ with reduced operands,
start with $d_0=1$ and $f_0=0$ and compute
$f_k=((d_k/d_{k-1})f_{k-1}+z_ku_k)\bmod d_k$.
Then $[f_k/d_k]=[\sum_{\ell\le k}z_\ell u_\ell/d_\ell]$ and
the operand lengths sum to $O(D)$. Each iteration uses $O(n)$
such queries, vector operations and scalar operations on $O(D)$-bit
integers. With fast integer arithmetic this costs $\so(nD)$ per
iteration and $\so(n^2D)$ in total.

\lead{Total cost.}
Together the solver, rational reconstruction and recovery of both normal forms cost
\[
 \so_\varepsilon(n^{25/8+\varepsilon}h)+\so(n^3h)+\so(n^2D)
 =\so_\varepsilon(n^{25/8+\varepsilon}h).
\]
This establishes both marked bounds in Table~\ref{tab:prior}. Theorem~\ref{cor:frac} bypasses the full solve by computing the fractional inverse directly. Corollaries~\ref{cor:hermite} and~\ref{cor:smith} then give both normal forms in $\so(n^3h)$ bit operations.

\clearpage
\section{An adaptive comparison via modular lifting}\label{app:adaptive}
The full-precision calculation in Appendix~\ref{app:prior} gives $25/8$ even for a small inverse. For a fair comparison with Theorem~\ref{thm:height}, the precision in the earlier method must also be allowed to depend on the output. We derive the following bound from the lifting and digit techniques of \cite{BL19,KR}. Lemma~5 of \cite{KR} alone gives the full-precision estimate. The stopping rule and the determinant computation below are additional arguments. Thus $g$ is an upper bound derived here, with no assertion of optimality among possible adaptations.

\begin{appprop}\label{prop:adaptive}
Let $0\le\beta\le1$ be fixed and suppose $\BA=O(n^\beta h)$. There is a deterministic algorithm, independent of the Schur compression in Section~\ref{sec:height}, that computes $C,s,\det A$ and the reduced entries of $A^{-1}$ in
\[
 \so_\eps(n^{g(\beta)+\eps}h)\quad\text{bit operations},\qquad
 g(\beta)=2+\beta+\frac1{4(1+\beta)}
\]
for every fixed $\eps>0$. No height estimate is needed for the stopping test.
\end{appprop}

\subsection{Lifting an inverse with odd denominators}\label{app:odd}
Use the deterministic preprocessing of Appendix~\ref{app:digits}, including the padding there, at cost $\so_\eps(n^{\rho(1)+\eps}h)$. By \cite[Lemmas~13 and~17, Theorems~18 and~21]{BL19}, it gives a permutation $P$, a reduced unit upper triangular matrix $Q$ and
\[
 S_2=\diag(2^{e_1},\ldots,2^{e_n}),\qquad
 U=APQS_2^{-1}\in\Z^{n\times n},\quad
 2\nmid\det U,\quad \mx U\le n\mx A .
\]
The $e_i$ are the increasing $2$-adic valuations of the Smith factors. In particular $e=e_n=\nu_2(s)$ is known even though $s$ is unknown. The identity
\begin{equation}\label{eq:oddinverse}
 W=2^e A^{-1}=PQ(2^e S_2^{-1})U^{-1}
\end{equation}
shows that $W$ has odd denominators. Its least positive common denominator is $s/2^e$, since multiplying by $2^e$ removes precisely the $2$-part of the least denominator. Its common numerator is still $C$.

\lead{A lifting formula with short factors.}
Take a power $q_0=2^a>64n^2\max\{2^h,\mx U\}$ with $a=\Theta(h)$. Invert $U$ modulo $2$ and use Newton lifting and centering to obtain $X_0$ modulo $q_0$. Define $E_0=(I-UX_0)/q_0$. For $j\ge0$ put
\begin{equation}\label{eq:adaptlift}
 \begin{aligned}
 J_j&=\ctr_{q_0}(X_0 E_j^2),&q_{j+1}&=q_j^2q_0,\\
 E_{j+1}&=(E_j^2-UJ_j)/q_0,&
 X_{j+1}&=X_j(I+q_j E_j)+q_j^2J_j .
 \end{aligned}
\end{equation}
The division is exact since $UX_0\equiv I\bmod q_0$. If $I-UX_j=q_j E_j$, then
$I-UX_{j+1}=q_j^2(E_j^2-UJ_j)=q_{j+1}E_{j+1}$, proving the invariant. With $K=\mx U\ge1$ we have $\mx{E_0}\le1/q_0+nK/2$. Inductively, $\mx{E_j}\le2nK$ implies
\[
 \mx{E_{j+1}}\le n(2nK)^2/q_0+nK/2<2nK.
\]
Thus $E_j,J_j$ always have $O(h)$-bit entries. The choice of $a$ uses the original height even when $U$ is small, for instance when $A$ is a power of two times the identity.

\newpage
\subsection{Counting digits and certifying a trial}
Double $z$ starting at $\max\{4,h,e+1\}$. Stop the lift at the first $q_j\ge2^z$ and evaluate the $X_j$ recurrence modulo $2^z$, retaining the exact short factors. The depth is $O(\log n)$ for $z=O(nh)$ since $\log q_j=(2^{j+1}-1)a$. In~\eqref{eq:adaptlift} compute $X_jE_j$ before shifting by $q_j$. After transposition this is a short matrix times a long one. For radix $b=2^h$ and $d=\lceil z/h\rceil$, expanding the long entries gives an $n\times n$ by $n\times nd$ product on $O(h)$-bit entries. Recombination by shifts and additions costs $\so(n^2z)$ per level.

\lead{The last product.}
Put $Z=(2^eS_2^{-1})X_j\bmod 2^z$ by row shifts. Individual entries of $Q$ can be long, so the cost of $QZ$ needs a separate count. The off-diagonal entries in column $i$ of $Q$ are reduced modulo $2^{e_i}$, and its diagonal one is retained. Write its radix-$b$ digit columns as $Q_{i,u}$, $0\le u<l_i$, with $l_i=1+\lfloor e_i/h\rfloor$. Then
\[
 \sum_i l_i\le n+\frac{\log|\det A|}{h}\le 2n.
\]
Let $z_{ik,v}$ be digit $v$ of $Z_{ik}$ and set negative-index digits to zero. Form the two matrices
\[
 L=[Q_{i,u}]_{i,u},\qquad R_{(i,u),(k,t)}=z_{ik,t-u}\quad (0\le t<d).
\]
Collecting equal powers gives $(QZ)_{*,k}\equiv\sum_{t<d}(LR)_{*,(k,t)}b^t\bmod 2^z$. We need just one $n\times O(n)$ by $O(n)\times nd$ product. Recombine once, truncate and apply $P$. This computes~\eqref{eq:oddinverse} modulo $2^z$.

\lead{Reconstruction and stopping.}
Let $T=2^{\lfloor(z-2)/2\rfloor}$. Apply the rational reconstruction procedure of Section~\ref{sec:frac} to every entry, checking the residue, coprimality, numerator magnitude at most $T$ and positive odd denominator at most $T$. Uniqueness follows by cross multiplication since $2T^2<2^z$. Reject a failed reconstruction. Accumulate the least common multiple $D$ of the denominators, rejecting as soon as a merge exceeds $T$. This keeps even failed trials within $\so(n^2z)$ for reconstruction and conversion to a common numerator $C'$.

Set $s'=2^eD$ and accept only if $n\mx A\mx{C'}+s'<2^z$. Indeed $AC'\equiv s'I\bmod 2^z$ by~\eqref{eq:oddinverse}, so the test implies $AC'=s'I$. Thus $W=C'/D$ exactly, and reduced reconstruction gives $D=s/2^e$, $s'=s$ and $C'=C$. Conversely, once $T\ge\max\{\mx C,s/2^e\}$ and $2^z>n\mx A\mx C+s$, the true entries pass every test. This occurs at $z=O(\BA)$.

\lead{The exponent for inversion.}
Now $nd=O(n^{1+\beta})$. The rational scheme argument of Appendix~\ref{app:exponent}, rounding $1+\beta$ up within the slack if needed, and \cite[Corollary~4.17]{AVZ} give
\[
 \rho(1+\beta)\le 2+\beta+\frac{1}{4(1+\beta)}=g(\beta).
\]
This covers $\so(n^2\BA)$ for ancillary work and reduction to lowest terms. Splitting the same products into square ones instead gives $9/4+\beta$. Both bounds so far concern $C,s$ and the reduced inverse.

\newpage
\subsection{Recovering the determinant from an explicit inverse}\label{app:image}
The last Smith factor alone need not determine $|\det A|$. To include the determinant in Proposition~\ref{prop:adaptive} without using \cite{ZW}, we compute a finite image order. We use modular Smith form with invertible transformations over $\Z/q\Z$ for arbitrary $q\ge2$. For square matrices of order $u$ its deterministic cost is $\so_\eps(u^{\rho(1)+\eps}\lceil\log q\rceil)$ by \cite[Theorem~1.5, Lemma~7.14 and Corollary~7.15]{Stab00}. Rectangular matrices of comparable dimensions can be padded. Inverses of invertible transforms can be computed at the same cost by diagonalizing and inverting the resulting units.

Start with $q=s$, $F=C\bmod q$ and $G=\im(F\bmod q)$. Multiplication by $s$ identifies $(A^{-1}\Z^n+\Z^n)/\Z^n$ with $G$, and multiplication by $A$ identifies that quotient with $\Z^n/A\Z^n$. Hence $|G|=|\det A|$. Return order one for $q=1$. Otherwise write $L=\lceil\log q\rceil$ and $\lambda=nh$. At every step $F$ has $n$ rows, say $m$ columns, and $\log|G|\le\lambda$. When $L\le4h$, a direct modular Smith computation suffices. Each diagonal entry $a$ contributes $q/\gcd(q,a)$, including one for a zero.

\lead{Reducing the length of the modulus.}
For $L>4h$ list the cyclic orders of $G$ in descending divisibility order $a_{i+1}\mid a_i$, padded with ones. Set
\[
 r=\lceil2\lambda/L\rceil,\qquad \delta=a_{r+1}.
\]
Since $\delta^{r+1}\le |G|$, we have $\log\delta\le L/2$. The next subsection computes $\delta$ and matrices over $R=\Z/q\Z$ satisfying
\begin{equation}\label{eq:imagerep}
 \delta F=JH,\qquad \delta FX=J,\qquad
 \ker J=D R^k,\qquad D=\diag(d_1,\ldots,d_k).
\end{equation}
Here $J$ is $n\times k$, $H$ is $k\times m$, $X$ is $m\times k$ and the $d_i>1$ are the nontrivial orders of $\delta G$. In particular $k\le r$.

Form $Y=FX$ first and set $W=[F-YH,\ YD]\bmod q$. Equation~\eqref{eq:imagerep} gives $\delta W=0$. Its columns therefore belong to $G[\delta]=\{x\in G:\delta x=0\}$. Conversely, $\delta Fv=0$ implies $JHv=0$, hence $Hv=Dw$ for some $w\in R^k$. Now
\[
 Fv=(F-YH)v+YDw .
\]
Thus the columns generate $G[\delta]$. Because $\delta\mid q$, representatives of $W$ are divisible by $q/\delta$. Multiplication by $q/\delta$ embeds $(\Z/\delta\Z)^n$ in $R^n$, giving the recurrence
\begin{equation}\label{eq:imgrec}
 |G|=|\delta G|\,|G[\delta]|=
 \left(\prod_{i=1}^k d_i\right)
 \left|\im\!\left(\frac{W}{q/\delta}\bmod\delta\right)\right|.
\end{equation}
Omit empty blocks for $k=0$ and stop if $\delta=1$. The new bit length is at most $\lceil L/2\rceil$. Each step adds at most $r$ columns, and the sum of the $r$ above the cutoff is $O(n)$ by geometric decrease of $L$ down to $4h$. In particular $m=O(n)$ throughout. The products of orders cost $\so(\lambda)$ by balanced multiplication.

\newpage
\subsection{Computing the surviving coordinates}\label{app:thin}
Pad $F$ with zeros to a square of side $r2^j$ just covering both dimensions, hence of side $O(n)$. For each square tile $T$ compute its $(r+1)$st image order $\delta_T$ and a representation~\eqref{eq:imagerep} for $\delta_T T$. For side at most $4r$ use modular Smith directly, with $\tau=1$ in the extraction below. A side-$r$ tile has $\delta_T=1$. Split larger squares into four quadrants.

\lead{Merging the four children.}
A child image is obtained by restricting the allowed input coordinates and projecting the output. Each of its cyclic orders divides the corresponding order of the parent. Indeed, on the $p$-primary part $G_p$ the number of orders divisible by $p^j$ equals both
\[
 \dim_{\mathbb F_p}(p^{j-1}G_p)[p]\quad\text{and}\quad
 \dim_{\mathbb F_p}(p^{j-1}G_p/p^jG_p).
\]
The first expression is monotone under subgroups and the second under quotients. This argument is prime by prime only in the proof.

The least common multiple $\tau$ of the four child scalars divides $\delta_T$. Multiply each child product by $\tau/\delta_{\rm child}$, extend its factors by zero rows and columns to their positions and concatenate. This factors $\tau T$ with inner dimension at most $4r$. Multiplication by $\tau$ replaces each cyclic order $a$ by $a/\gcd(a,\tau)$ and preserves their divisibility order. Thus the $(r+1)$st order of $\tau T$ is $c=\delta_T/\tau$.

\lead{Working on a small core.}
For a tile of side $u$, compress the tall left factor by a binary tree of row operations. Here $u>4r$ is a multiple of $4r$. Start with batches of $4r$ rows. Each merge has $8r$ rows and at most $4r$ columns. From a local Smith decomposition $L_0 B R_0=S_0$ apply only the row transform, retaining the first $4r$ rows of $S_0R_0^{-1}$, including zeros if necessary. We pad with zero columns for a square call and discard those columns after undoing the column transform. There are at most $4r$ nonzero Smith entries, so all discarded rows are zero. Apply the transposed procedure to the wide right factor. The resulting core product has at most $4r$ rows and columns and is equivalent to $\tau T$ up to zeros. Compute modular Smith there to obtain $c$.

In symbols let $U(\tau T)V=\diag(b_i)$ denote this equivalence. For indices $I$ with $d_i=q/\gcd(q,cb_i)>1$ take
\[
 J=(U^{-1})_{:,I}\diag(cb_i:i\in I),\qquad H=(V^{-1})_{I,:},\qquad X=V_{:,I}.
\]
There are at most $r$ such indices. The formulas give the first two identities in~\eqref{eq:imagerep}, and $cb_i x=0$ in $R$ exactly when $x\in d_iR$, proving the third. At the root discard the artificial coordinates. The zero columns of the padded matrix preserve $\delta FX=J$ under trimming, and the deleted rows of $J$ vanish. Thus the kernel is unchanged. No identity $HX=I$ is needed after trimming.

\lead{Cost and sign.}
To form $X$, propagate the selected coordinate vectors through the stored transformations in the order of application of $V$. For $J$ and $H$ use $U^{-1}$ and $V^{-\mathsf T}$ in the same way. At each node we apply an order-$O(r)$ matrix to at most $r$ vectors. The $O(u/r)$ nodes cost $\so_\eps(u r^{\rho(1)-1+\eps}L)$ per tile. Summing over $O((n/u)^2)$ tiles at each size gives $\so_\eps(n^2r^{\rho(1)-2+\eps}L)$, also covering $FX$ and $YH$ by order-$r$ blocking. With $r=O(nh/L)$, $L=O(n^\beta h)$ and $\rho(1)\le9/4$, we obtain, before exponent slack,
\[
 n^2 r^{1/4} L = O(n^{9/4}h^{1/4}L^{3/4})
 = O(n^{9/4+3\beta/4}h),\qquad
 g(\beta)-\left(\frac94+\frac{3\beta}4\right)=\frac{\beta^2}{4(1+\beta)}.
\]
The base case of the recursion costs $\so_\eps(n^{\rho(1)+\eps}h)$. As in Section~\ref{sec:height}, a determinant modulo an odd prime avoiding the recovered order determines the sign within this last bound. This proves Proposition~\ref{prop:adaptive}.\hfill$\square$

\clearpage

\section*{AI disclosure}
The author used OpenAI's ChatGPT to help develop the algorithms and proofs, analyze their bit complexity, identify relevant literature, and draft and revise the manuscript. ChatGPT also generated and ran code for the finite checks in Section~\ref{sec:checks}.

The proofs and complexity analyses have not undergone independent peer review or formal verification.

\end{document}